\documentclass[12pt,a4paper]{article}
\usepackage[hmargin=27mm,top=23mm,bottom=25mm]{geometry}
\usepackage{amsmath,amsthm,microtype,needspace,etoolbox}
\usepackage[hidelinks,unicode]{hyperref}
\usepackage[T1]{fontenc}
\usepackage{newtxtext,newtxmath}
\AtBeginDocument{\fontsize{12bp}{19bp}\selectfont}
\pretocmd{\section}{\Needspace{9\baselineskip}}{}{}
\pretocmd{\subsection}{\Needspace{6\baselineskip}}{}{}
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}

\newcommand{\cD}{\mathcal D}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:\,#1}}
\DeclareMathOperator{\dist}{dist}
\hypersetup{pdftitle={Nonanalyticity of speed and harmonic dimension on Galton–Watson trees},pdfauthor={Zirun Nie},pdflang={en}}
\begin{document}
\begin{center}
{\fontsize{18bp}{22bp}\selectfont\bfseries Nonanalyticity of speed and harmonic dimension\\
on Galton--Watson trees\par}
\vspace{6pt}{\large Zirun Nie\par}
{\small Qiuzhen College, Tsinghua University\par}
\vspace{3pt}Version 3.0, 31 December 2026
\end{center}

\noindent\textbf{Abstract.}
We answer Question 2.2 of Lyons, Pemantle and Peres in the negative and classify analyticity at simple random walk. On a supercritical Galton--Watson tree conditional on survival, let $p$ be the probability that the root has exactly one infinite child subtree. The speed, the averaged escape and the dimension of harmonic measure are real analytic at parent weight one exactly when $p=0$. If $p>0$, their Taylor radii there vanish and their Borel radii equal $2\pi\log(1/p)$. We determine the leading derivative asymptotics, including amplitudes and phases. We require no offspring moment for speed or escape and only a logarithmic moment for dimension. The proof controls cancellation in the averages by isolating a single long chain. A half-plane estimate for series and parallel composition treats competing chains, including those meeting at a binary vertex. We also answer Shmalo's fourth and fifth problems. For almost every fixed tree with nonconstant reduced offspring law and minimum surviving degree $k$, the escape has the circle $|\lambda|=k$ as a natural boundary and has zero Taylor radius at every real transient bias at least $k$. At each such bias $\lambda>1$, the $j$th root of the absolute escape coefficient divided by $\log j$ tends almost surely to $1/(R\lambda\log\lambda)$, with $R=\pi$ above $k$ and $R\simeq4.83236$ at $k$. Every finite moment norm gives the same limit. At $\lambda=k=1$, division by $j$ gives the almost sure limit $1/(4\pi e\log(1/p))$. The moment growth constant changes at exponent $1/2$.

\section{Regularity at simple random walk}

Give the edge to the parent weight $\lambda>0$ and each edge to a child weight one. At the root choose a child uniformly. On a Galton--Watson tree let $Z$ denote the offspring number. We begin with the leafless case, assuming
\[
 \Prob(Z\ge1)=1,\qquad 1<m_0=\E Z\le\infty,\qquad
 p=\Prob(Z=1),\qquad k_*=\min\operatorname{supp} Z .
\]
All offspring counts are finite almost surely. Results about dimension assume $\E\log(1+Z)<\infty$, the threshold for finite dimension \cite{ShDim}. Speed and escape require no moment condition. Section~\ref{sec:leaves} treats trees with leaves. Write $v(\lambda)$ for the almost sure limiting distance from the root per step. For $0<\lambda<m_0$ the walk converges to a ray. Write $h(\lambda)$ for the almost sure Hausdorff dimension of its conditional distribution given the tree, with distance $e^{-k}$ between rays sharing exactly $k$ initial edges. At zero we use the walk that always takes a child.

Lyons, Pemantle and Peres asked for the smoothness of both functions in \cite[Section~6, Question~2]{LPP}. In their problem list \cite[p.~229, Question~2.2]{Open} they asked specifically whether the speed is real analytic throughout $(0,m_0)$. Shmalo asks the corresponding analyticity question for dimension in \cite[Open problem~1]{ShDim} and returns to both questions in \cite[Open problems~2 and~3]{Sh}. At simple random walk we obtain a complete criterion.

\begin{theorem}\label{th:main}
Both $v$ and $h$ are smooth near one. They are real analytic there if $p=0$. If $p>0$, each $g=v,h$ satisfies
\begin{equation}\label{eq:exact}
     \limsup_{j\to\infty}
       \left(\frac{|g^{(j)}(1)|}{(j!)^2}\right)^{1/j}
                     =\frac{1}{2\pi\log(1/p)}.
\end{equation}
In this case both ordinary Taylor series at one have radius zero, and at every real center $0\le a<1$ both have radius exactly $1-a$.
\end{theorem}

\begin{theorem}\label{th:disk}
The speed extends holomorphically to $|\lambda|<k_*$ and the dimension of harmonic measure to $|\lambda|<1$.
\end{theorem}

For $p>0$ the derivative asymptotics involve a moment of an escape probability at a branching vertex. Attach one extra parent to the root and let $X$ be the probability, given the tree, of avoiding this parent forever. Use $\lambda=1$ in the definition
\[
      \alpha=\log(1/p),\qquad R_p=2\pi\alpha,\qquad
      M_p=\E\bigl[e^{\alpha/X}\mid Z\ge2\bigr].
\]
Here $Z$ is the number of children of the root. For the logarithmic bias $z=\log\lambda$, put
\[
        b_{g,j}=\frac1{j!}\frac{d^j}{dz^j}g(e^z)\bigg|_{z=0}.
\]

\begin{theorem}\label{th:Borel}
For $0<p<1$, $M_p$ is finite. Define
\begin{equation}\label{eq:constants}
       C_v=\frac{2v(1)}{\pi\alpha^2}\,p(1-p)^2 M_p^2,\qquad
       C_h=\frac{2h(1)}{\alpha v(1)}\,p(1-p)^2 M_p^2.
\end{equation}
As $j\to\infty$,
\begin{align}
     b_{v,j}&=\frac{(j+1)!}{R_p^j}
                   \bigl(C_v\sin(\pi j/2)+o(1)\bigr),\label{eq:odd}\\
     b_{h,j}&=\frac{j!}{R_p^j}
                   \bigl(C_h\cos(\pi j/2)+o(1)\bigr).\label{eq:even}
\end{align}
For the original bias, with $s_v=1$, $s_h=0$, let $P_v(x)=\sin x$ and $P_h(x)=\cos x$. Then
\begin{equation}\label{eq:phase}
 \frac{R_p^j g^{(j)}(1)}{j!(j+s_g)!}
     = C_g P_g\bigl(\pi j/2+R_p/2\bigr)+o(1).
\end{equation}
Write $\widehat{\mathcal B}_g(w)=\sum_{j\ge0}g^{(j)}(1)w^j/(j!)^2$. These Borel transforms satisfy
\begin{align}
   \lim_{r\uparrow1}(1-r)^2 \widehat{\mathcal B}_v(i R_p r)
       &=\tfrac i2 C_v e^{-i R_p/2},\label{eq:borelv}\\
   \lim_{r\uparrow1}(1-r) \widehat{\mathcal B}_h(i R_p r)
       &=\tfrac12 C_h e^{-i R_p/2}.\label{eq:borelh}
\end{align}
The limits on the negative imaginary radius are the complex conjugates.
\end{theorem}

Bowditch and Tokushige \cite{BT} proved differentiability of the speed under moment and bias conditions. A subsequent analyticity claim was retracted \cite{Retr}. Shmalo \cite[Theorems 1.1 and 1.3]{Sh} proved smoothness and an upper bound $C^{j+1}(j!)^2$ for the derivatives on compact bias intervals, with a finite mean for speed and a logarithmic moment for dimension. He also proved a matching lower bound in finite $L^r$ norms for the \emph{random} probability of escape before a visit to an extra parent. As he points out, the lower bound for this random function leaves a cancellation problem for each of the two scalar averages.

Consider a regular tree with $d\ge2$ children and put $z=\log\lambda$. Write $t=t(z)$ for the solution near zero of
\[
                     e^{tz}=\frac{e^z(d-1)}{d-e^z},
            \qquad t(0)=\frac d{d-1}.
\]
Placing $\ell$ successive vertices with one child above the tree changes the escape probability to $(e^z-1)/(e^{(\ell+t)z}-1)$. Thus individual long chains have singularities close to zero. In the speed formula, two such chains of lengths $\ell$ and $r$ produce a denominator $e^{(\ell+r+2t-1)z}-1$. At total length $n$ all $n+1$ placements have the same pair of nearest poles. The sum over these placements survives averaging.

The difficulty is to control all the other placements. Two long chains meeting below the root can bring a branching coordinate close to its own singularity. Section~\ref{sec:branch} uses a cotangent bound that keeps a quantitative record of the length consumed by each branch. This allows us to distinguish one long chain in the outer pair from a long chain anywhere inside either tree. The latter contributes a smaller order. In Section~\ref{sec:norm}, finite differences over independent inputs compensate for the number of ways to choose children. This permits the offspring law to have unbounded support. At derivative order $j$ the important chains have length close to $j/\log(1/p)$. The two random trees at their ends account for the square $M_p^2$ in \eqref{eq:constants}.

The first version treated laws supported on $\{1,d\}$ for sufficiently large $d$. The present version removes the restrictions on the offspring law, adds the holomorphic extensions in Theorem~\ref{th:disk}, and treats the averaged escape and trees with leaves in Theorems~\ref{th:mean} and~\ref{th:leaves}. The question of analyticity at biases strictly between $k_*$ and $m_0$ remains open here.

The random escape also presents a different question. An $L^1$ lower bound could come from exceptional trees depending on the order of differentiation. In Sections~\ref{sec:fixed} and~\ref{sec:natural} we compute all the Taylor radii on the same typical tree, answering \cite[Open problem~4]{Sh}. The main step is a zero-one law for the convergence of a random formal series. We then propagate a finite obstruction through the independent subtrees. In Section~\ref{sec:individual} we answer \cite[Open problem~5]{Sh} by matching the upper bounds for each individual order throughout $[k_*,m_0)$. A reproducing kernel lets us replace independent terminal series by a common one at exponential cost. Two iterated fractional linear maps then isolate an arbitrarily prescribed power of a first derivative. In Section~\ref{sec:typical} we prove that, at each fixed center in $[k_*,m_0)$, the normalized $j$th roots of the absolute sample coefficients have a positive deterministic upper limit. Sections~\ref{sec:sharp} and~\ref{sec:sharpcritical} compute this constant for all such $\lambda>1$. At $\lambda=k_*>1$, the factor $\pi$ in the denominator of the upper limit is replaced by the smallest modulus of $z$ at which $(e^z-1)/z$ is negative. The change at the minimum reflects the absence of levels with degree below the bias. Section~\ref{sec:everytree} proves the matching order of growth along the full sequence almost surely by separating the effects of changing many independent subtrees.

The sharp constant also holds along the full sequence. At each fixed transient center $\lambda\ge k_*$ with $\lambda>1$, the Taylor coefficient $X_j=X^{(j)}(\lambda)/j!$ of the random escape satisfies, almost surely and for each $1\le r<\infty$,
\[
   \lim_{j\to\infty}\frac{|X_j|^{1/j}}{\log j}
   =\lim_{j\to\infty}\frac{\|X_j\|_r^{1/j}}{\log j}
   =\frac{1}{R\lambda\log\lambda},\qquad
   R=\begin{cases}
    \pi,&\lambda>k_*,\\
    R_*,&\lambda=k_*,
   \end{cases}
\]
where $R_*\simeq4.83236153$ is given in Section~\ref{sec:sharpcritical}. In Section~\ref{sec:fullsharp} we reduce the cost of interpolation to an arbitrarily small exponential rate. Two different numerators give almost orthogonal phases at the same pair of saddle points, so their leading contributions cannot both cancel. The same limit formula holds at every moment order $0<r<1$, by Jensen's inequality for the upper bound and the sample limit for the lower bound.

At $\lambda=k_*=1$ the answer depends on the moment order. For every $0<r<\infty$,
\[
    \lim_{j\to\infty}\frac{|X_j|^{1/j}}j
    =\frac{1}{4\pi e\alpha}\quad\text{almost surely},\qquad
    \lim_{j\to\infty}\frac{(\E|X_j|^r)^{1/(rj)}}j
    =\frac{\max(r,1/2)}{2\pi e\alpha}.
\]
The distinction results from the square of the harmonic flow in the derivative along a path. Sections~\ref{sec:onesharp} and~\ref{sec:onesample} use this identity first to bound fractional moments and then to choose enough independent subtrees to attain the sample constant. All these statements about the random escape extend to the tree conditional on survival by deleting the finite branches. Sections~\ref{sec:growing} and~\ref{sec:tails} give the sharp constants for increasing moment orders and determine upper tail rates. At one there is a linear interval in the logarithmic threshold. Above one, for each fixed $y>1/(R\lambda\log\lambda)$ the probability that $|X_j|^{1/j}\ge y\log j$ equals $\exp(-j^{R\lambda\log(\lambda)\,y+o(1)})$.

\section{The two stationary averages}\label{sec:averages}

Let $X$ be the probability, conditional on the tree, of never hitting an extra parent of the root. By conditioning on the first step and removing returning excursions,
\begin{equation}\label{eq:rec}
              X=\frac{S}{\lambda+S},\qquad S=\sum_{i=1}^Z X_i,
\end{equation}
with $X_i$ the escapes in the child trees. For an independent copy $Y$ put
\[
 \Delta=\lambda-(1-X)(1-Y),\qquad W=\frac{\lambda XY}{\Delta},\qquad
 U=\frac{X+Y-XY}{\Delta},\qquad F=\log\frac{\lambda}{1-X}.
\]
The stationary formulas we use for $0<\lambda<m_0$ are
\begin{equation}\label{eq:ratios}
 v=\frac{\E W}{\lambda\E U},\qquad
 h=\frac{\E(WF)}{\E W}.
\end{equation}
For $Z\equiv d\ge2$ these follow directly from $v=(d-\lambda)/(d+\lambda)$ and $h=\log d$. For finite mean Aïdékon's formula \cite[Theorem~1.1]{Aid} gives the ratio of $\E[(Z\mp\lambda)Y/(\lambda-1+Y+S)]$, with the minus sign in the numerator, for $p<\lambda<m_0$. The extra reflecting parent used there changes only finitely many steps, since the walk visits the root finitely often. The extension to the remaining interval follows by real analyticity on $(0,1)$ as in \cite[Section~2 and the proof by regeneration]{Sh}. By exchangeability one may replace $ZY$ by $S$ inside these expectations. Using $(1-X)(\lambda-1+Y+S)=\Delta$ and symmetry gives the first ratio. For arbitrary mean this ratio and the stationary law used below are proved in \cite[Proposition~2.1 and its proof]{Comp}. For the second, the stationary density in Lin \cite[(7)--(8)]{Lin} is proportional to the conditional mean of $YS/(\lambda-1+Y+S)=W$ given the first tree, and $F=\log(\lambda+S)$. See also Rousselin \cite{Rou}. For the extension of this formula under the logarithmic moment alone we use \cite[Section~2]{ShDim}. We will use the identities
\begin{equation}\label{eq:Scalars}
    W=\frac{S Y}{\lambda-1+S+Y},\qquad
   \lambda U=\frac{S+\lambda Y}{\lambda-1+S+Y},\qquad F=\log(\lambda+S).
\end{equation}

\section{Holomorphic extensions}\label{sec:disk}

The speed is a quotient. Extending each of its two averages leaves the problem of excluding complex zeros of the denominator. We do this by expressing a transform of that denominator as a trace on a tree with an extra branch at its root.

\subsection{The escape recursion on a disk}

Let $1\le k\le k_*$ and put $t=\lambda/k$. On an ordinary subtree write $X=(1-t)/(1-tL)$. With wired boundary values $X=1$ at a fixed depth, so $L=1$ there, recursion \eqref{eq:rec} becomes
\[
             L=1-\frac{k}{\sum_{i=1}^Z(1-tL_i)^{-1}} .
\]
Every summand has real part greater than $1/2$ for $|t|<1$ if $|L_i|\le1$. Thus $|L|<1$ after any interior step. On the positive real interval the wired escapes decrease to the true escape, by considering the event of reaching the wired depth before the extra parent. By normal families the transforms converge locally uniformly to a holomorphic function on the unit $t$ disk. The bounds are uniform in the tree on compact subdisks.

Take $k=1$. For two independent transforms $L,L'$,
\[
        W=\frac{1-\lambda}{1-\lambda LL'} .
\]
Thus $\E W/(1-\lambda)$ has real part greater than $1/2$ for $|\lambda|<1$. Also $\lambda+S=(1-\lambda L)\sum_{i=1}^Z(1-\lambda L_i)^{-1}$. Both factors are in the open right half-plane, and the sum of their logarithms is bounded in modulus by $C_r+\log Z$ for $|\lambda|\le r<1$. Formula \eqref{eq:ratios} proves the dimension assertion of Theorem~\ref{th:disk}. When $k_*\ge2$, using $k=k_*$ shows that the two averages for the dimension are holomorphic also near one. In fact all escapes are uniformly bounded away from zero at one by comparison with the regular $k$-ary tree. The transformed formula gives uniform bounds and uniform continuity for the escapes near one, so the denominators $\Delta$ stay away from zero and the logarithm is bounded by $C+\log Z$. The averaged weight is positive at one.

For speed take $k=k_*$, choose $d$ with the law of $Z$, and attach $d+1$ independent ordinary branches at a root $o$. Call this the augmented law. Define
\[
 C=\sum_{i=0}^{d}(1-tL_i)^{-1},\qquad
 H=\frac{C}{C-k+(k-1)/(1-t)},\qquad
 D_\pm=\E\frac{d\pm\lambda}{d+1}H.
\]
On $|t|\le r<1$ the real part of the denominator of $H$ is at least $(d+k)/(1+r)-k\ge(d+k)(1-r)/(2(1+r))$. Thus $H$ is bounded there uniformly in $d$. By exchangeability in the speed formula we have $v=D_-/D_+$ on $(0,k)$. The denominator $D_+$ is positive on the full real diameter $(-k,k)$.

\subsection{A sign law for the denominator}

On the augmented tree let $b_u$ be the total degree of a vertex $u$. On counting-measure $\ell^2$ consider the normalized adjacency and a diagonal operator
\[
 K_{uv}=\frac{\mathbf1_{\{u\sim v\}}}{\sqrt{b_u b_v}},
                 \qquad B_{uu}=1-\frac{2}{b_u}.
\]
Here $K$ is a self-adjoint contraction by Cauchy--Schwarz. For bounded operator fields $R$ defined equivariantly on the unrooted tree, let $\tau(R)=\E[R_{oo}/b_o]$. This positive functional is tracial. Indeed sum a nonnegative invariant function of a pair of vertices over all possible second vertices at distance $l\ge1$ from $o$, weighting by $1/b_o$. The choices of first edge cancel $b_o$. Every intermediate vertex contributes $d_i=b_i-1$ choices and the final vertex contributes one. The weight on offspring counts along the path is therefore the product of their ordinary laws times $\prod_{0<i<l}d_i$. The ordinary independent branches off the path number $d_i$ at either endpoint and $d_i-1$ in the interior. These data are unchanged under reversal. Summing over $l$ gives the same identity without a distance restriction. Apply it to $R_{ou}T_{uo}$, absolutely summable by Cauchy--Schwarz, to obtain cyclicity. Inverses and the functional calculus below preserve equivariance.

Let $\Im\lambda>0$, $|\lambda|<k$, and take $s^2=\lambda$ with $\Re s,\Im s>0$. Put
\[
 V=\frac{1+s^2}{2s}I+\frac{1-s^2}{2s}B,\qquad
             V_{uu}=\frac{b_u-1+s^2}{b_u s}.
\]
Both $\Re V$ and $-\Im V$ are bounded below by positive multiples of the identity, since $b_u-1\ge k>|s|^2$. In particular $V$ and $V-K$ have bounded inverses. They are also invertible near small positive real $s$, where $\min V>1$ on the real line. There the root diagonal satisfies
\[
       G_o=\frac{[(V-K)^{-1}]_{oo}}{s b_o}
              =\frac1{\lambda-1+\sum_{i=0}^{d}X_i}.
\]
Indeed compress $V-K$ to growing balls, retaining the original degrees. In the unnormalized matrix with diagonal $b_u-1+\lambda$ and entries $-s$ across edges, the diagonal entry $g$ of the inverse in a child subtree satisfies $g^{-1}=b_u-1+\lambda-\lambda\sum g_i$. Thus $1-\lambda g$ is the wired escape, with the boundary one level beyond the ball. The root uses all $d+1$ neighbors. Convergence on the diagonal follows from the Neumann series for small $s$. Since $H=1+(1-\lambda)G_o$, substitution gives
\[
 \frac{D_+-1}{1-\lambda}=\E\frac{(d+\lambda)G_o-1}{d+1}
   =\tau\bigl(V(V-K)^{-1}-I\bigr)=\tau\bigl(K(V-K)^{-1}\bigr).
\]
The identity extends to the upper half disk by holomorphy. Bipartiteness gives the same diagonal on simultaneously replacing both occurrences of $K$ by $-K$. Averaging and using
$(V-K)^{-1}+(V+K)^{-1}=2(V-KV^{-1}K)^{-1}$ gives
\[
       \frac{D_+-1}{1-\lambda}=\tau\bigl(M_1(V-M_1)^{-1}\bigr),
                   \qquad M_1=KV^{-1}K .
\]
Write $V=A-iC_2$, $M_1=E+iF_2$, with $A,C_2>0$ and $E,F_2\ge0$. Put $J=C_2+F_2$ and denote congruence by $J^{-1/2}$ with a prime. Then $L=A'-E'$ is self-adjoint and $C_2'+F_2'=I$. Cyclicity gives
\[
 \Im\tau\bigl(M_1(V-M_1)^{-1}\bigr)
          =\tau\bigl((E'+F_2'L)(I+L^2)^{-1}\bigr)\ge0 .
\]
For the inequality split $(I+L^2)^{-1}$ by the nonnegative and negative spectral projections of $L$. Use the displayed expression on the first part and $E'+F_2'L=A'-C_2'L$ on the second. Each term is the trace of a product of positive operators.

It follows that $\Im(D_+/(1-\lambda))\ge\Im(1/(1-\lambda))>0$. Conjugation excludes zeros also below the real line. Together with positivity on the real diameter this proves Theorem~\ref{th:disk}.

\section{Blocks of vertices with one child}\label{sec:block}

In Sections~\ref{sec:block}--\ref{sec:mean} assume $0<p<1$. Call a vertex unary if it has one child and branching otherwise. The numbers of successive unary vertices at the root and on the edges between branching vertices are independent copies of $L$ with $\Prob(L=l)=(1-p)p^l$ for $l\ge0$. They are independent of the offspring counts at branching vertices, whose law is that of $Z$ given $Z\ge2$.

Fix a large integer $M$, to be chosen in terms of the offspring law. Divide $L$ by $M$ and write $L=MB+I$. The quotient and the remainder are independent, with
\begin{equation}\label{eq:block}
 \begin{gathered}
    A=M\alpha,\qquad \xi_*=p^M=e^{-A},\\
    \Prob(B=b)=(1-\xi_*)\xi_*^b,\qquad
    \Prob(I=i)=\frac{(1-p)p^i}{1-\xi_*}\quad (0\le i<M).
 \end{gathered}
\end{equation}
We use a variable $\xi$ in place of $\xi_*$ in the quotient law, keeping the bias and remainder law fixed. Its true value is exponentially small in $M$. The coefficient bounds below will have a base growing only polynomially in $M$.

\subsection{Finite approximations}

For $H\ge1$, at a branching root use $H$ levels of outgoing chains, replacing each block count $B$ by $\min(B,H)$. At the resulting terminal branching vertices give all their children wired escape one. Include an independent initial chain with the same cap. At all branching vertices use the count $D=\min(Z,N_H)$ conditional on $Z\ge2$, with $N_H$ a sufficiently large deterministic cut-off tending to infinity, chosen below. If the logarithmic moment fails we omit the dimension and all estimates for $F$ below. Write $g_H(\xi,z)$ for either ratio in \eqref{eq:ratios} on two independent trees so obtained, with $\lambda=e^z$. These are approximations defined by the ratios. No stationary interpretation of the auxiliary laws is required.

\begin{lemma}\label{lem:approx}
At $\xi=\xi_*$ the two ratios converge with all real derivatives on a neighborhood of $z=0$ to $g(e^z)$ for $g=v,h$.
\end{lemma}

\begin{proof}
Take a compact interval about one in $(p,m_0)$ with right endpoint $\lambda_+$. First omit the offspring cut-off while retaining the cap on the lengths. This continued tree dominates the true escape under the natural coupling. Indeed, a unary step decreases escape by \eqref{eq:rec} and the bound $X\ge(1-\lambda)_+$ from comparison with a ray. Also the first $H$ ordinary generations agree. Thus the continued escape lies between $X$ and the wired escape $\widehat X_H$ at ordinary depth $H$.

We recall the uniform path estimate of \cite[Appendix~A]{Sh}. Transience for infinite mean follows by keeping at most $N$ children with $\E\min(Z,N)>\lambda_+$. In the relative error $(\widehat X-X)/\widehat X$ at a vertex, recursion \eqref{eq:rec} gives a weighted average of the children's relative errors multiplied by $\lambda/(\lambda+S)$, with weights $\widehat X_i/\widehat S$. For an edge on a path to a child, let $K$ count its siblings with escape at $\lambda_+$ at least $c>0$. The factor is at most $\lambda_+/(\lambda_++cK)$, by monotonicity from the wired recursion. Thus the maximum product of these edge bounds on paths of length $H$ controls the root error.

Put $p_0=\Prob(X(\lambda_+)\ge c)$ and, for a binomial variable $B_d$ of parameters $d-1,p_0$, set
\[
       A_d(r)=d\,\E\left[\left(\frac{\lambda_+}{\lambda_++c B_d}\right)^r\right].
\]
For $r\ge2$ these are uniformly bounded in $d,r$ by splitting at $p_0(d-1)/2$ and using a binomial tail bound. As $r\to\infty$ they tend to $d(1-p_0)^{d-1}$. As $c\downarrow0$ the mean of this last quantity at $d=Z$ tends to $p<1$ by bounded convergence. Choose $c$ small and then $r$ large to make $\E A_Z(r)<1$. By independence of siblings from the selected subtree the expected sum of the $r$th powers of the path products conditional on $Z=d$ equals $A_d(r)(\E A_Z(r))^{H-1}$. Taking the $r$th root gives exponential decay of the expected relative error uniformly in the root degree.

For each fixed $H$ the examined tree is finite almost surely. Choose $N_H$ large enough that the probability of any offspring truncation is at most $e^{-H}$. When the dimension is considered, require also that the expectation of $1+\log(1+Z)$ on this event be at most $e^{-H}$. This is possible by dominated convergence. Neither estimate requires a bound on the expected tree size.

For $\lambda\le1$, comparison with a ray gives $\Delta\ge\lambda\max(X,Y)$, and for $\lambda\ge1$ one has $\Delta\ge\max(X,Y)$. Also $|\lambda-1|\le C\Delta$. Thus $W,U$ are uniformly bounded and their errors before offspring truncation are bounded by a constant times the sum of the two relative errors. For $U$ use $U=1-(\lambda-1)/\Delta$ and the larger denominator for the changes in $X,Y$. The same exponential bounds hold after multiplying these errors by $C+\log(1+Z)$ when its expectation is finite, by conditioning on the root degree.

For $F=\log(\lambda+S)$ condition on $Z=d$ before offspring truncation. Let $\widehat S$ denote the sum with wired values at depth $H$ and $e_i$ the child relative errors. With $K_i$ the count of good siblings as above,
\[
    (\widehat S-S)/\widehat S
       =\sum_i e_i\widehat X_i/\widehat S
       \le\sum_i e_i/(1+c K_i).
\]
Indeed $\widehat S\ge\widehat X_i+cK_i$ and $\widehat X_i\le1$. Since $d\,\E[(1+cB_d)^{-1}]\le C$ and $K_i$ is independent of $e_i$, the conditional mean of this relative error is exponentially small uniformly in $d$. Below $1/2$ the logarithmic error is at most twice the relative error. On the complementary event use Markov's inequality and the bound $C+\log(1+d)$. The choice of $N_H$ handles the truncation error, also for $WF$. The true denominator averages stay bounded below by considering $X,Y\ge c$ at the upper endpoint. This proves uniform exponential convergence of the ratios on the real interval.

The ordinary depth of the finite approximations is at most $N=C M(H+1)^2$. For real centers in a smaller interval their two ratios are uniformly bounded and holomorphic on complex $z$ disks of radius $c_0/N$. Indeed if $\gamma$ bounds the relative change in $\lambda$, a relative error $e<1$ in the child escapes gives an error at most $(e+\gamma)/(1-\gamma)$ in \eqref{eq:rec}. Starting with wired children, the errors stay $O(c_0)$. At each center $\Delta\ge c'/N$. For $\lambda\ge1+1/N$ use $\Delta\ge\lambda-1$, and otherwise $1/X\le1+\lambda\max_i(1/X_i)$ gives $1/X=O(N)$. Hence the relative change in $\Delta$ is $O(c_0)$. The two denominators remain away from zero for small $c_0$. The logarithm of $\lambda+S$ stays on its branch from the center and is bounded by $C+\log(1+Z)$.

Apply a forward difference of order $j\ge1$ to successive differences of approximants. If the latter have real uniform norm at most $C e^{-cH}$, their $j$th derivatives differ from the divided forward differences by at most $C_j s(H+2)^{2j+2}$ for step $s$, by Cauchy's bound on the next derivative. Taking $s=e^{-cH/(2j)}$ makes both bounds summable on an interior interval. This proves the assertion.
\end{proof}

\subsection{The branching and outer laws}

Set $a=e^z-1$. For $l\ge0$ let
\begin{equation}\label{eq:T}
 T_l(u)=\frac{u}{e^{lz}+u(e^{lz}-1)/a},
      \qquad T_l(u)\big|_{z=0}=\frac{u}{1+lu}.
\end{equation}
These maps compose by addition of the indices. The state at a branching vertex is the sum $S$ of child escapes, so its own escape is $T_1(S)$. With the cap and offspring cut-off fixed, denote the law of this state at branching height $h$ by $\mu_{h,H}$, starting with $\mu_{0,H}$ equal to the law of $D$. We omit the second subscript when convenient. For any test of an outgoing escape, the law of one input to the sum at the next vertex is
\begin{equation}\label{eq:tel}
 \nu_h=\E_I (T_{I+1})_*\mu_h
 +\sum_{\ell=1}^H \xi^\ell\E_I
 \bigl[(T_{M\ell+I+1})_*\mu_h-(T_{M(\ell-1)+I+1})_*\mu_h\bigr].
\end{equation}
Indeed this is the law under the capped geometric distribution. The next branching law is obtained by taking the sum of $D$ independent inputs of this law. Call $\ell$ an inner length, measured in blocks.

For the two outer trees set
\[
       S=T_{M\ell+I_1}(u),\qquad
       Y=T_{Mr+I_2+1}(w),
\]
where $u,w$ have law $\mu_H$. Use \eqref{eq:Scalars} to define the kernels $W,U,V=WF$ in these variables. Divide all three expectations by $(1-\xi)^2$ and denote the results by $A_{J,H}$ for $J=W,U,V$. Then
\begin{equation}\label{eq:outer}
 A_{J,H}=\sum_{\ell+r<H}\xi^{\ell+r}
      \E_{I_1,I_2}\iint J\,d\mu_H(u)d\mu_H(w)
                              \pmod{\xi^H}.
\end{equation}
Call $\ell+r$ the outer length. The ratios are $A_{W,H}/(e^z A_{U,H})$ and $A_{V,H}/A_{W,H}$. At arbitrary degrees the identity remains exact as a series if each of $\ell,r$ inside the kernels is replaced by its minimum with $H$ and the sum runs over all nonnegative indices.

\section{Half-planes for series and parallel composition}\label{sec:branch}

A long chain of vertices with one child can have a pole close to zero. We need to rule out a closer pole created by several chains on different branches. A bound on the absolute value of each escape loses too much when two long chains meet. We use the real part in a coordinate in which series composition is fractional linear and parallel composition is addition up to a constant.

\subsection{A cotangent bound}

Fix $z\ne0$ near zero. Write $\omega=z/|z|$, $\sigma=z/(e^z-1)$ and $b=2\pi/(M|z|)$. A length $L$ in this section is measured in units of $M$. For $0<L<b$ set
\begin{equation}\label{eq:hp}
 Q(u)=\omega\left(1+\frac{2u}{e^z-1}\right),\qquad
 \cD(L)=\{u:\Re Q(u)>\cot(\pi L/b)\}.
\end{equation}
At zero take $\cD(L)=\{u:\Re u>1/(ML)\}$. These half-planes increase with $L$. In particular, for $z\ne0$ the defining condition is
\[
    \Re(\sigma u)>\frac{\pi}{Mb}\bigl(\cot(\pi L/b)-\Re\omega\bigr).
\]

\begin{lemma}\label{lem:series}
For an integer $j\ge1$ with $L+j/M<b$, $T_j$ is holomorphic on $\cD(L)$, carries it into $\cD(L+j/M)$, and satisfies
\begin{equation}\label{eq:seriesabs}
 |T_j(u)|\le C\left(\frac1j+\frac1{M(b-L)-j}\right).
\end{equation}
Here the constant is absolute. At $z=0$ use $b=\infty$.
\end{lemma}

\begin{proof}
The assertion at zero follows from $T_j(u)=u/(1+ju)$. Otherwise put $A=\omega\coth(jz/2)$, $t=j|z|/2$ and $c=\Re A$. Then
\[
 Q(T_j(u))=A-\frac{A^2-\omega^2}{Q(u)+A},
       \qquad c\ge\cot t .
\]
For the inequality, the partial fraction expansion of $\omega\coth(\omega t)$ has constant term $1/t$ and terms $2t\omega^2/(\pi^2 l^2+t^2\omega^2)$ for $l\ge1$. Each real part is minimized at $\omega^2=-1$ because $0<t<\pi$.

Let $v=\cot(\pi L/b)$, so $c+v>0$. The inverse of $Q(u)+A$ lies in the disk with diameter $[0,1/(c+v)]$. Consequently
\[
 \Re Q(T_j(u))\ \ge\
 c-\frac{|A^2-\omega^2|+\Re(A^2-\omega^2)}{2(c+v)}
 \ \ge\ \frac{cv-1}{c+v}
 \ \ge\ \cot(t+\pi L/b).
\]
The first bound is strict since $A^2-\omega^2\ne0$. The second uses
$|A^2-\omega^2|\le |A|^2+1$ and $-\Re\omega^2\le1$. The last follows by monotonicity in $c$.

For the absolute bound, $|\sinh(\omega t)|\ge\sin t$ for $0<t<\pi$. In fact
$\sinh^2(t\Re\omega)\ge t^2(\Re\omega)^2$ and
$\sin^2 t-\sin^2(t\Im\omega)\le t^2(\Re\omega)^2$
by integrating $|\sin(2v)|\le2|v|$. Hence $|A|\le C/\sin t$ and
\[
 \frac{|A^2-\omega^2|}{c+v}
 \le\frac{1}{\sin^2 t\,(\cot t+v)}
 =\cot t-\cot(t+\pi L/b).
\]
Multiplication by $|e^z-1|/2$ gives \eqref{eq:seriesabs}.
\end{proof}

\subsection{The length allowed at a branching vertex}

We give the details of the length accounting. They permit a fixed gap in the coefficient estimates even for two children. Use a fixed large absolute constant $C_0$ and set $C_1=10^5 C_0$. Constants in the proof below allow $C_0$ to be increased. There are fixed constants $\eta\in(.95,1)$ and $\delta>0$ such that the following rules work. Put $\epsilon=(1-\eta)/8$ and choose $\delta<\epsilon/10$ sufficiently small.

Take $n$ sufficiently large. In a product of total degree at most $n$ call an inner length $q> .6 n$ distinguished. There is at most one. In its presence put $m=n-q$ and require
\begin{equation}\label{eq:Bm}
                     b\ge B_m=n+C_1-\delta m.
\end{equation}
If there is none, require only $b\ge (1-\delta)n$. Assign the length
\begin{equation}\label{eq:budget}
 L_k=C_0+\eta k
\end{equation}
to a branching coefficient of degree $k$. There is just one exception. If the coefficient contains $q$ and $k-q>m/4$, use $L_k=2C_0+k-\epsilon m$ instead. The notation $L_k$ always includes this dependence on whether the distinguished index occurs.

\begin{lemma}\label{lem:branch}
At a vertex with $D\ge2$ children let $k_i$ be their branching degrees and $\ell_i$ their inner lengths, with $k=\sum_i(k_i+\ell_i)\le n$. For $u_i\in\cD(L_{k_i})$ one has
\begin{equation}\label{eq:Bmap}
       \sum_{i=1}^D T_{j_i}(u_i)\in\cD(L_k),\qquad
    j_i=M s_i+I_i+1,\quad 0\le I_i<M ,
\end{equation}
where $s_i=\ell_i$ or $\ell_i-1$ if $\ell_i>0$, and $s_i=0$ otherwise. Each summand is holomorphic and bounded by an absolute constant. The bounds
\begin{equation}\label{eq:hpsafe}
     \Re(\sigma u)>-\frac{10}{M C_1}\quad (u\in\cD(L_k)),\qquad
     \Re\bigl(\sigma T_{j_i}(u_i)\bigr)>-\frac{10}{M C_1}
\end{equation}
hold as well.
\end{lemma}

\begin{proof}
Write $a_i=L_{k_i}+\ell_i+1$. Since
$Q(\sum_i v_i)=\sum_i Q(v_i)-(D-1)\omega$,
Lemma~\ref{lem:series} reduces the assertion to
\begin{equation}\label{eq:cot}
  a_i<b,\quad L_k<b,\qquad
  \sum_{i=1}^D\cot(\pi a_i/b)-(D-1)
                       \ \ge\ \cot(\pi L_k/b).
\end{equation}
We prove it for finite $b$. At zero multiply the inequality by $\pi/b$ and let $b\to\infty$. The strict input inequalities still give the open target half-plane.

\smallskip\noindent
\emph{Ordinary lengths.}
Suppose all $L_{k_i}$ and $L_k$ are given by \eqref{eq:budget} and every $\ell_i\le .6n$. Each $a_i\le C_0+1+(\eta+.6(1-\eta))n$. Thus $b-a_i$ and $b-L_k$ are at least a fixed positive multiple of $b$, after $\delta$ is made sufficiently small. Retain the two largest $a_i$ and any further $a_i>b/4$. The discarded cotangents are at least one. There are $2\le r\le4$ retained, since $\sum(k_i+\ell_i)\le n$. Their sum of lengths is at most $k+r(C_0+1)$.

If $k/b$ tends to zero along a sequence $n\to\infty$, use $\cot x\sim1/x$ at zero. The sum of the retained $1/a_i$ is at least $r^2/(k+r(C_0+1))$, which exceeds $1.5/L_k$ for $C_0\ge10$. This gives \eqref{eq:cot} in that case. For other sequences the following strict inequality, for $2\le r\le4$, fixes $\eta$ sufficiently close to one:
\begin{equation}\label{eq:cotmargin}
       r\cot(\pi t/r)-(r-1)>\cot(\pi\eta t),
                         \qquad 0<t\le1 .
\end{equation}
Indeed at $\eta=1$, for $0<t<1$, repeatedly combine pairs by
\[
 \cot x+\cot y-1-\cot(x+y)
 \ \ge\ 2\cot((x+y)/2)-1-\cot(x+y)
 \ \ge\ \sqrt3-1\quad(0<x,y,\ x+y<\pi).
\]
The first inequality follows from the addition formula and the second by minimizing $(3u+1/u)/2-1$ for $u>0$. As $\eta$ tends to one the difference in \eqref{eq:cotmargin} stays positive also near zero and one, by the reciprocal asymptotic at zero and divergence of $-\cot(\pi\eta t)$ near $(\eta,t)=(1,1)$.

With this $\eta$ fixed, if arbitrarily small $\delta$ failed for arbitrarily large $n$, pass to a sequence with $\delta\to0$, $n\to\infty$, $k/b\to t\in(0,1]$ and $a_i/b\to x_i$ for the retained indices. Each $x_i$ is bounded away from one. A zero $x_i$ gives the result immediately. Otherwise $\sum x_i\le t$ and the sum of cotangents is at least $r\cot(\pi t/r)$ in the limit. To see this, average a largest and a smallest argument repeatedly. Their sum is at most $\pi$, so the cotangent sum cannot increase. The arguments converge to the common mean. This contradicts \eqref{eq:cotmargin}.

\smallskip\noindent
\emph{A distinguished length with $h=k-q\le m/4$.}
If $q$ occurs inside a child's coefficient the ordinary proof applies. Otherwise take $\ell_1=q$. If $k/b\le .54$ the ordinary proof works unchanged, since now all $a_i/b\le .54+o(1)$. If $k/b>.54$ the right side of \eqref{eq:cot} is negative. For $i>1$,
\[
     a_i\le h+C_0+1<.11 b,\qquad
     b-a_1\ge (1-\delta)m-h+C_1-C_0-1\ge2a_i .
\]
Thus $\cot(\pi a_1/b)+\cot(\pi a_2/b)\ge1/\sin(2\pi a_2/b)\ge1$. All remaining terms have cotangent greater than one.

\smallskip\noindent
\emph{A distinguished length with $h>m/4$.}
Label its input 1. Put $r_i=k_i+\ell_i$ for $i>1$ and $r=\sum_{i>1}r_i$. Then
\[
 L_k-a_1\ge \eta r-1,\qquad a_i\le r_i+C_0+1\le .41 b\quad(i>1).
\]
For $\ell_1=q$ the first inequality follows from
$(1-\eta)h\ge2\epsilon m$. For $q$ in an ordinary child use
$(1-\eta)k_1\ge(1-\eta)q>\epsilon m$.
For $q$ in an exceptional child the difference is $r-1$.
If $r\ge2$, the first cotangent exceeds the target by at least $\pi(\eta r-1)/b$. Each sibling with $a_i>b/4$ can be paid for from this difference since, uniformly for $1/4\le x\le .41$,
$\eta\pi x+\cot(\pi x)-1$ has strictly positive minimum. If there are no such siblings there is nothing to pay. For $r=0,1$ the first cotangent can fall short by at most $10 b/(C_1-2C_0-1)^2$, by the derivative bound for cotangent and the gaps $b-L_k\ge C_1-2C_0$ and $L_k\ge .5n$. In the last derivative estimate when $b$ is much larger than $n$ also use $n\ge C_1$. A single sibling has cotangent at least $b/(5(C_0+2))$ for large $n$, more than sufficient.

In all cases $b-a_i$ and $b-L_k$ are at least $C_1/2$ for large $n$. Thus \eqref{eq:seriesabs} gives the absolute bound, and the half-plane thresholds give \eqref{eq:hpsafe} by $\cot t\le 1/t$ on $(0,\pi)$.
\end{proof}

\section{Estimates uniform in the offspring bound}\label{sec:norm}

All estimates from now until the passage to the limit in the offspring bound apply to the laws $D=\min(Z,N)$ conditional on $Z\ge2$, with $N\ge2$. We suppress $N$ in the notation. Constants may depend on the original law, and are uniform in $N$. In particular for some fixed $d_*$ the probability of $D\le d_*$ is bounded below by a positive constant. The notation $P_M$ denotes a bound $C M^C$ of polynomial growth in $M\ge2$ and may increase from line to line. We will choose $M$ large only after finding all the polynomial bounds.

For any of the half-planes above use the norm
\begin{equation}\label{eq:norm}
   \|f\|=\sup_u\frac{|f(u)|}{\Lambda(u)},\qquad
                   \Lambda(u)=1+\log(1+|u|),
\end{equation}
on holomorphic functions, and its dual norm on finite linear combinations of evaluations. If $\E\log(1+Z)=\infty$, omit the dimension and the kernels $F,V$ throughout and use $\Lambda\equiv1$ in all estimates. Thus $\E\Lambda(D)$ is always bounded uniformly in the cut-off. A function of $r$ variables bounded by $C\prod_i\Lambda(u_i)$ costs at most $C$ times the product of the dual norms under successive such evaluations.

\subsection{The law at order zero}

At order zero in the block parameter only the remainders $I$ occur. Given $D$, the variable at the wired boundary is $S=D$. At successive heights the recursion is
\[
                    S'=\sum_{i=1}^{D} T_{I_i+1}(S_i).
\]
At $z=0$ the state satisfies $D/(2M)\le S'\le D$, since $S_i\ge1/M$ implies $T_{I_i+1}(S_i)\ge1/(2M)$. These bounds hold also at the boundary. The absolute sum of partial derivatives of $\log S'$ with respect to the $\log S_i$ is at most
\begin{equation}\label{eq:logcon}
           \rho=\frac{M}{M+1}<1 .
\end{equation}
Indeed each derivative at zero is the child's share of the sum times $1/(1+(I_i+1)S_i)$.

There is a disk about zero, depending on $M$ but independent of height and $N$, on which every order-zero state $S(z)$ is holomorphic with $S(z)/S(0)=1+O_M(|z|)$. To see this, perturb each input multiplicatively by $e^{w_i}$. The ratios of the individual summands to their positive real values are $1+O_M(|z|+\max|w_i|)$ uniformly for the initial real inputs in $[1/M,\infty)$. This follows by dividing numerator and denominator of $T_j$ by the input. The same comparison for logarithmic derivatives, and summation with the real shares, give an absolute derivative sum at most $\rho'=(1+\rho)/2$ in a sufficiently small fixed polydisk. The derivative with respect to $z$ of the logarithm with fixed inputs is bounded by $C_M$ there. Thus relative logarithmic errors propagate by $e\mapsto\rho'e+C_M|z|$. The order-zero states belong to $\cD(C_0)$.

The degree-zero laws at consecutive heights differ in dual norm by $O_M((\rho')^h)$, uniformly for $z$ in a smaller disk. Couple them on the same tree. At the bottom the two real states, with the same degree $D$, differ by a factor of at most $2M$. The real logarithmic segment between them stays in the allowed interval $[1/M,\infty)$ after exponentiation. Interpolate their small complex logarithmic errors along the segment as well. Applying the derivative bound along this interpolation at each level gives a logarithmic distance at most $C_M(\rho')^h$ at the top. This use of the bound is valid also with interpolated inputs at the bottom, by the same propagation of errors relative to the corresponding real recursion. At the root the two states have real part at least $D/(3M)$ and modulus at most $2D$. Cauchy's estimate on their joining segment costs at most $C M\Lambda(D)/D$ for a test of norm one. Taking expectations proves the assertion.

\subsection{A chain of linear terms}

In a coefficient of positive degree, there is a term in which that full degree is passed through one child without a shift. At height $h+1$ its action on tests is
\begin{equation}\label{eq:linear}
   \mathcal L_h f(u)
      =\E\sum_{i=1}^{D}
          \bigl[f(T_{I_i+1}(u)+s_i)-f(T_{I_i+1}(1)+s_i)\bigr],
    \qquad s_i=\sum_{l\ne i} T_{I_l+1}(S_l),
\end{equation}
where the $S_l$ are independent order-zero states of height $h$. The subtraction uses the zero mass of the positive-degree coefficient. Work on any fixed half-plane from Lemma~\ref{lem:branch} for this degree and choice of indices.

\begin{lemma}\label{lem:linear}
For sufficiently small $|z|$ depending on $M$, uniformly over all these half-planes,
\[
 \sum_{r\ge0}\sup_{h\ge0}
          \|\mathcal L_h\mathcal L_{h+1}\cdots\mathcal L_{h+r-1}\|\le P_M .
\]
The summands have a geometric tail, with rate allowed to depend on $M$.
\end{lemma}

\begin{proof}
We first bound products for any finite range $1\le r\le r_0(M)$, shrinking the $z$ disk as needed. Such a product is the expected sum over paths of $r$ child edges of
\[
                         f(G_z(u))-f(G_z(1)).
\]
Here $G_z$ is the fractional linear map from a single terminal input to the root, all remainders and off-path bushes being sampled at order zero. The formula follows by iteration, since intermediate constants cancel.

Each step on the path has the form $T_j(u)+s$ for $1\le j\le M$, with $s$ the sum from the siblings. Write $a_j=(e^{jz}-1)/(e^z-1)$. Its matrix is
\[
               \begin{pmatrix}1+s a_j&s e^{jz}\\a_j&e^{jz}\end{pmatrix}.
\]
At zero the entries are positive. The ratio of the second to the first entry in each row lies in $[1/(3M),1]$ because $s(0)\ge1/(2M)$. Left multiplication by other positive matrices preserves these bounds. For the product matrix each entry differs from its value at zero by a relative $O_{M,r_0}(|z|)$, uniformly in the degrees, since this holds for the entries of every factor. Its determinant is $\exp(z\sum j)$.

Let $c,d$ be the lower row at zero. From \eqref{eq:hpsafe} and $\sigma=1+O(z)$ the complex denominator at $u$ has modulus at least $c' (c|u|+d)$ for an absolute $c'>0$. The difference formula for a fractional linear map now gives, for every $1/M\le y\le d_*$,
\begin{equation}\label{eq:pathdiff}
   |G_z(u)-G_z(1)|\le C M G_0'(y).
\end{equation}
Indeed, after division by $G_0'(y)$ the bound is a constant times
$|u-1|(y+d/c)^2/((|u|+d/c)(1+d/c))$.

At the final step each of the $D-1$ siblings has real part after multiplication by $\sigma$ at least $1/(3M)$. The remaining input contributes at least $-10/(M C_1)$ by \eqref{eq:hpsafe}. Both outputs have modulus at most $C D$ by \eqref{eq:seriesabs}, and their segment is at distance at least $c'D/M$ from the boundary of the test half-plane. Thus for $\|f\|\le1$, the bound \eqref{eq:pathdiff} costs an additional factor $C M\Lambda(D)/D$.

Insert an independent real order-zero state $Y$ of height $h$ at the end of the path. We may average the right side of \eqref{eq:pathdiff} over $Y\le d_*$ at bounded cost, since this event has probability bounded below. By positivity we may then use all $Y$ in the logarithmic derivative bound
\[
 G_0'(Y)\le MD\,\frac{Y G_0'(Y)}{G_0(Y)}.
\]
In the sum over paths we can sample the terminal states together, so the derivatives are those of a single real tree. The sum of the logarithmic derivatives is at most $\rho^r$ by \eqref{eq:logcon}. We get the bound $C M^3\E[\Lambda(D)]\rho^r$ for the norm of the product. Choose $r_0=O(M\log(2M))$ large enough that the bound at $r_0$ is less than $1/2$, and use the small disk for this choice of $r_0$. Grouping longer products into blocks of $r_0$ proves the lemma.
\end{proof}

\subsection{Several nonconstant inputs}

The branching degree $D$ can be arbitrarily large as the offspring cut-off increases. The next estimate compensates for the number of ways to choose the inputs.

\begin{lemma}\label{lem:tensor}
In \eqref{eq:Bmap} suppose $r\ge1$ input slots carry nonconstant coefficients, the others carrying order-zero laws without a shift. In a nonconstant slot use a positive-degree functional, or the difference of shifts in \eqref{eq:tel} applied to a functional of any degree. For any fixed ordered list of these slots' data, summing over choices of the $r$ slots in increasing order and averaging over $D$ costs at most
\[
                  P_M^r\prod_{i=1}^r\|\nu_i\|^*
\]
for a test of norm one, where $\nu_i$ are the input functionals before applying shifts. The same estimate holds for an unshifted zero-mass difference of order-zero laws as one of the nonconstant inputs.
\end{lemma}

\begin{proof}
Each nonconstant input kills constants in its transformed variable $v_i=T_{j_i}(u_i)$, either by zero mass or by the difference of two shifts. For $D\le C r$, Lemma~\ref{lem:branch} and $|\sum v_i|\le C'D$ give a bound $C'\Lambda(D)$ before counting choices and the at most $2^r$ signs. The choices cost at most $2^D$.

If $D>C r$ with $C$ sufficiently large, the order-zero siblings alone contribute real part at least $(D-r)/(3M)$ after multiplication by $\sigma$. For the other $r$ inputs use \eqref{eq:hpsafe}, which also holds along the segments from $0$ to $v_i$. All intermediate sums are then at distance at least $cD/M$ from the boundary of the output half-plane and have modulus at most $C'D$. Subtract the value at $v_i=0$ in each of the $r$ slots. The mixed difference of the test is bounded by
\[
          C'\Lambda(D)\,r!\,(C'M/D)^r
\]
by integrating its $r$th derivative over those segments, using \eqref{eq:seriesabs} and Cauchy's estimate. The bound is uniform over the input half-planes, and the differences are holomorphic there, so the tensor bound applies. Since $\binom Dr r!\le D^r$, taking the expectation proves the lemma.
\end{proof}

\subsection{The coefficient majorant}

Replace the factors $\xi^\ell$ in \eqref{eq:tel} by separate indeterminates $y_\ell$, keeping only the allowed lengths. The weight of a multi-index $\gamma$ is $|\gamma|_*=\sum\ell\gamma_\ell$. Let $\mu_{h,\gamma}$ be the corresponding coefficient of the branching law. For positive weight these functionals annihilate constants. This follows inductively from \eqref{eq:tel} and the branching product.

\begin{lemma}\label{lem:major}
With the choices of $b$ in Lemma~\ref{lem:branch}, write $k=|\gamma|_*\le n$. At every height and cap,
\begin{align}
    \sum_{|\gamma|_*=k,\ \text{no distinguished length}}
         \|\mu_{h,\gamma}\|^*&\le P_M^{k+1},\label{eq:total}\\
    \sum_{|\gamma|_*=k,\ \gamma_q=1}
         \|\mu_{h,\gamma}\|^*&\le P_M^{k-q+1}
                \qquad(.6n<q\le k).\label{eq:big}
\end{align}
Here $|z|$ is sufficiently small in terms of $M$. In the first estimate use $b\ge(1-\delta)n$, and in the second use $b\ge B_m$. The domains are those assigned to each coefficient.
\end{lemma}

\begin{proof}
The constant term costs a bounded factor by the order-zero bound and $\E\Lambda(D)<\infty$. At positive weight isolate the unshifted input of full weight and iterate \eqref{eq:linear} until the first shifted input or the first splitting into at least two nonconstant inputs. At the bottom the positive coefficients vanish. Lemma~\ref{lem:linear} bounds the sum over positions of this first event by $P_M$. Lemma~\ref{lem:tensor} handles that event. These estimates give the scalar majorant, with $Y=\sum_\ell y_\ell$ and $P=P_M\ge10$ sufficiently large,
\begin{equation}\label{eq:majorant}
       J=P Y(1+J)+
              \sum_{r\ge2}\bigl(P(J+Y(1+J))\bigr)^r .
\end{equation}
Indeed the first term accounts for a single shifted input. Each of the $r$ inputs in the second term can be unshifted with positive weight, or shifted with any residual weight. The same polynomial $P$ can absorb the cost of the preceding linear iterations and of each constant term. Induction on weight gives the bound for every multi-index, using the appropriate domain at each intermediate coefficient.

The solution with zero constant term has nonnegative coefficients. At $Y=P^{-5}$ the right side maps $[0,P^{-3}]$ into itself. Monotone iteration gives a coefficient bound $P^{5l}$ at degree $l$. Substituting $Y=s/(1-s)$ gives \eqref{eq:total}. For \eqref{eq:big} take the coefficient of $u$ in $J(u+s/(1-s))$ and then degree $k-q$ in $s$. Differentiation costs only a polynomial in the residual degree, which is absorbed by increasing $P_M$.
\end{proof}

\section{Coefficient bounds for the stationary ratios}\label{sec:orders}

Write $a_{H,n}(z)=[\xi^n]g_H(\xi,z)$ and
$c_{H,n,j}=[z^j]a_{H,n}$. The coefficients are first defined near zero using finite laws. We estimate them by circles with radii close to $2\pi/(Mn)$.

\subsection{A bound for all degrees}

In an outer pair of \eqref{eq:outer} with branching degrees $k_1,k_2$ use the lengths
\[
         A_1=L_{k_1}+\ell+1,\qquad A_2=L_{k_2}+r+1,
                     \qquad G=b-A_1-A_2.
\]
Assume for now $G\ge C_1/2$. Then $S,Y$ belong to the half-planes with lengths $A_1,A_2$. By the addition formula
\begin{equation}\label{eq:Deltahp}
 |\lambda-1+S+Y|^{-1}
       \le C M A_2(1+A_2/G).
\end{equation}
Indeed $Q(S)+Q(Y)=2\omega(\lambda-1+S+Y)/(e^z-1)$. If $A_1+A_2\le b/2$ the sum of the two cotangents is at least $c b/A_2$. Otherwise
\[
 \frac{\sin(\pi G/b)}{\sin(\pi A_1/b)\sin(\pi A_2/b)}
 \ge \frac{2bG}{\pi^2(G+A_2) A_2}.
\]
The zero case follows by a limit. Lemma~\ref{lem:series} bounds $Y$ by a constant. It also bounds $S$ unless the first shift is zero, in which case $S=u$. In every case $\Re(\sigma(\lambda+S))\ge1/2$ for small $|z|$ by the half-plane bound. The logarithm from zero is bounded by $C\Lambda(u)$. In \eqref{eq:Scalars} use
\[
   W=Y-\frac{Y(\lambda-1+Y)}{\lambda-1+S+Y},\qquad
   \lambda U=1+\frac{(\lambda-1)(Y-1)}{\lambda-1+S+Y}
\]
to avoid a factor growing with $S$. These estimates apply throughout the disk whenever the length conditions hold at its outer radius. They also show holomorphy there by continuation from zero.

\begin{lemma}\label{lem:holp}
There is a positive constant $L_*$ depending on $M$ and the offspring law such that, for all heights $H$ and degrees $n$,
\begin{align}
       |a_{H,n}(z)|&\le P_M^{n+1}
                   &&\left(|z|\le \frac{2\pi}{M(n+L_*)}\right),\label{eq:coarse}\\
       |c_{H,n,j}|&\le P_M^{n+1}\left(\frac{M(n+L_*)}{2\pi}\right)^j.
                    \label{eq:rough}
\end{align}
For $M$ sufficiently large one has
\begin{equation}\label{eq:series}
      b_{g,j}=\lim_{H\to\infty}\sum_{n\ge0} e^{-An}c_{H,n,j}.
\end{equation}
\end{lemma}

\begin{proof}
For large $n$ take $b\ge n+C_1$. All inner lengths are allowed by Lemma~\ref{lem:branch}. Since each $L_k\le 2C_0+k$, the outer bound \eqref{eq:Deltahp} holds for all terms through degree $n$. In a factor of degree $l$ it costs at most $C M(l+2C_0+1)^2$. This remains true if the outer shifts are capped. After applying the tensor estimate and Lemma~\ref{lem:major}, summation over the two branching degrees, the two outer indices and a possible distinguished index gives a bound $P_M^{l+1}$. The remainders are averaged at cost one.

At degree zero the denominators $e^z A_{U,H}$ and $A_{W,H}$ have reciprocal bounded by $P_M$. Indeed at zero bias coordinate $z=0$ the first is one and the second is bounded below by $c/M$ since both escapes are bounded below by $c/M$ under the remainder law. The order-zero perturbation estimate and the bounded remainders preserve these bounds up to a constant factor on a sufficiently small disk in terms of $M$. For the ratios use the identity
\begin{equation}\label{eq:quotexpand}
 \frac{N}{D_0+D_+}=g_0+
    \frac{N_+-g_0D_+}{D_0}\sum_{r\ge0}(-D_+/D_0)^r,
       \qquad g_0=N_0/D_0,
\end{equation}
where subscripts zero and plus denote the constant and positive parts in $\xi$. The number of ordered compositions of $n$ is at most $2^n$, giving the polynomial base in \eqref{eq:coarse}. For small $n$ run the estimates to a larger fixed degree bound, using the costs for the actual factor degrees, and increase $L_*$ so all required disks are sufficiently small. Cauchy's bound proves \eqref{eq:rough}.

At each finite height all unnormalized averages are polynomials in $\xi$ with coefficients holomorphic near $z=0$. At zero the preceding bounds on denominator coefficients and constant terms show that the denominators have no zero for $|\xi|<1/P_M$ after increasing $P_M$. The Taylor coefficients of the ratios in $z$ are rational functions of $\xi$ with denominators given by powers of those at zero. Thus for $M$ large the series for each such coefficient converges to its value at $\xi_*=e^{-A}$, since $A=M\alpha$. Lemma~\ref{lem:approx} proves \eqref{eq:series}.
\end{proof}

\subsection{The endpoint coordinate}

We need more precise estimates when almost all the degree is spent on the outer length. For an input $u$ of degree $k$ put
\[
     t_z(u)=\frac1z\log(1+(e^z-1)/u),\qquad t_0(u)=1/u .
\]
Choose $\eta'=(1+\eta)/2$. If $k$ is ordinary and $(C_0+k)/b$ is sufficiently small, then on $\cD(L_k)$
\begin{equation}\label{eq:enddomain}
        t=t_z(u)\in\mathcal E_k
       :=\{t:\Re t>0,\ |t|< M(2C_0+\eta' k)\},
       \qquad |t|\asymp1/|u|.
\end{equation}
Indeed $\Re Q>\cot(\pi L_k/b)$ is large and
\[
        t_z(u)=\frac{2}{|z|}\int_0^1
                   \frac{Q}{Q^2-s^2\omega^2}\,ds .
\]
The integrand is the mean of $(Q\pm s\omega)^{-1}$ and is $Q^{-1}(1+O(|Q|^{-2}))$. Its real part is positive. The formula gives
$|t|/M\le L_k(1+O((L_k/b)^2))$, proving the bounds. At zero the same assertions are immediate.

For a fixed $k$, denote by $\gamma_{H,k,z}$ the order-$k$ coefficient of the branching law pushed forward by $t_z$, with all indices allowed up to the cap. Use the norm on $\mathcal E_k$ with weight $\Lambda(1/t)$. Then for small $|z|$ depending on $M,k$,
\begin{equation}\label{eq:freeze}
    \|\gamma_{H,k,z}\|^*\le P_M^{k+1},\qquad
    \|\gamma_{H,k,z}-\gamma_{H,k,0}\|^*\le C_{M,k}|z|.
\end{equation}
Here and subsequently constants subscripted by $M$ may depend on the original offspring law. To see this, run Lemma~\ref{lem:major} with the degree bound large relative to $k$ so there is no distinguished length through order $k$. The composition of a fixed test with $t_z$ has bounded norm by \eqref{eq:enddomain}. At finite height and cut-off the resulting evaluations are holomorphic in a common disk, so Cauchy's estimate gives the second bound. No convergence of complex probability laws as the cut-off increases is required.

In these coordinates put $L=M\ell+1+I_1+t_z(u)$ and $R=Mr+1+I_2+t_z(w)$, now measured in single vertices, and $P=L+R-1$. Thus $X=(e^z-1)/(e^{Lz}-1)$ and likewise for $Y$. Substitution gives
\begin{align}
 W(L,R)&=\frac{e^z-1}{e^{Pz}-1},\label{eq:w}\\
 U(L,R)&=\frac{e^{Lz}+e^{Rz}-1-e^z}{e^z(e^{Pz}-1)},\label{eq:u}\\
 V(L,R)&=W(L,R)F(L),\qquad
       F(L)=\int_0^1\frac{z}{1-e^{-(L-s)z}}\,ds.\label{eq:Fint}
\end{align}
The integral specifies the logarithmic branch.

\subsection{Terms with a given longest length}

Write $s_v=1$, $s_h=0$, $K=j/n$ and $Q_{g,n,j}=n^{s_g}(Mn/(2\pi))^j$. We use $K\in[A/2,2A]$ and $H>n$. After \eqref{eq:quotexpand} every degree-$n$ product has total inner and outer length $n$, and at most one length exceeds $.6 n$.

\begin{proposition}\label{prop:err}
For $M$ sufficiently large the contribution to $c_{H,n,j}/Q_{g,n,j}$ with all lengths at most $.6 n$ tends to zero uniformly as $n\to\infty$. For a given length $q=n-m>.6 n$ the corresponding contribution is bounded by
\begin{equation}\label{eq:err}
                       C_M P_M^m e^{-\delta K m}.
\end{equation}
The geometric bound is summable uniformly in $K,H$.
\end{proposition}

\begin{proof}
If all lengths are at most $.6n$, take $b=(1-\delta)n$ on the circle. In every outer factor
\[
         A_1+A_2\le2C_0+2+(.6+.4\eta)n .
\]
Thus the estimates for \eqref{eq:coarse} apply. Cauchy's bound after normalization gives $P_M^{n+1}(1-\delta)^j$, which tends to zero since $K\ge M\alpha/2$.

For one inner length $q$ take $b=B_m$ on the circle. In the factor containing it put the two endpoints in the order which gives the ordinary endpoint the label $A_2$ for the purpose of estimating the symmetric denominator. Then $A_2\le C_0+m+1$. If the first endpoint uses the exceptional budget, $G\ge C_1-3C_0-2+(\epsilon-\delta)m$. Otherwise at least $q$ has been spent in an ordinary branching degree, and $G\ge C_1-2C_0-2+(1-\eta)q-\delta m$. Thus \eqref{eq:Deltahp} costs at most $C M(C_0+m+1)^2$. All shifts and logarithms satisfy the earlier bounds. Lemma~\ref{lem:major} charges the distinguished branching input only for its residual degree.

For clarity, removing $q$ leaves total degree $m$ distributed among the other factors and the remaining inputs of the selected factor. There are at most exponentially many ordered compositions with a distinguished position. For any ordinary factor of degree $l\ge1$ the outer split and the two branching degrees give at most $(l+1)^4$ choices, whose product is at most $C^m$. The selected inner factor gives at most $2(m+1)^4$ choices. The scalar multipliers from the quotient cost at most $P_M^{m+1}$. We obtain
\begin{equation}\label{eq:msum}
       P_M^{m+1}(B_m/n)^j\le P_M^{m+1} e^{2A C_1-\delta K m}.
\end{equation}

Finally let $q$ be an outer length. There are now $q+1$ choices of its split. On $b=B_m$ one has $G\ge C_1-2C_0-2+(1-\eta-\delta)m$ for that factor. If $m\ge\delta' n$ for a fixed small $\delta'>0$, all costs polynomial in $n$, including the split, are absorbed by $P_M^{m+1}$, and \eqref{eq:msum} applies. It remains to treat $0\le m<\delta'n$.

Set $z_\theta=2\pi e^{i\theta}/(M B_m)$ and
\[
        y=\frac{m+1}{n}+\dist(\theta,\pi/2+\pi\mathbb Z).
\]
On $|z-z_\theta|\le c|z_\theta|y$ with $c$ small, the branching estimates and \eqref{eq:enddomain} apply to all the remaining indices. Indeed their total degree is at most $m$, so one may use the degree bound $n$, no distinguished inner length, and $b\ge(1-\delta)n$. Choose $\delta'$ sufficiently small in terms of the constants in \eqref{eq:enddomain}. Use \eqref{eq:w}--\eqref{eq:Fint} for the selected pair, with $t_1,t_2$ in the indicated $\mathcal E_{k_i}$, $k_1+k_2\le m$. We claim
\begin{equation}\label{eq:local}
 |W|+\frac{|V|}{\Lambda(1/t_1)}
                    \le\frac C{Mny},\qquad |U|\le \frac C y .
\end{equation}
For $P/M$ and $(L-s)/M$, $0\le s\le1$, the real parts are positive, the imaginary parts have modulus at most $4C_0+\eta'm$, and their moduli are at most $q+4C_0+3+\eta'm$. The radial gap from $B_m$ is at least $c'(m+1)$. Thus $Pz_\theta$ and $(L-s)z_\theta$ stay at distance at least $c''y$ from $\pm2\pi i$. For angles within a fixed large multiple of $(m+1)/n$ of the two imaginary directions use the radial gap. Otherwise use the distance from the rotated positive real ray, subtracting at most $C(C_0+m)/n$ for the imaginary parts. These estimates persist on the local disks by decreasing $c$. Higher nonzero multiples stay a fixed distance away. Also $|P|> Mq$, so $Pz$ stays away from zero. When $(L-s)z$ is near zero, bound the integrand by $C/|L-s|$ and use
\[
     \int_0^1\frac{ds}{|L-s|}
             \le C\bigl(1+\log(1+1/|t_1|)\bigr)
\]
from $\Re t_1>0$. Off that region the bound is $C/(Mny)$. This proves \eqref{eq:local}, including the logarithm, with holomorphy on the entire inner disk following from the radial gaps.

With the $q+1$ splits the total for this $m$ is bounded by $P_M^{m+1} n^{s_g}/y$. Here the dimension ratio uses only $W,V$, and the weight in \eqref{eq:local} is allowed by \eqref{eq:enddomain}. Cauchy's estimate gives the angular derivative bound $P_M^{m+1}n^{s_g}/y^2$. Integrating by parts once in the coefficient integral gives after normalization at most
\[
 P_M^{m+1}(B_m/n)^j\frac1j
                \int_0^{2\pi}\frac{d\theta}{y^2}
          \le \frac{C P_M^{m+1}}{K(m+1)}e^{2A C_1-\delta K m}.
\]
This proves \eqref{eq:err}. Since $\delta>0$ is fixed and $A=M\alpha$, any of the polynomial bases above satisfies $P_M e^{-\delta A/2}<1$ for sufficiently large $M$.
\end{proof}

\section{The leading contribution of a long chain}\label{sec:res}

Fix $m\ge0$ and put $q=n-m$. The limits below are uniform in $K=j/n\in[A/2,2A]$ and $H>n$. The offspring cut-off and the cap are still finite. Only after the final summation will they be removed.

\subsection{An inner chain}

\begin{lemma}\label{lem:inside}
The contribution of an inner length $q$ to $c_{H,n,j}/Q_{g,n,j}$ tends to zero.
\end{lemma}

\begin{proof}
Use $z=2\pi e^{i\theta}/(M(n+C_1))$. By \eqref{eq:msum} all terms in question have bounded total norm depending only on $M,m$ and the law. Fix $\theta\ne\pi/2,3\pi/2$. At the branching vertex where $q$ first occurs, the two shifts $T_{M q+I+1}$ and $T_{M(q-1)+I+1}$ in \eqref{eq:tel} tend uniformly to zero on the possible input domains. In fact those inputs have degree at most $m$ and their real parts after multiplication by $\sigma$ are bounded below by $c_{M,m}>0$. Divide \eqref{eq:T} by the input and use $e^{(M q+I+1)z}\to\exp(2\pi e^{i\theta})\ne1$, with the same limit for the other shift.

Every sibling contributes real part at least $c'_{M,m}>0$ after multiplication by $\sigma$, by the half-plane estimate at bounded degree. If the output has exceptional budget its threshold in \eqref{eq:hp} is negative for large $n$, and for ordinary budget the threshold is $O_M(1/n)$. For fixed $D$ the output thus stays strictly inside its domain also after the long input is replaced by zero, with bounded modulus. Cauchy's estimate for a test of norm one gives a change $o(1)$. After the replacement the difference of the shifts vanishes. This proves the estimate for bounded $D$ by the tensor bound. For all $D$ the proof of Lemma~\ref{lem:tensor} gives the integrable majorant $C_{M,m}\Lambda(D)$ after summing over slots, since the number of nonconstant inputs is at most $m+1$. Its tails tend to zero uniformly under the offspring cut-off.

For an occurrence farther down the tree, iterate the linear terms as in Lemma~\ref{lem:major}. Their sum costs a bounded factor. Each other term with a marked subtree uses a strictly smaller residual degree, so induction from residual degree zero to $m$ preserves the $o(1)$ estimate. This proves pointwise convergence to zero for the selected part of the scalar product. Cauchy's formula and dominated convergence now apply, since $((n+C_1)/n)^j$ stays bounded.
\end{proof}

\subsection{Residues for a given pair of endpoints}

Let $u=1+I_1+t_1$, $w=1+I_2+t_2$, with $t_i\in\mathcal E_{k_i}$, $k_1+k_2\le m$. Put
\[
   P=Mq+u+w-1,\qquad
   S_J(z)=\sum_{\ell=0}^q J(M\ell+u,M(q-\ell)+w)
                      \quad(J=W,U,V).
\]
The endpoints in this subsection are fixed as $z$ varies.

\begin{lemma}\label{lem:poles}
Write $E_K(u,w)=\exp(K((u+w-1)/M-m))$. Uniformly in the indicated endpoints,
\begin{align}
 \frac{[z^j]S_W}{(Mn/(2\pi))^j}
     &=-\frac{2}{M}\cos(\pi j/2) E_K(u,w)+o(1),\label{eq:SW}\\
 \frac{[z^j]S_U}{n(Mn/(2\pi))^j}
     &=-\frac{2}{\pi}\sin(\pi j/2) E_K(u,w)+o(1),\label{eq:SU}\\
 \frac{[z^j]S_V}{(Mn/(2\pi))^j}
     &=o(1)\Lambda(1/t_1).\label{eq:SV}
\end{align}
\end{lemma}

\begin{proof}
The first two sums are
\begin{align*}
 S_W(z)&=\frac{(q+1)(e^z-1)}{e^{Pz}-1},\\
 S_U(z)&=\frac{(e^{uz}+e^{wz})(e^{M(q+1)z}-1)/(e^{Mz}-1)-(q+1)(1+e^z)}
                  {e^z(e^{Pz}-1)} .
\end{align*}
On $|z|=3\pi/(Mn)$ the factor $e^{Pz}-1$ stays away from zero for large $n$. The only possible poles inside are $\zeta_\pm=\pm2\pi i/P$, since the origin is removable. The integrals on the outer circle are exponentially small after normalization. The residues of $S_W$ are $(\zeta_\pm/M)(1+O_{M,m}(1/n))$. Those of $S_U$ are $-2/M+O_{M,m}(1/n)$ since $M(q+1)\zeta_\pm=\pm2\pi i+O_{M,m}(1/n)$. Summing minus the residues multiplied by $\zeta_\pm^{-j-1}$ gives \eqref{eq:SW} and \eqref{eq:SU} using $(P/(Mn))^j=E_K(u,w)+o(1)$.

For $V$ the logarithms can have singularities inside the outer circle. On the inner circle $|z|=2\pi/(M(n+C_1))$ use \eqref{eq:Fint} to write
\[
       S_V(z)=\frac{e^z-1}{e^{Pz}-1}
           \sum_{\ell=0}^q\int_{M\ell-1}^{M\ell}
                   \frac{z}{1-e^{-(s+u)z}}\,ds .
\]
The intervals have disjoint interiors and lie in $[-1,Mq]$. The integral of the absolute value over this full interval is $O_{M,m}(\log(n+1)+\Lambda(1/t_1))$. Indeed the distance of $(s+u)z$ from zero is $|s+u||z|$, and its distance from the other multiples of $2\pi i$ is at least $c(1+Mq-s)|z|$ by $|u|\le M(1+2C_0+\eta'm)$. Integrate the two reciprocal bounds, using $\Re t_1>0$ at the lower endpoint. The first factor in the display has angular mean in modulus at most $C_{M,m}\log(n+1)/n$ by the proof of \eqref{eq:local}. Since $((n+C_1)/n)^j$ stays bounded, Cauchy's formula proves \eqref{eq:SV}.
\end{proof}

\subsection{Reassembling the two endpoint laws}

Let $\bar\gamma_H(\xi,z)$ be the branching law $\mu_H$ pushed forward by $u\mapsto1+I+t_z(u)$ with an independent remainder $I$. At fixed coefficient order this denotes the pushforward on the domains in \eqref{eq:enddomain}. Put $G_{g,H}(\xi)=g_H(\xi,0)$ and write $D_{g,H}(\xi,z)$ for the normalized denominator from \eqref{eq:outer}, including the factor $e^z$ for speed. Since $U=1$ at zero,
\begin{equation}\label{eq:den}
     D_{v,H}(\xi,0)=(1-\xi)^{-2},\qquad
     D_{h,H}(\xi,0)=G_{v,H}(\xi)(1-\xi)^{-2}.
\end{equation}
Set
\[
 L_v(j)=\frac2\pi\sin(\pi j/2),\qquad
 L_h(j)=\frac2M\cos(\pi j/2).
\]
For $\xi_K=e^{-K}$ define the amplitude
\begin{equation}\label{eq:amplitude}
       \mathcal A_{g,H}(K)=
       \frac{G_{g,H}(\xi_K)}{D_{g,H}(\xi_K,0)}
        e^{-K/M}\bigl(\bar\gamma_H(\xi_K,0)(u\mapsto e^{K u/M})\bigr)^2 .
\end{equation}

\begin{proposition}\label{prop:low}
For $M$ sufficiently large these amplitudes are uniformly bounded and equicontinuous on $[A/2,2A]$. We have
\begin{equation}\label{eq:mix}
      \frac{c_{H,n,j}}{Q_{g,n,j}}
            =L_g(j)\mathcal A_{g,H}(K)+o(1)
\end{equation}
uniformly on that range and for $H>n$. Moreover
\begin{equation}\label{eq:actual}
 \begin{aligned}
   \lim_{H\to\infty}\mathcal A_{v,H}(A)
        &=v(1)\,p M^2(1-p)^2 M_p^2,\\
   \lim_{H\to\infty}\mathcal A_{h,H}(A)
        &=\frac{h(1)}{v(1)}\,p M^2(1-p)^2 M_p^2 .
 \end{aligned}
\end{equation}
\end{proposition}

\begin{proof}
Fix $m\ge0$ and $q=n-m$. To select this outer length multiply the corresponding summands of the numerator and denominator by the same new variable and differentiate at one. At most one such length occurs at degree $n$. The quotient rule gives its contribution as
\begin{equation}\label{eq:mark}
 [\xi^m]\frac1{D_{g,H}(\xi,z)}
  \sum_{\ell=0}^q\iint
      \mathcal K_{g,H}(M\ell+u,M(q-\ell)+w)
              \,d\bar\gamma_H(u)\,d\bar\gamma_H(w),
\end{equation}
where both laws use $(\xi,z)$ and
\[
    \mathcal K_{v,H}=W-e^z v_H(\xi,z)U,\qquad
    \mathcal K_{h,H}=V-h_H(\xi,z)W .
\]

In \eqref{eq:mark} replace the endpoint laws, scalar ratios, denominators and separate multiplier $e^z$ by their values at $z=0$, keeping the $z$ dependence inside $W,U,V$. After extraction of $[z^j]$ and division by $Q_{g,n,j}$ the error is $o(1)$ uniformly in $H>n$. Indeed on $|z|=2\pi/(M(n+C_1))$, the kernels in the summands have weighted norms at most $C_{M,m} n^{s_g-1}/y$ by \eqref{eq:local}. At each fixed $z$ compare the two actions on these same tests by \eqref{eq:freeze}. The scalar replacements through degree $m$ likewise cost $O_{M,m}(|z|)$ by \eqref{eq:coarse} and Cauchy's estimate at fixed degree, also applied to the reciprocal series. There are $q+1$ summands. After integration the normalized error is at most $C_{M,m}\log(n+1)/n$.

Sum over $\ell$ before applying the endpoint functionals. The uniform errors in Lemma~\ref{lem:poles} remain $o(1)$ under these bounded fixed-order functionals. For speed the term $S_W$ has lower order by a factor $n$, and for dimension $S_V$ is negligible. The result for this $m$, up to $o(1)$, is
\[
 L_g(j)e^{-K(1/M+m)}
       [\xi^m]\frac{G_{g,H}(\xi)}{D_{g,H}(\xi,0)}
           \bigl(\bar\gamma_H(\xi,0)(u\mapsto e^{K u/M})\bigr)^2 .
\]
Lemma~\ref{lem:inside} disposes of the inner placement. Proposition~\ref{prop:err} permits summation over $m$.

For completeness, the resulting infinite series converges uniformly in $H$. At $z=0$ use \eqref{eq:budget} and $\Re u>1/(ML_k)$ for a branching input of order $k$ to get
\[
 \bigl|[\xi^k]\bar\gamma_H(\xi,0)(u\mapsto e^{K u/M})\bigr|
          \le P_M^{k+1}\exp\bigl(|K|(1+C_0+\eta k)\bigr).
\]
This uses Lemma~\ref{lem:major} with a degree bound large compared to $k$ to give ordinary budgets for all its indices. The bound applies to the capped law at every order. The scalar coefficients of $G_{g,H}$ and $1/D_{g,H}$ have bounds $P_M^{k+1}$ by the proof of Lemma~\ref{lem:holp}. On a complex neighborhood of $[A/2,2A]$ we have $\Re K-\eta|K|>(1-\eta)A/4$. For $M$ large this gives uniform convergence of the evaluated series and a uniform bound there. Thus \eqref{eq:mix} holds and Cauchy's estimate gives equicontinuity.

At $K=A$ the evaluation of the endpoint functional equals
\[
      \E e^{\alpha I}\cdot \E_{\xi_*}
               [e^{\alpha/X_H}\mid\text{branching root}],
\]
where $X_H$ starts at the branching vertex before adding the independent initial chain. This uses only the actual probability law. Choose $\kappa>0$ with $(1+\kappa)\eta<1$. The same coefficient bound with $K=(1+\kappa)A$ in the test and $\xi=e^{-A}$ in the law gives a uniform bound on $\E[e^{(1+\kappa)\alpha/X_H}\mid\text{branching root}]$ after increasing $M$. By Lemma~\ref{lem:approx} and its coupling $X_H$ converges in probability to the true branching escape at one. Uniform integrability thus gives $M_p<\infty$ and convergence of the displayed moment. Finally
\[
          \E e^{\alpha I}=\frac{M(1-p)}{1-\xi_*}.
\]
Using $e^{-A/M}=p$, \eqref{eq:den} and the convergence of the two real ratios proves \eqref{eq:actual}.
\end{proof}

\section{Summation over chain lengths}\label{sec:sum}

\begin{proof}[Proof of Theorem~\ref{th:Borel}]
Fix $M$ sufficiently large in the preceding estimates. Recall $A=M\alpha$. By \eqref{eq:series},
\[
             b_{g,j}=\lim_{H\to\infty}\sum_{n\ge0} e^{-A n} c_{H,n,j}.
\]
In the central range $j/(2A)\le n\le2j/A$ the ratio $K=j/n$ lies between $A/2$ and $2A$. For each $j$ take $H>2j/A$ before passing to the limit. Proposition~\ref{prop:low} then applies throughout this range.

Outside it use \eqref{eq:rough}. Since $\log P_M\le .01 A$ for sufficiently large $M$, on dividing by $(j/(2\pi e\alpha))^j$ and writing $x=A(n+L_*)/j$, the bound becomes
\[
             C_M\exp\bigl(j(\log x+1-.99x)\bigr).
\]
For large $j$, outside the central range either $x\le .55$ or $x\ge 1.95$. On both intervals $\log x+1-.98x\le-c$ for an absolute $c>0$. The remaining factor $e^{-.01 A(n+L_*)}$ is summable. Thus the tail is exponentially small relative to $j! R_p^{-j}$.

For any fixed integer $s$,
\begin{equation}\label{eq:gamma}
         \sum_{n\ge1} e^{-A n}n^{j+s}
                 \sim \frac{(j+s)!}{A^{j+s+1}} .
\end{equation}
Indeed the error in replacing the sum by the integral on $[0,\infty)$ is at most twice the maximum of the integrand by unimodality. Its ratio to the integral tends to zero by Stirling's formula. Under these weights $j/n$ concentrates at $A$. For example, applying \eqref{eq:gamma} also with the power increased by one and by two shows that the mean square of $n/j-1/A$ tends to zero. Uniform equicontinuity and boundedness of $\mathcal A_{g,H}$ allow its replacement by $\mathcal A_{g,H}(A)$ under this average with error $o(1)$ independent of $H$. Thus Proposition~\ref{prop:low}, the tail estimate and \eqref{eq:gamma} give
\[
  b_{g,j}=\frac{(j+s_g)!}{R_p^j}
       \left(\frac{L_g(j)}{A^{1+s_g}}\lim_{H\to\infty}\mathcal A_{g,H}(A)+o(1)\right).
\]
For speed the factor $M^2$ in \eqref{eq:actual} cancels against $A^2$. For dimension it cancels against one power of $M$ in $A$ and the other in $L_h(j)$. This proves \eqref{eq:constants}--\eqref{eq:even}. Both constants are positive by \eqref{eq:ratios} at one, since $W>0$ and $F>0$.

It remains to pass from $z$ to $\lambda-1$. Put $B_j=b_{g,j}/j!$, $A_j=g^{(j)}(1)/(j!)^2$, and $\phi(x)=\log(1+x)$. Formal composition of Taylor series gives for $j\ge1$
\[
   A_j=\sum_{m=0}^{j-1} T_{j,m}B_{j-m},\qquad
   T_{j,m}=\frac{(j-m)!}{j!}[x^m]\left(\frac{\phi(x)}x\right)^{j-m}.
\]
The coefficients of $\phi(x)/x$ are bounded by one in absolute value, so
\[
        |T_{j,m}|\le\frac{(j-m)!}{j!}\binom{j-1}{m}\le\frac1{m!}.
\]
For fixed $m$, the highest power in $j$ of the coefficient before multiplication by the factorial ratio comes from choosing $m$ linear terms. Hence $T_{j,m}\to(-1/2)^m/m!$. By \eqref{eq:odd}--\eqref{eq:even}, $|B_j|\le C(j+1)^{s_g} R_p^{-j}$. After normalizing by $(j+1)^{s_g}R_p^{-j}$, the term of index $m$ is bounded by $C R_p^m/m!$. On each residue class of $j$ modulo four, dominated convergence therefore gives \eqref{eq:phase}, using
\[
 \sum_{m\ge0}\frac{(-R_p/2)^m}{m!} i^{-m}=e^{iR_p/2}.
\]
Finally multiply \eqref{eq:phase} by $(j+1)^{s_g}(ir)^j$ and sum for $0<r<1$. The terms with an alternating sign remain bounded, since their sums involve $(1+r)^{-1-s_g}$. The nonalternating terms have sum $(1-r)^{-1-s_g}$ times $i C_v e^{-iR_p/2}/2$ or $C_h e^{-iR_p/2}/2$, respectively. The errors are $o((1-r)^{-1-s_g})$ by splitting at a fixed sufficiently large index. This proves \eqref{eq:borelv} and \eqref{eq:borelh}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
The case $p=0$ follows from Section~\ref{sec:disk}. If $p>0$, Lemma~\ref{lem:approx} gives smoothness. The coefficient bounds in the last proof give radius at least $R_p$ for each $\widehat{\mathcal B}_g$. The divergence on the imaginary radii gives equality. The Cauchy--Hadamard formula is exactly \eqref{eq:exact}. Theorem~\ref{th:disk} gives Taylor radius at least $1-a$ at $0\le a<1$. A larger radius would give an analytic continuation to one along the real interval. By smoothness its derivatives at one would be those of $g$, contradicting \eqref{eq:exact}.
\end{proof}

\section{The averaged escape at simple random walk}\label{sec:mean}

Write $e(\lambda)=\E X$ for the probability of avoiding an extra parent, averaged over the tree. The first problem at the end of \cite{Sh} asks about this average beyond the minimum offspring number. We treat the boundary point $\lambda=1$ when that minimum is one. The coefficient scale is smaller than for the other two averages, and now a long chain can contribute at every depth.

Index a chain by the branching vertex at its lower end. This includes the initial chain. At $\lambda=1$ write $J_u=L_u+1$ for the full length at vertex $u$, including one step for the branching vertex. Between branching vertices the escape entering the preceding generation is $T_{J_u}(S_u)$, with $T_j(t)=t/(1+jt)$. For a path from the first branching vertex to a vertex $u$ in branching generation $l$, let $G_u(t)$ be the root escape when this last input $T_{J_u}(S_u)$ is set to $t$, keeping all the ancestors' other inputs fixed. Thus $G_u$ composes $l$ maps $t\mapsto T_J(s+t)$ with $s$ the sum from the siblings. Write
\[
        G_u(t)=G_u(0)+g_u\frac{t}{1+r_u t}.
\]
For the initial chain $G_u$ is the identity. In all cases $0<g_u\le1$ and $r_u\ge0$.

\begin{theorem}\label{th:mean}
If $p>0$, then
\[
       \mathcal T=\sum_{l\ge0}\E\sum_{|u|=l}g_u e^{\alpha r_u}<\infty,
               \qquad C_e=-2(1-p)M_p\mathcal T<0 .
\]
For $j\to\infty$ the averaged escape satisfies
\begin{align}
      b_{e,j}&=\frac{(j-1)!}{R_p^j}\bigl(C_e\cos(\pi j/2)+o(1)\bigr),\label{eq:meanlog}\\
      \frac{R_p^j e^{(j)}(1)}{j!(j-1)!}
              &= C_e\cos(\pi j/2+R_p/2)+o(1),\label{eq:meanphase}\\
 \lim_{r\uparrow1}
       \frac{\widehat{\mathcal B}_e(iR_p r)}{\log(1/(1-r))}
              &=\tfrac12 C_e e^{-iR_p/2}.\label{eq:meanradial}
\end{align}
Its Taylor radius at one is zero and at each $0\le a<1$ is $1-a$.
\end{theorem}

\begin{proof}
Use the approximations of Section~\ref{sec:block} and expand every chain, including the initial one, by \eqref{eq:tel}. Denote the averaged escape by $e_H(\xi,z)$. The real convergence with derivatives in Lemma~\ref{lem:approx} applies directly to it. The bound \eqref{eq:coarse} applies with the same form of polynomial base, since the last escape is a single $T_j$ with $j\ge1$, bounded by Lemma~\ref{lem:series}. This gives \eqref{eq:series} for $e$ as well. The normalization for a mixed coefficient of degree $n$ and order $j$ is now
\[
                          Q_{e,n,j}=n^{-1}(Mn/(2\pi))^j.
\]
As before, terms with every length at most $.6n$ contribute at most $nP_M^{n+1}(1-\delta)^j$ after normalization in the central range.

\subsection*{The marked difference}

Let $q=n-m>.6n$. At generation $l$ select one chain and replace its law by the difference of the two shifts of index $q$ in \eqref{eq:tel}, omitting the factor $\xi^q$. All other chains keep their ordinary capped laws. Sum the resulting changes of the root escape over the possible chains at generation $l$, take expectation, and extract $[\xi^m]$. Call the result $B_{H,l,q,m}(z)$. We define this insertion also for $q>H$, leaving the other caps unchanged. For $H>n$ the sum over $0\le l\le H$ is exactly the contribution of index $q$ to $[\xi^n]e_H$.

There is a number $\beta>1$, depending on $M$, such that on $|z|=2\pi/(M B_m)$, with $y$ as in the proof of \eqref{eq:local},
\begin{equation}\label{eq:markbound}
     \sum_{l=0}^H \beta^l |B_{H,l,q,m}(z)|
                      \le \frac{P_M^{m+1}}{n^2 y^2}.
\end{equation}
Here and below the estimates on the selected terms apply to arbitrary $H$. We give the details to account for the extra factor $1/n$.

At the selected slot, write $J=Mq+I+1$. On the input domain the two values $T_J(v),T_{J-M}(v)$ differ by at most $C/(Mn^2y^2)$. For $m<\delta'n$ use
\[
       T_J(v)=\frac{e^z-1}{\exp((J+t_z(v))z)-1}.
\]
The two denominators are bounded below by $cy$ as in \eqref{eq:local}, and their difference is $O(1/n)$. For $m\ge\delta'n$ the two values are $O(1/(Mn))$ by \eqref{eq:seriesabs}, since $b-J/M-L_{k_1}\ge c m$ for an input degree $k_1\le m$. The identity $T_J=T_M\circ T_{J-M}$ then gives the same difference bound by \eqref{eq:T}.

At its first branching sum the segment joining these values, translated by the other inputs, has distance at least $c/(M(C_1+m))$ from the boundary of the output half-plane. To verify this, take $\ell_1=q$ in Lemma~\ref{lem:branch}. On the present circle $b=B_m$, $k\ge q>.6n$. If $h=k-q\le m/4$, the first pair of cotangents sums to at least $1/\sin(2\pi a_2/b)$, the target cotangent is negative, and $a_2\le m/4+C_0+1<.11 b$. The surplus in \eqref{eq:cot} is at least $cb/(C_1+m)$. If $h>m/4$, then, with $r$ the total degree in the other inputs as there,
\[
            L_k-a_1\ge C_0-1+\epsilon m+\eta r.
\]
Use $\eta r$ to compensate the siblings with $a_i>b/4$ as in that proof. The remaining gap gives a surplus at least $cb/(C_1+m)$, since $b-a_1\le C_1+m$ and the derivative of $-\cot(\pi t/b)$ on $[a_1,L_k]$ is at least $b/(\pi(C_1+m)^2)$. This proves the distance assertion by \eqref{eq:hp}.

Consequently the test difference at that vertex costs an extra factor at most $C M(C_1+m)\Lambda(D)$ times the shift difference when $D$ is at most a fixed large multiple of the number of nonconstant slots. If $D$ is larger, keep the selected difference as one of the mixed differences in Lemma~\ref{lem:tensor}, integrating on the segment between the two values. That slot now contributes the length of this segment in place of an absolute constant. The other terms in the estimate are unchanged. If the initial chain itself is selected, no test is needed. At the top, an ordinary unmarked $T_j$ has bounded norm, with any shifted differences charged for their degree as before.

Propagate the selected term upward by the proof of Lemma~\ref{lem:major}, inserting a factor $\beta$ for each preceding level. In Lemma~\ref{lem:linear} choose $\beta^{r_0}\le 1.1$ so that the weighted linear iterations still have a polynomial bound. Each splitting with one marked input costs at most a further $\beta$ in the scalar majorant. More explicitly, the resulting majorant is bounded by the coefficient linear in a new variable for the marked slot in \eqref{eq:majorant}, after enlarging $P$ to absorb these factors, multiplied by $C M(C_1+m)/(Mn^2y^2)$. Indeed at each splitting only the input with the mark continues its path and the other inputs have their original bounds. Summing over the positions of the mark and the residual degrees gives \eqref{eq:markbound}. Integrating on the circle gives
\begin{equation}\label{eq:meantail}
 \sum_{l=0}^H\beta^l\,\frac{|[z^j]B_{H,l,q,m}|}{Q_{e,n,j}}
             \le C_M P_M^m e^{-\delta K m},
\end{equation}
using $\int y^{-2}d\theta\le C n/(m+1)$.

\subsection*{The residue at a fixed depth}

For fixed $l,m$ consider the ancestors of a selected vertex $u$. Use $G_u,g_u,r_u$ also for their complex versions, defined by the same fractional linear identity. If an additional map $t\mapsto T_J(s+t)$ is composed on the right, the update is
\begin{equation}\label{eq:pathup}
       r'=\frac{a_J+r}{e^{Jz}+(a_J+r)s},
             \qquad g'=\frac{e^{Jz}g}{(e^{Jz}+(a_J+r)s)^2},
       \qquad a_J=\frac{e^{Jz}-1}{e^z-1}.
\end{equation}
The update begins with $g=1,r=0$. At the selected vertex put
\[
       w=I_u+1+t_z(S_u)-z^{-1}\log(1-r_u(e^z-1)).
\]
The change of root value when selecting its chain is exactly
\begin{equation}\label{eq:Gpole}
  \frac{g_u}{1-r_u(e^z-1)}
    \left(\frac{e^z-1}{e^{(Mq+w)z}-1}
           -\frac{e^z-1}{e^{(M(q-1)+w)z}-1}\right).
\end{equation}
This follows by applying $t\mapsto t/(1+r_ut)$ to the two escape values.

We justify freezing the law of $w$ and the multiplier before taking residues. For fixed $l,m$ the functional
\begin{equation}\label{eq:freezeG}
 f\longmapsto[\xi^m]\E_\xi\sum_{|u|=l}
            \frac{g_u}{1-r_u(e^z-1)} f(w)
\end{equation}
is holomorphic and uniformly bounded on a disk about zero, acting on holomorphic functions bounded by one on $|w|<C_{M,l,m}$. The expectation uses the finite tree and leaves out the selected block count. To see this, expand only through order $m$. All path shifts $J$ are at most $M(m+1)$ and each off-path input is a $T_j$ on an ordinary domain of degree at most $m$. For small $|z|$ each such input has bounded modulus and real part at least $c_{M,m}$ by Lemma~\ref{lem:series} and \eqref{eq:hp}. Thus $\Re s\ge c_{M,m}(D-1)$ at a path vertex. In \eqref{eq:pathup} write
\[
                 r'=1/(s+e^{Jz}/(a_J+r)).
\]
Inductively $\Re r\ge0$, $|r|\le C_{M,m}$, and the second summand in this last denominator has positive real part on a sufficiently small disk. Consequently each step multiplies $|g|$ by at most $C_{M,m}/D^2$, since $|a_J+r|$ is bounded below. Also $w$ stays bounded by \eqref{eq:enddomain}. These bounds persist on perturbing each $s$ by at most $c'_{M,m}(D-1)$.

For bounded $D$ at a path vertex the tensor estimates now suffice. For $D$ large compared to $m+1$, at most $m$ off-path slots are nonconstant. Integrate their mixed differences as in Lemma~\ref{lem:tensor}, keeping the order-zero siblings in the sum. The perturbation disks just described allow the derivative bound $r!(C_{M,l,m}/D)^r$ for $r$ such slots at that vertex, up to an overall constant for the bounded function. The disks may be used simultaneously at the $l$ vertices. This cancels the binomial choices of slots. The choice of the path itself costs one factor $D$ at each vertex, absorbed by the retained factor $C_{M,m}/D^2$ in $|g|$. The other allocations of $m$ over the path, off-path slots and terminal law are bounded in number in terms of $m,l$. Applying \eqref{eq:total} to those laws proves the asserted bound on \eqref{eq:freezeG}, uniformly in $H$.

Thus Cauchy's estimate gives an $O_{M,l,m}(|z|)$ change on replacing this functional by its value at zero. Use this on the circle $|z|=2\pi/(M(n+C_{M,l,m}'))$ with $C_{M,l,m}'$ large enough for the whole $w$ disk. For both fractions in \eqref{eq:Gpole} the supremum over $w$ has angular mean $O_{M,l,m}(\log(n+1)/n)$ by the argument of \eqref{eq:local}. Hence the normalized freezing error is $o(1)$. The single, unsummed version of the first residue calculation in Lemma~\ref{lem:poles} gives
\begin{equation}\label{eq:meanfixed}
 \frac{[z^j]B_{H,l,q,m}}{Q_{e,n,j}}
    =-\frac2M\cos(\pi j/2)(1-e^{-K})e^{-Km}\Gamma_{H,l,m}(K)+o(1)
\end{equation}
uniformly in $H$, where at $z=0$
\[
          \Gamma_{H,l,m}(K)=[\xi^m]\E_\xi\sum_{|u|=l}
             g_u\exp\!\left(\frac{K}{M}(I_u+1+1/S_u+r_u)\right).
\]
Indeed each residue for the first fraction is $\zeta_\pm/(Mn)$ times $1+O_{M,l,m}(1/n)$, with $\zeta_\pm=\pm2\pi i/(Mq+w)$, and reducing $q$ by one supplies the factor $e^{-K}$.

\subsection*{Summation over the marked generation}

For fixed $H,m$ let $n$ tend to infinity in \eqref{eq:meantail} through even $j$ with $j/n$ tending to any $K$ in the central range. The insertion was defined even when $q>H$. Equation \eqref{eq:meanfixed} now gives
\[
     \sum_{l=0}^H\beta^l e^{-Km}|\Gamma_{H,l,m}(K)|
                 \le C_M P_M^m e^{-\delta K m}.
\]
For fixed $l,m$ the functions of $K$ are equicontinuous by \eqref{eq:freezeG} at zero. We may sum \eqref{eq:meanfixed} over $m,l$ uniformly, by the last bound and \eqref{eq:meantail}. For $H>n$ this yields
\[
 \frac{[\xi^n z^j]e_H}{Q_{e,n,j}}
     =-\frac{2}{M}\cos(\pi j/2)\,\mathcal L_H^{\rm esc}(K)+o(1),
 \quad
 \mathcal L_H^{\rm esc}(K)=(1-e^{-K})\sum_{l,m}e^{-Km}\Gamma_{H,l,m}(K).
\]
These amplitudes are uniformly bounded and equicontinuous. At $K=A$ the finite polynomial evaluates at the true parameter. The remainder $I_u$ and the state $S_u$ are independent of the ancestors, so the $l$th summand, after summing over $m$ and including $1-e^{-A}$, is
\[
  M(1-p)\E[e^{\alpha/X_{H-l}}\mid\text{branching root}]
              \cdot\E\sum_{|u|=l}g_u e^{\alpha r_u}.
\]
Here $X_{H-l}$ denotes the branching escape at remaining height $H-l$ with the original cut-off and cap of this approximation. Its moment converges to $M_p$ for fixed $l$ by the same argument as in Proposition~\ref{prop:low}.

For fixed $l$ the last expectation converges to its infinite-tree value. We detail integrability. At $z=0$, \eqref{eq:pathup} gives $g'\le g$ and
\[
           r'\le r+J,\qquad
           r'\le\tfrac14(r+J+1/Y)
\]
for any sibling escape $Y$ in $s$, by the harmonic mean inequality. For the last step on the path this bounds $r_u$ by one quarter of the sum of the $l$ ancestor lengths and one inverse sibling escape. The latter is an independent geometric length plus an inverse branching escape, with capping in the finite trees. The geometric exponential moment is finite at every exponent below $\alpha$, and the branching exponential moment at $\alpha$ is bounded uniformly in the finite heights by the endpoint estimate. Consequently for any fixed $l\ge1$,
\[
                  \sup_H\E\sum_{|u|=l}g_u e^{2\alpha r_u}<\infty.
\]
Indeed, at each ancestor \eqref{eq:pathup} gives $g'/g\le(1+s)^{-2}$. Reserve one sibling for the inverse escape estimate above. Each remaining sibling has escape at least a fixed $c>0$ with probability at least $c$ independently, uniformly in the approximation. For example, couple from below by the ordinary escape with all branching degrees reduced to two. Thus the conditional expectation of $(1+s)^{-2}$ using just those $D-2$ siblings is at most $C/D^2$ by a binomial bound. This compensates the $D$ choices of the next edge. The ancestor lengths and the reserved sibling tree are independent of these estimates. The same proof bounds the part with a degree exceeding $d_0$ on the path by $C_l/d_0$, uniformly. After restricting to paths with degrees at most $d_0$, their number is bounded by $d_0^l$ and each fixed path's real escapes converge in probability by Lemma~\ref{lem:approx}. Truncate the exponential and use the weighted bound and the degree tail to obtain convergence of the expectations.

The weighted bound with $\beta>1$ makes the tails in $l$ uniformly negligible. Thus $\mathcal T$ is finite, at least one by its initial term, and $\mathcal L_H^{\rm esc}(A)\to M(1-p)M_p\mathcal T$. Equation \eqref{eq:gamma} with $s=-1$ and the same tail estimate as before give \eqref{eq:meanlog}. The coordinate change in Section~\ref{sec:sum} applies since $j/(j-m)\le m+1$ for $m<j$, so the dominating exponential series gains only the factor $m+1$. This gives \eqref{eq:meanphase}. Summing with $\sum_{j\ge1}r^j/j=\log(1/(1-r))$ gives \eqref{eq:meanradial}. The disk argument in Section~\ref{sec:disk} for $X$ supplies the radius assertion.
\end{proof}

\section{Trees with leaves, conditional on survival}\label{sec:leaves}

Let the original offspring law have generating function $f$, positive mass at zero and mean $1<m_0\le\infty$. Denote its extinction probability by $\rho$ and put $s=1-\rho$. The tree of infinite descendants, conditional on survival, has offspring probabilities
\[
       \pi_d=\frac{s^{d-1}}{d!} f^{(d)}(\rho),\quad d\ge1,
       \qquad p=\pi_1=f'(\rho)\in(0,1).
\]
It has mean $m_0$, and $\sum_{d\ge1}\pi_d\log(1+d)\le s^{-1}\E\log(1+Z)$ by conditioning on survival. Use the notation $v,h,X,M_p,\alpha,R_p$ of the preceding sections for this reduced tree. Write $v_o,h_o$ for the conditional speed and dimension on the original tree.

\begin{theorem}\label{th:leaves}
For the original walk at positive bias, $h_o=h$ throughout $(0,m_0)$ under the logarithmic moment condition. The conditional averaged escape equals the corresponding reduced average, so Theorem~\ref{th:mean} applies without change. Both $v_o$ and, when finite, $h_o$ are smooth near one and have Taylor radius zero there. The asymptotic formulas and Borel limits in Theorem~\ref{th:Borel} hold with $C_h$ unchanged and $C_v$ replaced by
\begin{equation}\label{eq:leavesC}
 C_{v_o}=
 \frac{2(1-p)^2 M_p^2\,v_o(1)}{\pi\alpha^2}
 \frac{s(1-p)p+2\rho\pi_2}{(1+\rho)(1-p)} ,
 \qquad v_o(1)=\frac{s}{1+\rho}v(1).
\end{equation}
Each of the applicable Borel radii equals $2\pi\log(1/p)$. The original speed vanishes on $(0,p]$ and its restriction to $(p,1)$ has a real analytic extension across $p$ with strictly positive right derivative.
\end{theorem}

The term with $\pi_2$ comes from two surviving child branches at a single vertex. With at least three surviving branches the delay term has smaller coefficients.

\begin{proof}
An excursion into a finite subtree returns almost surely for $\lambda>0$. Erasing these excursions preserves the limiting ray, all its distances and the event of escaping an extra parent. This proves the assertions on dimension and escape. For speed we first extend Shmalo's finite-mean delay formula \cite[Section~3]{Sh} to arbitrary mean. With $a=\lambda-1$ and independent copies $X_i$ of the reduced escape, put
\[
  D=\lambda\E U,\qquad N=\E W=vD,\qquad
  B=\sum_{d\ge2}\pi_d\,\E\frac{\sum_{i=1}^d X_i}{a+\sum_{i=1}^d X_i}.
\]
Here $d$ denotes the number of infinite child subtrees. For $p<\lambda<m_0$ the delay formula is
\begin{equation}\label{eq:leafratio}
              v_o=\frac{s(\lambda-p)N}
                          {s(\lambda-p)D+2\rho\lambda B}.
\end{equation}
To see this, attach to each vertex of the reduced tree its finite child subtrees. Conditional on the reduced tree, these decorations are independent, with conditional law determined by $d$. If $R$ counts the finite children, binomial splitting gives
\[
     \pi_d \E[R\mid d]=\frac{\rho}{s}(d+1)\pi_{d+1}.
\]
Each finite subtree has the extinction-conditioned law with generating function $f(\rho t)/\rho$ and mean $p$. Counting both steps on its attachment edge, an excursion has mean length $2\lambda/(\lambda-p)$ averaged over this law. Indeed each visit from the parent produces mean $1/\lambda$ traversals down each child edge before the return step. Iterating, the expected number of downward traversals at depth $j$ below the attachment edge is $(p/\lambda)^j$. Before a move of the reduced walk the mean number of excursions is $R/(\lambda+d)$.

Use the stationary environment of \cite[proof of Proposition~2.1]{Comp}. The two independent reduced trees have escapes $X,Y$, the latter rooted in the parent direction with a marked harmonic ray. At the current root the stationary density relative to this law is
\[
                  \frac{(\lambda+d)Y}{D(a+Y+S)},\qquad
                  S=\sum_{i=1}^d X_i.
\]
The law is ergodic, and the reduced trajectory is transient. The independent decorations preserve stationarity, since $d$ is the undirected degree minus one. The mean number of excursions per reduced step under the stationary law is
\[
      \frac{\rho}{sD}\sum_{d\ge1}(d+1)\pi_{d+1}
                \E\frac{Y}{a+Y+\sum_{i=1}^d X_i}
        =\frac{\rho B}{sD}
\]
by exchangeability. This is finite since $B\le2$.

For clarity, the mean delay is also the almost sure time average. Sample the reduced trajectory first and use fresh independent randomness for the excursions of each step. The departure direction within the reduced tree is independent of those excursions. Truncate each step's delay at $K$ and subtract its conditional mean given the undecorated reduced trajectory and tree. The result is stationary, and its two-time covariance is bounded in absolute value by $4K^2$ times the probability of visiting the same vertex at both times. This follows from conditional independence of decorations at distinct vertices. By transience and stationarity the averages converge to zero in $L^2$, hence their almost sure Birkhoff limit is zero. The conditional means average to their expectation by ergodicity of the undecorated chain. The integrable delay permits removal of the truncation by the ergodic theorem. The time spent in a single step divided by its step number tends to zero by integrability and the first Borel--Cantelli lemma.

These almost sure assertions transfer to the ordinary rooted walk. The stationary density is positive and finite, so we may first return to the equivalent unweighted law. On paths avoiding the extra parent the forward tree and its decorations then have the ordinary conditional laws weighted by the probability of avoidance. This probability is positive almost surely. Equivalently, for a fixed tree the ordinary root transitions differ only by conditioning each departure from the root to avoid the parent. The product of the corresponding avoidance probabilities is positive on every path with finitely many root visits, which has full ordinary probability. The special delays at the original root affect only finitely many steps. Thus the original speed is the reduced speed divided by $1+2\lambda\rho B/((\lambda-p)sD)$, giving \eqref{eq:leafratio}. At $\lambda=1$, $D=1$ and $B=1-p$, proving the value of $v_o(1)$ in \eqref{eq:leavesC}.

For $0<\lambda\le p$ the stationary mean delay is infinite, since the mean number of excursions is positive and the excursion series diverges. The same truncation argument implies that the time per reduced step tends to infinity in the sense of averages. During the first $n$ reduced steps the probability of visiting a finite tree of height at least $j$ is at most $C n p^j$. Indeed the expected number of excursions is at most $Cn$, and the conditional finite-tree height tail is at most $p^j$ by the expected size of generation $j$. This union bound uses only first moments, allowing repeat visits. Taking $j=\lfloor\varepsilon n\rfloor$ shows that the maximum such height is $o(n)$ almost surely. The transfer just proved therefore gives zero ordinary speed. For $|\lambda|<1$ the function $B$ is holomorphic, since in Section~\ref{sec:disk} its summands reduce to $C/(C-1)$ with $C=\sum_{i=1}^d(1-\lambda L_i)^{-1}$ and $\Re C\ge d/(1+|\lambda|)>1$. The two averages $N,D$ are also holomorphic there. Equation \eqref{eq:leafratio} gives the extension with derivative $sN(p)/(2\rho pB(p))>0$.

For a smooth function $J$ write $b_{J,j}=[z^j]J(e^z)$ for its Taylor coefficient. Set
\[
                 C_*=\frac{2(1-p)^2 M_p^2}{\pi\alpha^2},
           \qquad Q_j=\frac{(j+1)!}{R_p^j}.
\]
We will show that
\begin{align}
 \frac{b_{D,j}}{Q_j}&=-p C_* \sin(\pi j/2)+o(1), \label{eq:leafD}\\
 \frac{b_{B,j}}{Q_j}&=-\pi_2 C_* \sin(\pi j/2)+o(1). \label{eq:leafB}
\end{align}

The finite approximations of Section~\ref{sec:block} apply to these averages as well. For $B$ take the same cut-off on the number $d$ at the top, using its law conditional on branching with the factor $1-p$. Below it take independent ordinary approximants. To check the real approximation, write $S_d=\sum_{i=1}^d X_i$. For $d\ge2$ and $\lambda\le1$, $S_d\ge d(1-\lambda)$, so $a+S_d\ge S_d/2$. For $\lambda\ge1$, $a+S_d\ge S_d$. In both cases $|a|\le a+S_d$ and the quotient is bounded by two. Its error before the offspring cut-off is bounded by twice the relative error of their sum, using
\[
 \left|\frac{\widehat S_d}{a+\widehat S_d}-\frac{S_d}{a+S_d}\right|
          =\frac{|a|\,|\widehat S_d-S_d|}{(a+\widehat S_d)(a+S_d)} .
\]
The conditional bound on the relative error of the sum in Lemma~\ref{lem:approx} gives exponential accuracy after averaging. Choose $N_H$ there large enough also for this finite additional top generation. On the complex disks of Lemma~\ref{lem:approx}, $a+S_d$ at the real center has the same lower bound $c/(M(H+1)^2)$ as in that proof, by the path bound for each escape if $\lambda-1$ is small, and by $\lambda-1$ otherwise. Its relative perturbation is small there, so the boundedness and forward difference argument give convergence with every derivative. This also works separately for the terms with $d=2$ and $d\ge3$ once the cut-off exceeds two.

\smallskip\noindent
\emph{Two branches.}
Let $J_1=\lambda U$ and $J_0=(X+Y)/(a+X+Y)$. Thus $D=\E J_1$ and the $d=2$ term of $B$ is $\pi_2\E J_0$. In the endpoint coordinates of Section~\ref{sec:orders} these two kernels are
\[
          J_c(L,R)=\frac{e^{Lz}+e^{Rz}-1-e^{cz}}
                               {e^{(L+R-c)z}-1},\qquad c=0,1 .
\]
All bounds in Lemma~\ref{lem:holp}, Proposition~\ref{prop:err} and Lemma~\ref{lem:inside} apply with $s_g=1$. Indeed for $J_0=1-a/(a+X+Y)$ the estimate \eqref{eq:Deltahp} uses the same two length bounds, since both outer shifts now include one step. In \eqref{eq:local} adding one to the total length keeps the radial and angular gaps, and gives $|J_0|\le C/y$. The same bounds hold for $J_1$.

Use $q=n-m$ and fix the endpoints $u,w$ of Lemma~\ref{lem:poles}. Summing over the $q+1$ splits gives
\[
 \sum_{\ell=0}^q J_c(M\ell+u,M(q-\ell)+w)
   =\frac{(e^{uz}+e^{wz})(e^{M(q+1)z}-1)/(e^{Mz}-1)
                                      -(q+1)(1+e^{cz})}
           {e^{(Mq+u+w-c)z}-1}.
\]
At $\pm2\pi i/(Mq+u+w-c)$ the residues are $-2/M+O_{M,m}(1/n)$. Consequently the coefficient limit \eqref{eq:SU} holds with $E_K$ replaced by $\exp(K((u+w-c)/M-m))$. The freezing estimate \eqref{eq:freeze} and summation in Proposition~\ref{prop:low} apply directly. For the unnormalized average there is a factor $(1-\xi)^2$ from \eqref{eq:outer}. Thus the mixed coefficient, divided by $n(Mn/(2\pi))^j$, is
\[
  -\frac{2}{\pi}\sin(\pi j/2)(1-\xi_K)^2 e^{-cK/M}
          \bigl(\bar\gamma_H(\xi_K,0)(u\mapsto e^{K u/M})\bigr)^2+o(1).
\]
The factor multiplying $-2\sin(\pi j/2)/\pi$ at $K=A$ tends to $p^c M^2(1-p)^2 M_p^2$ by the endpoint moment computation in Proposition~\ref{prop:low}. The same concentration and tail estimates as in Theorem~\ref{th:Borel} give
\[
       b_{\E J_c,j}/Q_j=-p^c C_* \sin(\pi j/2)+o(1).
\]
This proves \eqref{eq:leafD} and gives the contribution of the binary term in \eqref{eq:leafB}.

\smallskip\noindent
\emph{At least three branches.}
We give the needed bound for the extra top kernel $S_d/(a+S_d)$, $d\ge3$. In its expansion use \eqref{eq:tel} on each child. Write $a_i=L_{k_i}+\ell_i+1$ as in Lemma~\ref{lem:branch}, with the same choice of budgets and contours. For all sufficiently large $n$, decreasing $\delta$ if necessary, there is a fixed $c_0>0$ such that
\begin{equation}\label{eq:leafcot}
             \sum_{i=1}^d\cot(\pi a_i/b)-(d-2)\ge c_0 .
\end{equation}
To prove this retain the three largest lengths and every other length exceeding $b/4$. The discarded cotangents are at least one. The number $r$ retained is three or four, since any five such large lengths would have sum greater than $5b/4$ and at most $n+5(2C_0+1)$.

Argue by sequences with $\delta\downarrow0$ and $n\to\infty$, taking limits of the retained $a_i/b$. Their sum has limit at most one. If all limits lie in $(0,1)$, the averaging argument of Lemma~\ref{lem:branch} gives the lower bound $r\cot(\pi/r)-(r-2)>0$ in the limit. A zero limit with the largest limit below one gives divergence to positive infinity. If the largest ratio $a_1/b$ tends to one, then either $\ell_1=q>.6n$ or the first input has exceptional budget. Indeed all ordinary inputs with $\ell_i\le .6n$ stay a fixed fraction away from $b$. In the first case
\[
 b-a_1\ge C_1-C_0-1+(1-\delta)m-\eta k_1
              \ \ge\ (1-\delta)\sum_{i=2}^r a_i
\]
since the remaining degrees sum to at most $m-k_1$. In the exceptional case
\[
 b-a_1\ge C_1-2C_0-1+n-k_1-\ell_1+(\epsilon-\delta)m
               \ \ge\ \sum_{i=2}^r a_i .
\]
Using the reciprocal asymptotics of cotangent at zero and at $\pi$, and $\sum_{i=2}^r 1/a_i\ge(r-1)^2/\sum_{i=2}^r a_i$, the sum of retained cotangents is at least
\[
       \frac{b}{\pi(b-a_1)}
                 \bigl((r-1)^2(1-\delta)-1+o(1)\bigr),
\]
which tends to positive infinity. These cases prove \eqref{eq:leafcot}.

For $z\ne0$, $2\omega(a+S_d)/a=\sum_i Q(X_i)-(d-2)\omega$. Thus \eqref{eq:leafcot} bounds $1-a/(a+S_d)$ uniformly on the required disks. At zero the kernel is one. In particular it remains holomorphic. The proof of Lemma~\ref{lem:tensor} applies to this top kernel. For $d$ at most a fixed large multiple of the number of nonconstant slots use the uniform bound just proved. Otherwise the order-zero siblings give $\Re(\sigma(a+S_d))\ge c d/M$ also on the integration segments, by \eqref{eq:hpsafe} and the order-zero bounds. Cauchy's estimate on disks of radius $c'd/M$ gives the same mixed-difference bound and absorbs the choice of slots.

Consequently Lemma~\ref{lem:major} applied below the top vertex and the tensor estimate there give the bounds of Lemma~\ref{lem:holp} for this average. With all lengths at most $.6n$ the coefficient after normalization is bounded by $P_M^{n+1}(1-\delta)^j$. With a marked length $n-m>.6n$ the cost is at most $P_M^{m+1}(B_m/n)^j/n$, since there is a single marked slot or marked subtree, charged only for its residual degree as in \eqref{eq:big}. For the marked slot directly at the top, the choice of slot is included in the tensor estimate, and in an ordered list of nonconstant slots there are at most $m+1$ positions for it. Summation over $m$ now gives $o(1)$ uniformly on the central range by \eqref{eq:msum}. The bounds outside that range are the same as for Theorem~\ref{th:Borel}. This proves \eqref{eq:leafB}.

\smallskip\noindent
\emph{The speed quotient.}
For functions whose coefficients satisfy $b_{J,j}/Q_j=c_J\sin(\pi j/2)+o(1)$, products obey $c_{J_1J_2}=J_1(1)c_{J_2}+J_2(1)c_{J_1}$. Indeed
\[
       \sum_{l=1}^{j-1}\frac{(l+1)!(j-l+1)!}{(j+1)!}=O(1/j)
\]
by separating the two end terms and using the bound $6/(j(j+1))$ on the remaining terms. If $J(1)\ne0$, the coefficient recurrence for $J\cdot J^{-1}=1$ first gives bounded normalized coefficients of $J^{-1}$ by induction, since the interior sum is $O(1/j)$. It then gives $c_{J^{-1}}=-c_J/J(1)^2$.

By Theorem~\ref{th:Borel} and \eqref{eq:leafD}, $c_N=c_{vD}=0$. The denominator of \eqref{eq:leafratio} has value $(1+\rho)(1-p)$ at one and leading constant $-C_*(s(1-p)p+2\rho\pi_2)$. Taking the quotient gives \eqref{eq:leavesC}, which is positive. The change of bias coordinate and the radial Borel limits follow exactly as in Theorem~\ref{th:Borel}.
\end{proof}

\section{Taylor radii on a fixed typical tree}\label{sec:fixed}

The fourth open problem in \cite{Sh} asks for the Taylor radius of the escape probability on a typical tree. A lower bound in a finite moment norm can come from a different small set of trees at each order. We use the independence of subtrees to make a finite obstruction occur almost surely after propagation through the ancestors.

\begin{theorem}\label{th:fixed}
Let the offspring law be leafless, supercritical and nonconstant, with minimum $k$ and mean $m_0$, possibly infinite. With probability one, simultaneously at all real centers $0\le\lambda<m_0$, the Taylor radius of the quenched escape $X_T$ is
\[
       R_T(\lambda)=
       \begin{cases}
          k-\lambda,&0\le\lambda<k,\\
          0,& k\le\lambda<m_0 .
       \end{cases}
\]
For a tree with leaves conditional on survival the same conclusion at positive biases holds with the reduced offspring law. For a regular tree the escape on its transient interval is affine and its Taylor radius is infinite.
\end{theorem}

\begin{proof}
We use the smoothness and upper bounds of \cite[Theorem~1.1]{Sh}. They give almost surely smooth sample functions on $(0,m_0)$. To recall the passage to sample functions, on a compact interval the $L^1$ derivatives of every order have finite integral in the bias. Test the derivative identities against a countable dense set of smooth compactly supported functions and apply Fubini. Almost every sample has these weak derivatives at every order and thus a smooth representative, by the fundamental theorem for one-dimensional Sobolev functions. The original sample is nonincreasing by the wired recursion, so it agrees everywhere in the interior with its continuous representative. A countable exhaustion works also in every descendant tree.

Fix a center $\lambda_0\in[k,m_0)$, write $t=\lambda-\lambda_0$ and identify a tree with its formal escape series $X\in\mathbb R[[t]]$ at this center. Recursion \eqref{eq:rec} holds as a formal identity. Let $\mathcal A$ be the additive group of convergent power series, allowing any positive radius. It is Borel in coefficient space, since convergence is equivalent to an exponential bound on the coefficients.

\subsection*{A zero-one law for convergence}

The law of $X(0)$, where zero now denotes $t=0$, has no atoms. Its support is infinite. A finite support of size $r>1$ would give at least $d(r-1)+1$ possible sums of $d$ escapes for any supported $d\ge2$, and the recursion is injective in the sum. A single value is ruled out by positivity of the escape and nonconstancy of the degree. If a largest atom had mass $a>0$, the sum of two independent copies would have every atom of mass strictly below $a$. Equality would require the entire law to be supported on a translate of the finite set of largest atoms. Convolution with further copies cannot increase the largest atom. Conditioning on the offspring number in \eqref{eq:rec} contradicts attainment of $a$.

We claim that every translate $f+\mathcal A$ with $f\notin\mathcal A$ has probability zero under the law of $X$. First, $f$ is transcendental over the field of convergent Laurent series. Indeed, if it were algebraic, clear denominators in a minimal polynomial to obtain an analytic polynomial $P(t,y)$ with $P(t,f)=0$ and $P_y(t,f)$ of some finite order $b$. Write $f=f_{<N}+t^N v$ with $N>b$. Expanding about $f_{<N}$ shows that $t^{-N-b}P(t,f_{<N}+t^N y)$ is analytic and affine in $y$ at $t=0$ with nonzero slope. The divisibility of the constant term follows by substituting the formal root $v$. The analytic implicit function theorem and uniqueness of the formal solution would make $f$ convergent.

Condition on the initial unary length and the degree $d\ge2$ at the first branching vertex. The escape is the image of a sum of $d$ independent ordinary escapes by a fractional linear map
\[
              U_j(x)=\frac{x}{\lambda^j+a_j x},\qquad
                  a_j=1+\lambda+\cdots+\lambda^{j-1},\quad j\ge1.
\]
The preimage $B$ of $f+\mathcal A$ consists of series of the form
\[
             U_j^{-1}(f+a)=\frac{\lambda^j(f+a)}{1-a_j(f+a)}
                           \qquad(a\in\mathcal A)
\]
where defined as power series. This Borel set has unique nonzero ordered differences. Indeed an equality of two such differences is an identity of rational functions in $f$ over the field of convergent Laurent series by transcendence. In the indeterminate replacing $f$, the two poles of a nonzero difference lie at $1/a_j-a$ and $1/a_j-a'$ and have opposite fixed nonzero residues. They determine the ordered pair.

A sum of two independent nonatomic series almost surely misses every fixed translate of $B$. Otherwise for independent $X_1,X_2,X_2'$ with $X_2'$ a copy of $X_2$, both $X_1+X_2$ and $X_1+X_2'$ would belong to the translate with positive probability by conditioning on $X_1$ and squaring. Conditional on distinct $X_2,X_2'$ this requires $X_1$ to take at most one value, a contradiction. Conditioning on the remaining children proves the claim.

Let $u=\Prob(X\in\mathcal A)$. By conditioning on all children but one, the claim shows that a sum of child series belongs to $\mathcal A$ only when all of them do, up to null sets. The converse is immediate. Recursion \eqref{eq:rec} and its inverse preserve convergence here, so $u=\E u^Z$. Since $Z\ge1$ with $\Prob(Z\ge2)>0$, we have $u=0$ or $1$.

\subsection*{Propagation of an obstruction}

Suppose $u=1$. All references to holomorphic functions in what follows concern the convergent Taylor series, without assuming that they recover the actual escapes away from the center. Work at successive branching vertices. Their degree $D$ has the law of $Z$ conditional on $Z\ge2$, and the outgoing unary lengths $L_i$ have the independent geometric law, allowing $L_i=0$ identically when $k>1$. The ordinary child escapes are $U_{L_i}(X_i')$ with $X_i'$ the escape at the next branching vertex and $U_0$ the identity.

Choose finite integers $d_0,l_0$ with
\[
          \Prob(L_1\le l_0)\,\E[D\mathbf1_{\{D\le d_0\}}]>1 .
\]
We may arrange that $d_0$ includes a supported $d>\lambda_0$. Call an ordinary child good if its series is holomorphic on a closed disk $|t|\le r$ and there stays within a small distance $\varepsilon$ of its value at zero, that value being at least $c>0$. First choose $c$ small, then $0<\varepsilon<c/2$ small and $0<r<\lambda_0/2$ sufficiently small, so that the good probability $g$ satisfies
\begin{equation}\label{eq:amplify}
   \Prob(L_1\le l_0)\,\E[D\mathbf1_{\{D\le d_0\}}g^{D-1}]>1 .
\end{equation}
This is possible by positivity and the assumption $u=1$. The event of holomorphy on a closed disk here means convergence on some larger disk. All these events are measurable by coefficient bounds and tests on a countable dense set.

There is a compact interval $J=[-C,-a]\subset(-\infty,0)$ and a closed complex neighborhood $V=\{z:\operatorname{dist}(z,J)\le\delta\}$ of $J$ with $0<\delta<a/4$, contained in the left half-plane, with the following property. For any holomorphic target $\varphi$ on $|t|<r$ with values in $V$, for $0\le L\le l_0$ and a sum $s$ of between one and $d_0-1$ good siblings, the pulled-back target
\begin{equation}\label{eq:pull}
       U_L^{-1}\left(\frac{\lambda\varphi}{1-\varphi}-s\right)
\end{equation}
is holomorphic with values in $V$. Here $U_L^{-1}(w)=\lambda^L w/(1-a_L w)$, with $a_0=0$. Indeed first take real $\lambda=\lambda_0$, $s\in[c,d_0]$ and $\varphi=-x\in J$. In absolute value the image is
\[
     \frac{\lambda_0^L y}{1+a_L y},\qquad
                  y=\frac{\lambda_0 x}{1+x}+s.
\]
If $\lambda_0>1$ take $a=\lambda_0-1$. Then $y>a$, the image lies strictly above $a$ and is at most $y$. If $\lambda_0=1$ take $a$ strictly between zero and $c/(1+l_0 c)$. In both cases choose $C>\lambda_0+d_0$. The images then lie strictly inside $[a,C]$. The derivative with respect to $x$ has modulus at most $\lambda_0/(1+a)^2<1$, since $\lambda_0^L/(1+a_L y)^2\le1$. Hence a small closed neighborhood works by compactness, after decreasing $\varepsilon,r$ if necessary in the preceding choice. All denominators stay away from zero.

We next construct a positive probability event at a branching root where its escape series has a meromorphic extension to $|t|<r$ which meets \emph{every} such target somewhere in that disk. Call this the initial event. Given the construction, form the event $\mathcal B$ that the initial event occurs at the end of some finite path of branching vertices, including a path of length zero, with the following restrictions at every preceding vertex. Its degree is at most $d_0$, the selected edge has unary length at most $l_0$, and all other ordinary children are good. This is a countable union of measurable events. Every tree in $\mathcal B$ has the same intersection property at its branching root, by successive meromorphic composition and \eqref{eq:pull}. At each intersection the inverse formulas have nonzero denominators and give the required forward value. The meromorphic continuations agree with the root germ by the recursion.

In particular a selected child with an obstruction at the next branching vertex cannot be good as an ordinary child. Indeed $U_L^{-1}(-a)$ is a target in $V$ when $0\le L\le l_0$ and $\lambda_0>1$, since its central value is $-a$. For $\lambda_0=1$, instead take a fixed $x\in(a,C)$ so small that $x/(1+l_0 x)>a$, decreasing $a$ beforehand if needed. Then $U_L^{-1}(-x)$ is a target in $V$ after decreasing $r$ in either case. Thus the ordinary child's meromorphic continuation takes a negative value, whereas a good child's series stays in the right half-plane. If both held, the two continuations would coincide by the identity theorem. It follows that the choices of an obstructed child with every other child good are disjoint. Writing $b=\Prob(\mathcal B\mid Z\ge2)$, independence gives
\[
       b\ \ge\ \Prob(L_1\le l_0)\,
                  \E[D\mathbf1_{\{D\le d_0\}}g^{D-1}]\, b .
\]
This contradicts \eqref{eq:amplify} as soon as the initial event has positive probability.

\subsection*{A finite obstruction}

Choose a supported degree $d>\lambda_0$. Prescribe degree $d_1=d$ at the root. Put $\theta=\log(\lambda_0/k)/\log(d/k)$, and prescribe $d_{i+1}=d$ when $\lfloor i\theta\rfloor-\lfloor(i-1)\theta\rfloor=1$ and $d_{i+1}=k$ otherwise. Use these degrees through the first $n$ generations, the same at all vertices of each level. As in the near-critical prefixes of \cite{Sh}, the numbers
\[
 c_0=1,\qquad c_i=\frac{\lambda_0^i}{d_1\cdots d_i}
     =\frac{\lambda_0}{d}(d/k)^{\{(i-1)\theta\}}\quad(i\ge1)
\]
are bounded above and below and have a positive Cesàro mean $\bar c$, by periodicity or equidistribution of irrational rotations.

On $|t|\le r$ choose a function $F$ with $F(0)>0$ in the support of the law of the ordinary escape series conditional on convergence on some larger disk. This event has positive probability by the choice of $r$. The conditional law gives its support full measure by separability in the uniform norm. First take exactly $F$ at every terminal. At $\lambda=\lambda_0(1+w/n)$ the reciprocal escape of the resulting root is
\[
      Y_n(w)=\sum_{i=0}^{n-1}c_i(1+w/n)^i+
                  c_n(1+w/n)^n/F(\lambda_0 w/n).
\]
This follows by iterating the linear reciprocal recursion for equal inputs. Uniformly on compact $w$ disks,
\[
             Y_n(w)/n\longrightarrow
                 \bar c\int_0^1 e^{wx}\,dx
                 =\bar c\,(e^w-1)/w
\]
by summation by parts. The limit has a simple zero at $2\pi i$. For all sufficiently large fixed $n$, on circles about $2\pi i$ of radii between $1/4$ and $1/2$ the function $Y_n$ has modulus greater than $2/a$ and winding number one. Take $n$ large enough also to place these circles and their interiors inside $|t|<r$ in the $t$ coordinate. Choose one of the circles avoiding zeros and poles of every intermediate homogeneous escape and of each denominator. This is possible because there are finitely many nonzero meromorphic functions.

All terminal functions may now be perturbed independently by sufficiently small amounts in uniform norm. The finite recursion is continuous on this circle, so the new reciprocal escape $Y$ still has modulus greater than $3/(2a)$ there and winding one. The interior may contain additional poles. For every target $\varphi$ as above, $Y-1/\varphi$ has winding one, since $|1/\varphi|\le4/(3a)$ on the circle. The meromorphic argument principle gives at least one zero in the interior, even in the presence of poles. This is an intersection of the escape with $\varphi$. The entire finite composition is meromorphic on $|t|<r$ because the denominators are nonzero at the center. The prescribed prefix and these finitely many independent terminal neighborhoods have positive probability. This is the required initial event.

\subsection*{Simultaneity in the center}

We have proved zero radius at each fixed $\lambda_0\in[k,m_0)$. Apply this at $k$ and at countably many rational centers above $k$. For any compact subinterval of $(1,m_0)$, the $L^1$ upper bounds of \cite[Theorem~1.1]{Sh} and the one-dimensional bound of a supremum by integrals of a function and its derivative give
\[
        \E\sup_\lambda |X_T^{(j)}(\lambda)|
               \le C^{j+1}j!\log(e+j)^j .
\]
The first Borel--Cantelli lemma gives the same bound almost surely with a random constant, simultaneously on a countable exhaustion. This class is quasianalytic by the Denjoy--Carleman theorem. Indeed $M_j=j!\log(e+j)^j$ is log-convex by convexity of $x\log\log(e+x)$ for $x\ge0$, and $\sum_{j\ge1}M_j^{-1/j}$ diverges by comparison with $\sum_{j\ge2}1/(j\log j)$. Thus a convergent Taylor series at any center above $k$ would agree with the escape on a neighborhood of that center and yield convergence at some rational center there. This proves the simultaneous assertion above $k$.

Below $k$ the holomorphic escape recursion in Section~\ref{sec:disk} gives radius at least $k-\lambda$. A larger radius would imply analyticity across $k$, contradicting the zero radius there and smoothness. Erasing finite subtrees preserves the escape at positive bias and gives the stated conditional result.
\end{proof}

\subsection{The natural boundary of the escape probability}\label{sec:natural}

At a nonreal point of the circle of convergence, long regular prefixes act as rotations in a half-plane coordinate. This gives a stronger form of the disk assertion of Theorem~\ref{th:fixed}.

\begin{theorem}\label{th:natural}
Under the nonconstant leafless assumptions of Theorem~\ref{th:fixed}, almost surely $|\lambda|=k$ is a natural boundary for the holomorphic escape on $|\lambda|<k$. In particular, simultaneously at all complex centers $z$ in that disk the Taylor radius is $k-|z|$. The same assertion holds for the reduced escape conditional on survival.
\end{theorem}

\begin{proof}
Put $t=\lambda/k$ and $X(t)=X_T(kt)$ in this proof. We first show that, outside a countable deterministic subset of the unit circle, the probability of holomorphic continuation across a given point $\zeta$ is zero or one.

For a function on the open disk, call a boundary point singular if it admits no holomorphic continuation there. Almost surely a fixed $\zeta$ is not an isolated singular point of $X$, except possibly for countably many choices of $\zeta$. Indeed, in any fixed open arc with rational endpoints in angular coordinates, the events that $\zeta$ is its unique singular point are disjoint for different $\zeta$. Only countably many of them have positive probability. These events are measurable. The regular boundary points form the union on the circle of the open Taylor disks at rational complex centers in the unit disk. Covering compact subarcs by these disks can be tested with finite subcovers, and the arc with one point removed has a countable compact exhaustion.

Fix a point $\zeta$ outside this exceptional set. Work with germs on the intersections of the unit disk with neighborhoods of $\zeta$. Write $\mathcal M$ for the field of meromorphic germs at $\zeta$, restricted to the inside. Membership of an interior holomorphic function in $\mathcal M$ is measurable by testing holomorphic continuation after multiplication by $(t-\zeta)^j$ for some integer $j\ge0$. For $X$ this membership agrees almost surely with holomorphic continuation, since a pole would be an isolated singular point.

Every translate $f+\mathcal M$ with $f\notin\mathcal M$ has probability zero for $X$. We need only consider translates containing a holomorphic function on the unit disk and may take such a function for $f$. If $f$ is algebraic over $\mathcal M$, a minimal polynomial has nonvanishing leading coefficient and discriminant throughout a sufficiently small punctured neighborhood of $\zeta$. At each other point of the boundary arc its roots are locally distinct holomorphic functions, one of which agrees with $f$ on the inside. Thus any member of the translate would have an isolated singular point at $\zeta$. If $f$ is transcendental, the ordered-difference argument in Theorem~\ref{th:fixed} applies directly over $\mathcal M$. Indeed, the inverse images
\[
             \frac{(kt)^j(f+a)}{1-a_j(f+a)},\qquad
             a_j=1+kt+\cdots+(kt)^{j-1},\qquad a\in\mathcal M ,
\]
have unique nonzero ordered differences by their two poles in the indeterminate replacing $f$. The law of the interior germ is nonatomic by evaluation at any real $0<t<1$, using the same largest-atom argument as before and uniqueness of continuation. After conditioning on the first branching vertex, a sum of two independent such germs misses every fixed translate of this inverse image set almost surely. The events here are measurable by the preceding continuation tests applied to the fractional linear image of the sum. Conditioning on the other children proves the claim.

Since the fractional linear recursion and its inverse preserve meromorphic continuation, $u=\Prob(X\in\mathcal M)$ again satisfies $u=\E u^Z$. Hence $u=0$ or $1$.

For the rest of the proof take $\zeta$ also to be of infinite multiplicative order, and suppose $u=1$. All descendant functions then extend holomorphically at $\zeta$ almost surely. Define
\[
 R(w)=\frac{w-1}{w+1},\qquad F_t(w)=R^{-1}\bigl(tR(w)\bigr),
 \qquad C=\frac{2X}{1-t}-1.
\]
By Section~\ref{sec:disk}, $\Re C>0$ on the open unit disk. At a vertex with $d$ children the recursion is
\begin{equation}\label{eq:naturalrec}
       A=\frac{d-k+\sum_{i=1}^{d}C_i}{k},\qquad C=F_t(A).
\end{equation}
In particular a level of degree $k$ with equal inputs applies $F_t$ to their common value. The transformation $F_\zeta$ is an automorphism of each of the right and left half-planes. Since the boundary values are finite, $\Re C(\zeta)=0$ holds precisely when $d=k$ and every child has zero real part there. Its probability $q$ thus satisfies $q=\Prob(Z=k)q^k$, so $q=0$. Moreover $\Prob(C(\zeta)\ne1)>0$, as otherwise \eqref{eq:naturalrec} would force $d=k$ almost surely.

Use the branching vertices, lengths $L$ and cutoffs $d_0,l_0$ of Theorem~\ref{th:fixed}. Choose a supported $d>k$. An ordinary child is now good when its $C$ extends holomorphically to a neighborhood of the closed disk $|t-\zeta|\le r$ and satisfies $\Re C\ge c$, $|C|\le K$ there. With $c>0$ small, $K$ large and then $r>0$ small, its probability $g$ satisfies \eqref{eq:amplify}. We can also ensure a positive probability of extension to this closed disk with $C(\zeta)\ne1$. Shrinking $r$ preserves both properties. The extensions as continuous functions on the closed disk are measurable, for example by Taylor expansion from an interior point sufficiently close to $\zeta$ and a countable choice of such points.

Take targets for $A$ with values in
\[
             V=\{w:\Re w\le-a,\ |w|\le B\},\qquad 0<a<1<B .
\]
For a branching degree $D\le d_0$, a selected edge of length $L\le l_0$ and the sum $s$ of the remaining good $C_i$, the pulled-back target for $A$ at the next branching vertex is
\begin{equation}\label{eq:naturalpull}
            F_{t^{-(L+1)}}\bigl(k\varphi-(D-k)-s\bigr).
\end{equation}
We choose $B,a,r$ so this maps holomorphic targets in $V$ on $|t-\zeta|<r$ to targets of the same kind. The argument of $F$ has real part at most $-c$ because there is at least one sibling. At $t=\zeta$ each of the finitely many maps $F_{\zeta^{-(L+1)}}$ is bounded on $\Re w\le-c$, since its pole is on the imaginary axis and its value at infinity is finite. Take $B$ larger than all these bounds and one. Now the arguments also satisfy $|w|\le k B+d_0(1+K)$. On this compact set in the left half-plane the real parts of the images are bounded strictly below zero. Choose $a$ small and decrease $r$ by continuity. This proves the assertion, including avoidance of poles.

An initial event at a branching vertex will give a meromorphic continuation of $A$ to $|t-\zeta|<r$ meeting every such target there. As in Theorem~\ref{th:fixed}, this property propagates along each admissible finite path by \eqref{eq:naturalpull}. A selected ordinary child with the property at the next branching vertex cannot be good, since the constant target $-1$ belongs to $V$ and $F_{t^{L+1}}(-1)=-1$. Thus the choices of a selected child with all others good are disjoint. The same probability inequality with multiplier \eqref{eq:amplify} rules out an initial event of positive probability.

To construct it, put degree $d>k$ at the root, take $d-1$ good children and prescribe $n$ generations of degree $k$ below the remaining child, starting at that child. For a root target $\varphi$ the required value at the selected child is
\[
             \psi=k\varphi-(d-k)-s ,
\]
where $s$ is the sum of the $d-1$ good inputs. We have $\Re\psi\le-1-ka$, so $R(\psi)$ always lies in a fixed compact convex set $E=\{w:\Re w\ge1,\ |w|\le M\}$, for instance with $M=1+2/(ka)$.

Choose a terminal function $H$ in the support of the restricted law of $C$ on the closed disk, with $\Re H(\zeta)>0$ and $H(\zeta)\ne1$. First give every terminal exactly this input. Then the selected child's transform is $R(C_{\rm sel})=t^n R(H(t))$. Set
\[
          t=\zeta e^{w/n},\qquad \gamma_n=\zeta^n R(H(\zeta)).
\]
Here $0<|\gamma_n|<1$ is independent of $n$ in modulus. Take a rectangle in the $w$ plane with vertical sides where $|\gamma_n e^w|=1/4$ and $4M$, and horizontal sides at imaginary parts $-\arg\gamma_n\pm\pi$, using a principal argument. These rectangles stay in a fixed compact set. The curve $\gamma_n e^w$ on their positively oriented boundaries is uniformly separated from $E$ and winds once about every point of $E$. Thus $\gamma_n e^w-R(\psi(t))$ has winding number one by convexity of $E$ and homotopy to a constant target in $E$.

For large fixed $n$ the rectangles map inside $|t-\zeta|<r$ and $t^n R(H(t))-\gamma_n e^w$ is uniformly small. Perturb the sides slightly, preserving the winding and separation, to avoid zeros and poles of all intermediate denominators. There are only finitely many to avoid on a compact neighborhood of the rectangle, since the homogeneous intermediate values at $\zeta$ lie in the right half-plane. Independent sufficiently small uniform perturbations of the terminal inputs now preserve the winding on this contour, uniformly in the target and good siblings. The resulting $R(C_{\rm sel})-R(\psi(t))$ is meromorphic inside. By the argument principle it has a zero there. Since $\psi$ is finite and avoids $-1$, this gives $C_{\rm sel}=\psi$ and hence $A=\varphi$. The prescribed prefix and finitely many terminal neighborhoods have positive probability by independence. This is the required contradiction.

It follows that the continuation probability is zero at every point outside the countable exceptional set and the roots of unity. Take a countable dense set of such points. Almost surely there is no continuation through any arc. A Taylor disk at an interior center extending past its nearest boundary point would give such a continuation. The result for reduced trees follows by erasing finite subtrees.
\end{proof}

\section{Individual coefficients of the random escape}\label{sec:individual}

The last question of \cite{Sh} concerns the individual $L^p$ norms. The contour test there gives a lower bound on a running maximum. We obtain the full sequence. At bias one we separate the two pole contributions by our choice of the length of a chain. At larger biases we reproduce identical terminal data on a finite tree by signed integration. An interpolation with fractional linear maps then isolates a power of the first derivative. Both operations cost at most an exponential factor in the order.

\begin{theorem}\label{th:ind}
Suppose the offspring law is nonconstant and leafless, put $k=k_*$ and fix $1\le p_0<\infty$. Let
\[
         X_j=\frac{1}{j!}\,\partial_\lambda^j X_T(\lambda_0).
\]
Then, with positive comparison constants depending on the law, the center and $p_0$,
\begin{align}
     \|X_j\|_{p_0}^{1/j}&\asymp\log j && (k\le\lambda_0<m_0,\ \lambda_0>1),\label{eq:indinner}\\
     \|X_j\|_{p_0}^{1/j}&\asymp j && (k=\lambda_0=1).\label{eq:indone}
\end{align}
Both estimates hold along the full sequence of integers $j\to\infty$.
\end{theorem}

The upper bounds are in \cite[Theorem~1.1]{Sh}. It suffices to prove the lower bounds in $L^1$. We use $t=\lambda-\lambda_0$, and by a terminal polynomial we mean the ordinary escape series at $\lambda_0$ truncated after order $j$. Replacing a terminal series by its polynomial has no effect on the coefficient of order $j$ under finite recursion.

\subsection{A single chain at bias one}

Suppose $k=\lambda_0=1$. Take $n=\lceil A j\rceil$ for a sufficiently large fixed $A>2$. Prescribe a path of $n$ unary vertices followed by a terminal polynomial $U$. With probability bounded below independently of $j$ the terminal satisfies $U(0)\ge c>0$ and
\[
          U(w/n)=U(0)+O(1/n)\qquad(|w|\le 10).
\]
Indeed $\|X_l\|_1\le(Cl)^l$ by \cite{Sh}, and
$\sum_{l=1}^j (10Cl/n)^l\le (10C/n)\sum_{l\ge1} l(10C/A)^{l-1}$.
Use Markov's inequality and positivity at the center.

At $t=w/n$ the root response multiplied by $n$ is
\[
       \frac{w}{(1+w/n)^n(1+w/(nU(w/n)))-1}.
\]
Its denominator tends uniformly to $e^w-1$, with the zero at zero removable in the quotient. Inside $|w|=9$ the two remaining poles are simple and satisfy, with $s_\pm=\pm2\pi i$,
\[
     w_\pm=s_\pm\left(1+\frac{s_\pm/2-1/U(0)}{n}+O(n^{-2})\right).
\]
This follows by taking logarithms near each limiting zero, since the logarithm of the product is
$w+(w/U(0)-w^2/2)/n+O(n^{-2})$. The residues are $s_\pm+O(1/n)$ by differentiation. Moving the coefficient contour to $|w|=9$ gives the coefficient of $w^j$ in the displayed quotient as
\[
    (2\pi)^{-j}
    \left(-2e^{1/(AU(0))}\cos(\pi j/2+\pi/A)+o(1)\right),
\]
uniformly on the terminal event. Since $\pi/A\in(0,\pi/2)$, the cosine is bounded away from zero for both parities. Returning to $t$ multiplies by $n^{j-1}$. The path costs $\Prob(Z=1)^n$, which proves \eqref{eq:indone}.

\subsection{Reduction to a common terminal series}

Fix $k\le\lambda_0<m_0$ with $\lambda_0>1$, let $N=\log(e+j)$, and choose a supported $d>\lambda_0$. Every finite tree used below has specified internal degrees in $\{k,d\}$. Its terminals are the roots of independent ordinary subtrees. Write $\mathcal R_{\mathcal T}(t,x)$ for its root response when all terminal values are replaced by the same variable $x$, with $\lambda=\lambda_0+t$ in the recursion.

For example, suppose $\lambda_0=k$ and take $n$ levels of degree $k$. With a common terminal value $x$ the root response at the center is $x/(1+nx)$. Its reciprocal is linear in $1/x$, a simplification we lose if the $k^n$ terminals carry different series. Yet actual terminal values are independent and nonatomic. The next lemma allows us to work as if all terminal series were identical, up to a controlled error in the coefficient of interest.

Start with any tree of height at most $A N$. Above it we may put a path on which each additional vertex has degree $k$ or $d$, one child continuing the path and all other children terminals. The total number of vertices, including terminals, must be at most $A j$. Call these the trees of size parameter $A$. The path can have length of order $j$.

\begin{lemma}\label{lem:diagonal}
Fix $A\ge1$, $D>0$ and a closed interval $I\subset(0,1)$ whose interior has positive probability under $X_T(\lambda_0)$. For every sufficiently large $j$ there is a real polynomial $U$ of degree at most $j$ with $x_0=U(0)\in I$ and $|U'(0)|\le N$, such that simultaneously for all trees of size parameter $A$,
\begin{equation}\label{eq:diagonal}
  \left|[t^j]\mathcal R_{\mathcal T}(t,U(t))\right|
       \ \le\ e^{Cj}\|X_j\|_2+e^{-Dj}N^j .
\end{equation}
Here $C$ depends only on $A,D,I,\lambda_0,d$ and the law.
\end{lemma}

\begin{proof}
Fix a small tolerance $\delta>0$ depending on $I,\lambda_0,k,d$. Pick an interval of radius $\epsilon$ about some $x_*\in I$ contained in $I$, with positive probability for $X_T(\lambda_0)$. The ratio $\delta/\epsilon$ may be made arbitrarily large. In the law of a terminal polynomial $V(t)=\sum_{l=0}^j V_l t^l$ restrict to
\begin{equation}\label{eq:smallpolynomial}
       |V_0-x_*|\le\epsilon,\qquad |V_1|\le N,\qquad
                  \sum_{l=1}^j |V_l|(\sigma/N)^l\le\delta .
\end{equation}
For all sufficiently small fixed $\sigma>0$ depending only on $A,I,\lambda_0,k,d$ and the law, the event has probability bounded away from zero for large $j$, with a bound allowed to depend on $\epsilon$. Indeed the expected sum tends to zero by the upper estimates of \cite[Theorem~1.1]{Sh}, since $\|X_l\|_1\le(C\log(e+l))^l$ gives a geometric majorant for $l\le j$ and each fixed positive order tends to zero after scaling. Denote the conditional law by $\nu$.

Let $q\le A j$ be the number of terminals. Take arbitrary $V^{(i)}$ from this event. Replace each by
\[
      V^{(i)}(t,z)=x_*+z(V^{(i)}_0-x_*)+\sum_{l=1}^j V_l^{(i)}t^l .
\]
For $|t|\le \sigma/N$, $|z|\le R=\delta/\epsilon$ these inputs are within $2\delta$ of $x_*$. Throughout the tree the response is holomorphic in these variables and bounded by two. Indeed the absolute argument of a child sum is bounded by the largest absolute argument of the children while these lie in a common sector about the positive axis of half-angle less than $\pi/2$. The update $S/(\lambda+S)$ increases this bound by at most $|\arg\lambda|$. On the lower tree all arguments can thus be kept arbitrarily small by decreasing $\delta,\sigma$, since the height is at most $A N$. All moduli are at most one, initially by the choice of $\delta$ and subsequently because $\Re(S\bar\lambda)>0$. For the upper path the maps with real side inputs equal to $x_*$ and bias $\lambda_0$ preserve $[0,1]$ with derivative at most $1/\lambda_0<1$. They therefore preserve a fixed thin convex neighborhood of $[0,1]$ also when the bias and all side inputs are perturbed by a sufficiently small fixed amount. Indeed the derivatives with respect to the continuing input are bounded there by a fixed constant less than one. Choose $\delta,\sigma$ small enough also to place the lower tree output in this neighborhood. This proves the assertion for paths of any length, including unary steps when $k=1$.

Give the variables $V_0-x_*,V_1,V_2,\ldots$ weights $1,1,2,\ldots$ at each terminal. The coefficient of $t^j$ in the root response, truncated in $z$ through order $j$ and evaluated at $z=1$, is a polynomial $P$ in all these variables of total weight at most $2j$. This follows by formal expansion at $t=z=0$, where the denominator constants are fixed and positive. By Cauchy's estimate on the two disks, for $R\ge2$ the uniform error is at most
\begin{equation}\label{eq:Wcut}
                     4(N/\sigma)^j R^{-j}.
\end{equation}

In $L^2(\nu)$ let $\mathcal H_l$ be the orthogonal difference between the spaces of polynomials of weight at most $l$ and at most $l-1$, starting with the constants at $l=0$. Choose a real orthonormal basis $f_{l,b}$ of this difference. Its dimension is at most $4^l$ for $l\ge1$, by counting ordered compositions of $l$ with at most two choices of variable for each part. All moments exist under the restriction \eqref{eq:smallpolynomial}. We can choose a single $U$ from this restriction so that
\[
          \sum_b f_{l,b}(U)^2\le 16^l\qquad(1\le l\le2j).
\]
In fact the expected sum for a given $l$ is the dimension, and $\sum_{l\ge1}4^{-l}<1$. Choose $U$ also outside the null sets of all polynomial identities in these spaces, by using a basis of the finite-dimensional space of polynomials vanishing almost surely.

On the $q$-fold product the reproducing kernel at $(U,\ldots,U)$ for weight at most $2j$ is
\[
      K_q(V^{(1)},\ldots,V^{(q)})
       =\sum_{\sum_i l_i\le2j}\prod_{i=1}^q
          \sum_b f_{l_i,b}(U)f_{l_i,b}(V^{(i)}).
\]
Product orthogonality gives
\[
      \|K_q\|_2^2\le \binom{q+2j}{2j}16^{2j}\le e^{C_A j}.
\]
The point of bounding the total weight is that this cost is exponential in $j$ even for $q$ proportional to $j$. Integrating $P$ against the kernel gives its value with every input equal to $U$, as is seen on products of monomials. The same identity for the true coefficient has an error at most
\[
           (1+\|K_q\|_2)4(N/\sigma)^j R^{-j}
                 \le e^{-Dj}N^j
\]
on choosing $R$ sufficiently large. The norm bound is independent of the possibly small mass of the interval chosen to achieve this $R$.

The event consisting of the prescribed internal degrees and all $q$ terminal restrictions has probability at least $e^{-C'j}$ by independence. On this event the actual coefficient is $X_j$, since the formal recursion is exact through order $j$. Cauchy--Schwarz bounds its integral against the kernel under the conditional law by
$e^{C'j/2}\|K_q\|_2\|X_j\|_2$. This proves \eqref{eq:diagonal}.
\end{proof}

\subsection{Interpolation along a path with two branching degrees}

The interpolation retains the first derivative of one input while cancelling all dependence on its higher derivatives and on the derivatives of a second input.

Take $s_1=k-1$, $s_2=d-1$ and define
\[
           M_i(u)=\frac{u+s_i x}{\lambda+u+s_i x},
                      \qquad i=1,2 .
\]
Each map is one step on a path, with the distinguished child carrying $u$ and each of its $s_i$ siblings carrying $x$. A word $P$ in the two maps therefore gives a tree with $O(1+|P|)$ vertices and just one distinguished input. We write $J_j$ for Taylor truncation at $(0,x_0,y_0)$ in the variables $(t,x,y)$ through total degree $j$.

\begin{lemma}\label{lemma:spine}
Fix $0<a<1/2$. Uniformly for $a\le x_0\le1$ and $0\le y_0\le a/2$, for each sufficiently large $j$ there are words $P$ of length at most $Cj$ and real coefficients $c_P$ such that
\begin{equation}\label{eq:spinejet}
     J_j\sum_P c_P\bigl(P(y)-P(x)\bigr)=(y-y_0)^j,
              \qquad \sum_P|c_P|\le C^j .
\end{equation}
The constant depends only on $a,k,d,\lambda_0$.
\end{lemma}

\begin{proof}
We first construct local coordinates for $t,x$ by iterating the two maps. A shorter word will then provide the interpolation nodes for $y$. All complex neighborhoods used in the proof can be chosen uniformly in the indicated real centers.

\paragraph{The two multipliers.}
At the center $M_i$ has fixed points $p_i\in[0,1)$ and $-r_i<0$. They are distinct and extend holomorphically in $t,x$. Set
\[
       H_i(u)=\frac{u-p_i}{u+r_i},\qquad \tau_i=M_i'(p_i).
\]
Then $H_i(M_i(u))=\tau_i H_i(u)$ and
\begin{equation}\label{eq:spineiterate}
       M_i^l(u)=p_i+(p_i+r_i)
                    \frac{\tau_i^l H_i(u)}{1-\tau_i^l H_i(u)} .
\end{equation}
At the center $0<\tau_i<1$. The trace and determinant of the matrix of $M_i$ give
\[
          \tau_i^{1/2}+\tau_i^{-1/2}
                =\frac{\lambda+1+s_i x}{\sqrt{\lambda}}
\]
with the positive square roots there. The Jacobian determinant of the two right sides in $t,x$ is $(s_2-s_1)(\lambda-1)/(2\lambda^2)$, which is nonzero at $\lambda=\lambda_0$. Thus $\tau_1,\tau_2$ are local holomorphic coordinates with inverse on a fixed small bidisk about their central values, by compactness.

\paragraph{Separated poles.}
The inverse image under $M_i$ of $-v$ is $-T_i(v)$, where
\[
                  T_i(v)=s_i x+\frac{\lambda v}{1+v}.
\]
At the center $T_i$ preserves the interval $I_0=[\lambda_0-1,\lambda_0+d]$ and has derivative at most $1/\lambda_0$ there. Its fixed point in $I_0$ is $r_i$. The two fixed points are separated by at least $(s_2-s_1)a$, by subtraction of their fixed point equations. Choose a fixed integer $b$ large enough that $T_1^b(I_0)$ and $T_2^b(I_0)$ have a uniform positive separation.

The maps $M_i$ likewise preserve $[0,1]$ with derivative at most $1/\lambda_0$ there. Each pair of maps preserves a sufficiently small closed complex neighborhood of its interval for $t,x$ close enough to the center. Indeed, first bound the derivatives on a thin convex neighborhood by a constant strictly below one, then shrink the parameter disks. The separation for the two $b$th powers persists on the neighborhood of $I_0$. For each map the distance of two images is also bounded below by a fixed positive multiple of the distance of the arguments, by the fractional linear difference formula. The same lower bound holds for $H_i$ on the neighborhood of $[0,1]$. On these parameter disks we have $0<c\le|\tau_i|\le\rho<1$.

Take $h=\lceil\log_2(j+1)\rceil$ and choose any $j+1$ distinct words $P$ of $h$ blocks, each block $M_1^b$ or $M_2^b$. The pole $-v_P$ of $H_2\circ P$ is obtained by starting with $-r_2$ and pulling back through the word. Thus $v_P$ is the image of $r_2$ under the reversed composition of the corresponding $T_i^b$. Set
\[
                     z_P=-\frac1{y_0+v_P}.
\]
These numbers are bounded uniformly, and throughout the parameter bidisk
\begin{equation}\label{eq:spineseparation}
          \prod_{P'\ne P}|z_P-z_{P'}|\ge c_1^j
\end{equation}
for a constant $c_1>0$. In fact, if the two reversed compositions agree in their first $\ell$ outer blocks and differ in the next, the separation is at least $c_2^{1+\ell}$ with $0<c_2<1$. For fixed $P$ the sum of these agreement lengths over the other words is bounded by $\sum_{\ell=1}^h 2^{h-\ell}\le 2(j+1)$.

Write $E_P=H_2(P(y))-H_2(P(x))$. By the pole formula,
\[
       E_P=(y-x)\frac{D_P(t,x)}{1-z_P(y-y_0)},\qquad
       D_P(t,x)=\frac{H_2(P(y_0))-H_2(P(x))}{y_0-x}.
\]
The distance lower bounds above give $|D_P|\ge c_3^{1+bh}$ for some $0<c_3<1$. Here and below we work on a fixed polydisk small enough that $|y-x|\ge a/4$.

\paragraph{Inverting the coefficient map.}
Put $K=(p_1+r_1)(p_2+r_2)H_1'(p_2)$, a holomorphic unit. We claim that the linear map with columns
\begin{equation}\label{eq:spineideal}
          J_j\bigl(\tau_1^l\tau_2^m K E_P\bigr),
                    \qquad l,m\ge0,\quad l+m\le j ,
\end{equation}
has a right inverse of norm at most $C_0^j$, from the maximum absolute Taylor coefficient of the target to the sum of the absolute values of the weights.

Take any target polynomial $G$ of total degree at most $j$ with coefficients bounded by one in the centered coordinates. Let $g_i(t,x)$ be the coefficient of $(y-y_0)^i$ in $G/(K(y-x))$ for $0\le i\le j$. These holomorphic functions are bounded by $C^j$ on a fixed bidisk by Cauchy's estimate. Solve
\[
           \sum_P f_P(t,x) D_P(t,x) z_P^i=g_i(t,x),
                              \qquad 0\le i\le j .
\]
The solutions are holomorphic and bounded by $C^j$. Indeed the rows of the inverse Vandermonde matrix are the coefficients of the Lagrange polynomials
\[
                   \prod_{P'\ne P}\frac{z-z_{P'}}{z_P-z_{P'}} ,
\]
and \eqref{eq:spineseparation} and the bound on $1/D_P$ give the estimate. Expand each $f_P$ in the local coordinates $\tau_1,\tau_2$ about their central values and truncate through total degree $j$. This preserves the required Taylor polynomial, since the discarded terms vanish to order at least $j+1$ in $t,x$. Cauchy's estimate on the inverse coordinate bidisk and the binomial theorem give coefficient sum at most $C^j$ also in uncentered powers of $\tau_1,\tau_2$. This constructs the claimed linear right inverse, preserving real coefficients.

\paragraph{Realization by finite words.}
For an integer $B$ to be fixed put $L=Bj$. Consider the actual word
\[
                    Q=M_1^{L+l}\circ M_2^{L+m}\circ P .
\]
By \eqref{eq:spineiterate}, uniformly on a fixed polydisk,
\begin{equation}\label{eq:spineerror}
     \frac{Q(y)-Q(x)}{(\tau_1\tau_2)^L}
             =\tau_1^l\tau_2^m\bigl(K E_P+O(\rho^L)\bigr).
\end{equation}
Indeed the inner long block has difference $(p_2+r_2)\tau_2^{L+m}(E_P+O(\rho^L))$, with both values within $O(\rho^L)$ of $p_2$. The outer long block multiplies this difference by $(p_1+r_1)\tau_1^{L+l}(H_1'(p_2)+O(\rho^L))$.

By Cauchy's estimate the Taylor coefficient map for the left sides of \eqref{eq:spineerror} differs from \eqref{eq:spineideal} in operator norm by at most $C_4^j\rho^L$, for the same norms as above. Choose $B$ with $C_0 C_4\rho^B<1/2$. Composing with the right inverse just constructed gives an operator within $2^{-j}$ of the identity, so the perturbed map has a right inverse of norm at most $2C_0^j$. Use the target $(y-y_0)^j$. Restoring the common factor $(\tau_1\tau_2)^L$ multiplies this target through degree $j$ by its central value alone. Dividing the weights by that value costs at most another fixed exponential in $j$. All words have length $O(j)$, proving \eqref{eq:spinejet}.
\end{proof}

\subsection{A prescribed prefix with a large first derivative}

\begin{proof}[Proof of \eqref{eq:indinner}]
Choose $a\in(0,1/2)$ and a closed interval $I\subset[a,1)$ whose interior has positive probability under $X_T(\lambda_0)$. Let $H$ be a fixed constant larger than $4d/(a\lambda_0)$. For large $j$ take
\[
     n=\left\lfloor\frac{\log j}{2\log d}\right\rfloor,\qquad
     r=\left\lceil\frac{\log(n/H)}{\log(d/\lambda_0)}\right\rceil .
\]
Take $r$ levels of degree $d$ followed by $n$ levels of degrees $d_1,\ldots,d_n$ and put the same $x$ at every terminal. In the last $n$ levels use the nearly critical prefix of \cite{Sh}. With $\theta=\log(\lambda_0/k)/\log(d/k)$ choose $d_i=d$ when $\lfloor i\theta\rfloor-\lfloor(i-1)\theta\rfloor=1$ and $d_i=k$ otherwise. Thus
\[
          c_l=\lambda_0^l/(d_1\cdots d_l)=(d/k)^{\{l\theta\}}\in[1,d/k],
               \quad 0\le l\le n .
\]
The number of vertices is $O(d^{r+n})=o(j)$, while the height is $O(N)$. The root response $Y(t,x)$ satisfies
\begin{equation}\label{eq:amp}
 \frac{1}{Y(t,x)}=
       \sum_{l=0}^{r-1}\left(\frac{\lambda}{d}\right)^l+
       \left(\frac{\lambda}{d}\right)^r
       \left(\sum_{l=0}^{n-1}c_l\left(\frac{\lambda}{\lambda_0}\right)^l+
                    \frac{c_n}{x}\left(\frac{\lambda}{\lambda_0}\right)^n\right).
\end{equation}
Indeed the reciprocal is updated by $z\mapsto1+(\lambda/d_i)z$ at every homogeneous level of degree $d_i$.

For any polynomial $U$ as in Lemma~\ref{lem:diagonal} let $y(t)=Y(t,U(t))$, $x_0=U(0)$ and $y_0=y(0)$. Since $H\lambda_0/d\le n(\lambda_0/d)^r\le H$, the values $y_0$ are bounded away from zero and at most $a/2$. Differentiating the reciprocal gives
\[
        (1/y)'(0)\ \ge\ (\lambda_0/d)^r
              \left(\frac{n(n-1)}{2\lambda_0}-\frac{dN}{ka^2}\right)
                     \ \ge\ c N .
\]
The potential negative term comes only from $U'(0)$. In particular $|y'(0)|\ge c' N$ with fixed $c'>0$.

Apply Lemma~\ref{lemma:spine} at $(0,x_0,y_0)$. Substituting $x=U(t)$ and $y=y(t)$ in an identity of total degree through $j$ gives equality through degree $j$ in $t$. Thus a real linear combination of our tree responses has coefficient of $t^j$ equal to
\[
                     [t^j](y(t)-y_0)^j=y'(0)^j .
\]
Each response is of the form $\mathcal R_{\mathcal T}(t,U(t))$. The path has a single bottom input, either $U$ or the tree in \eqref{eq:amp}. Its side inputs are all $U$. The sum of the absolute coefficients of the combination is at most $B^j$ and all trees have size parameter at most $A$, where $A,B$ are fixed independently of the choice of $U$. We may therefore choose these bounds first and then take $D$ so large that $B e^{-D}<c'/2$. With $U$ supplied by Lemma~\ref{lem:diagonal} for these choices we get
\[
        (c'N)^j\le B^j\left(e^{Cj}\|X_j\|_2+e^{-Dj}N^j\right).
\]
This proves $\|X_j\|_2\ge(c''N)^j$. Finally
$\|X_j\|_2\le\|X_j\|_1^{1/3}\|X_j\|_4^{2/3}$
and $\|X_j\|_4\le(C_4N)^j$ by \cite[Theorem~1.1]{Sh}. Hence the same lower bound with a new constant holds in $L^1$ and therefore in every $L^{p_0}$ under consideration. The corresponding upper bounds are those of \cite{Sh}.
\end{proof}

\section{The growth scale on a typical tree}\label{sec:typical}

A lower bound in every finite moment norm still permits the large coefficients to be confined to sets of exponentially small probability. We recover the growth scale on one typical tree by propagating a finite obstruction through a number of branching vertices proportional to the order of differentiation.

\begin{theorem}\label{th:typical}
Fix $k\le\lambda_0<m_0$ for a nonconstant leafless law with minimum $k$. With $X_j$ as in Theorem~\ref{th:ind} set
\[
     B_j=\begin{cases}
                  \log(e+j), &\lambda_0>1,\\
                  j,&\lambda_0=1 .
          \end{cases}
\]
There is a deterministic number $0<L<\infty$ depending on the law and the center such that
\[
                   \limsup_{j\to\infty}\frac{|X_j|^{1/j}}{B_j}=L
                                  \qquad\text{almost surely}.
\]
The same conclusion holds for the reduced escape conditional on survival.
\end{theorem}

\subsection{A zero-one law for the growth rate}

Write $t=\lambda-\lambda_0$. For a formal series $f$ let $\ell(f)=\limsup_{j\to\infty}|[t^j]f|^{1/j}/B_j$. The class $\mathcal A_b=\{f:\ell(f)\le b\}$ for $0\le b<\infty$ is a Borel algebra closed under substitution into analytic germs. Indeed for any $R>b$ the degree-$j$ truncation of each member converges uniformly to its constant term on $|t|\le1/(R B_j)$ as $j\to\infty$. This follows by geometric domination of the positive orders using $B_l\le B_j$ for $l\le j$. Analytic substitution of finitely many such truncations is uniformly bounded there, and preserves the coefficient of order $j$ of the formal composition. Cauchy's estimate bounds this coefficient by $C(R B_j)^j$. Let $R$ decrease to $b$. A shift by any fixed number of coefficients preserves $\mathcal A_b$ since $B_{j+1}^{(j+1)/j}/B_j\to1$.

Every formal power series algebraic over the fraction field of $\mathcal A_b$ belongs to $\mathcal A_b$. Repeat the truncation in Section~\ref{sec:fixed} with the minimal polynomial cleared of denominators. After dividing by the indicated power of $t$ the new polynomial has coefficients in $\mathcal A_b$ and its root at zero is simple. The implicit function theorem expresses the formal solution as a convergent function of the finitely many polynomial coefficients near their constant terms. The substitution property applies.

Consequently the ordered-difference and conditioning proof of Theorem~\ref{th:fixed} works with $\mathcal A_b$ throughout. The inverse fractional linear maps preserve this class on the relevant germs and every excluded series is transcendental over its fraction field. Thus $\Prob(\ell(X)\le b)$ is zero or one. Taking rational $b$ makes $\ell(X)$ deterministic. It is finite by the upper bounds of \cite[Theorem~1.1]{Sh}, Markov's inequality and Borel--Cantelli.

\subsection{A finite obstruction for Taylor polynomials}

Suppose that $\ell(X)=0$ almost surely. Then the degree-$j$ Taylor polynomial $V_j$ converges uniformly to its constant term on $|t|\le C/B_j$ for every fixed $C$, almost surely. Fix a small $\gamma>0$ to be chosen and put $n=\lfloor\gamma B_j\rfloor$. Use the coordinate $w=nt/\lambda_0$. Take the constants of the propagation argument in Section~\ref{sec:fixed}, with $V$ the closed neighborhood of the negative interval $[-C_0,-a]$. Call an ordinary subtree good if $V_j(0)\ge c$ and its polynomial varies from this value by at most $\varepsilon<c/2$ on $|w|\le40$. Its probability $g_j$ satisfies
\begin{equation}\label{eq:growtyp}
            \Prob(L_1\le l_0)\,
            \E[D\mathbf1_{\{D\le d_0\}}g_j^{D-1}]\ge \beta>1
\end{equation}
for large $j$. Here $D$ and $L_1$ denote the branching degree and unary length of Section~\ref{sec:fixed}. We may choose $\beta$ before $\gamma$ by taking $c$ small. The pullbacks \eqref{eq:pull} operate on $|w|<40$ with good polynomial side inputs, since $40\lambda_0/n$ is eventually less than the fixed radius used there.

For $\lambda_0>1$ take the prescribed prefix of Section~\ref{sec:fixed} of height $n$ with initial degree $d>\lambda_0$ and all other degrees chosen by the same rotation rule. Write $q_n$ for the total number of vertices, including terminals, so $q_n=O(d^n)$. For $\lambda_0=1$ use a single chain of $n$ unary vertices and put $q_n=n+1$. In this case the initial event will be imposed on one ordinary child of a branching root. In both cases set $c_i=\lambda_0^i/(d_1\cdots d_i)$ as in Section~\ref{sec:fixed}, with $c_i=1$ on the chain.

Require the terminal polynomials to have central values at least $2b_*>0$ and to vary by at most $b_*$ from these values on $|w|\le40$. For small fixed $b_*$ this has probability at least $1/2$ at each terminal. In the branching case group these functions into classes of diameter at most $e^{-n^2}$ on $|w|\le20$, as in \cite[Appendix on prescribed finite trees]{Sh}. Indeed the coefficients in powers of $w/40$ are bounded by two. Keep the first $\lceil4n^2\rceil$ coefficients and partition each into intervals of length $e^{-2n^2}$. The geometric tail and rounding error give the stated diameter, with at most $\exp(Cn^4)$ classes. Use one class of largest probability at every terminal. The probability of the prefix and all terminal restrictions is at least
\begin{equation}\label{eq:typcost}
       \begin{cases}
               \exp(-C n^4 q_n),&\lambda_0>1,\\
               \tfrac12 p^n,&\lambda_0=1.
       \end{cases}
\end{equation}
There is no grouping on the chain.

Write the response of this finite tree with its terminal polynomials as $P/Q$. Start with $(P_i,Q_i)=(V_j,1)$ at each terminal and combine child pairs by
\[
          P=\sum_i P_i\prod_{h\ne i}Q_h,\qquad
          Q=\lambda\prod_i Q_i+P .
\]
On $|w|\le20$ the pair has norm at most $\exp(Cq_n)$ by multiplying the child bounds and paying a constant per vertex. We claim that for every holomorphic $\varphi$ on $|w|<40$ with values in $V$, at some point of $|w|\le8$,
\begin{equation}\label{eq:typhit}
          P/Q=\varphi,\qquad
          |Q|\ge
          \begin{cases}
                  \exp(-C q_n\log n),&\lambda_0>1,\\
                  c_*,&\lambda_0=1
          \end{cases}
\end{equation}
for a fixed $c_*>0$. Controlling the denominator at the intersection is essential because the numerator and denominator can have common factors.

For equal terminal input $F$, a representative of the chosen class or the actual polynomial on the chain, put $z=1+w/n$. Write $Y_h$ for the reciprocal escape at level $h$ under these equal inputs. Then
\[
       Y_0=\sum_{i<h}c_i z^i+c_h z^h Y_h,\qquad
       c_h z^h Y_h=\sum_{i=h}^{n-1}c_i z^i+c_n z^n/F .
\]
As in Section~\ref{sec:fixed}, $Y_0/n$ tends locally uniformly near $2\pi i$ to $\bar c(e^w-1)/w$, with a simple zero there. In particular $Y_0$ has an inverse $w=w_n(u)$ on any fixed bounded disk in $u$ for large $n$, with $w_n(u)\to2\pi i$ and $w_n'=O(1/n)$ uniformly. This follows by Rouché's theorem on a small fixed circle about the simple zero and differentiation on its interior near the zero.

The compact set $1/V$ lies strictly in the left half-plane. Choose $\delta>0$ small so that its closed $2\delta$ neighborhood remains there. Work in the $u$ disk of radius $\delta$ about $u_*=1/\varphi(2\pi i)$, using $w=w_n(u)$. Uniformly on this disk,
\begin{equation}\label{eq:typinter}
                  c'\le |Y_h|\le C(n+1)\qquad(0\le h\le n).
\end{equation}
The upper estimate follows from the second sum. If $h/n\to0$, then the first sum has nonnegative real part for large $n$ since each $z^i$ there is close to one. Use $\Re u\le-c'$ in the first identity. If $h/n\to s\in(0,1)$, the first sum divided by $n$ tends by summation by parts to $\bar c\int_0^s e^{2\pi i x}\,dx\ne0$. Finally if $h/n\to1$, divide the second identity by $z^h$. Every remaining power is close to one and $\Re(1/F)$ is bounded below by a positive constant. These three cases prove the uniform lower estimate by subsequences.

At each step the homogeneous denominator $\lambda+\sum X_i$ equals $d_{h+1}Y_h/Y_{h+1}$ and hence has modulus at least $c''/n$. Perturbing every terminal by at most $e^{-n^2}$ in the branching case changes all the escapes on this disk by at most $e^{-n^2/2}$. In fact, while the child errors are at most $c''/(2dn)$ the denominators remain at least $c''/(2n)$ in modulus and the one-step error is at most $C n^2$ times the largest child error. Induction gives the estimate. Thus the perturbed reciprocal root response differs from $u$ by $o(1)$ uniformly, since $Y_0=u$ stays bounded and bounded away from zero. Moreover
$1/\varphi(w_n(u))=u_*+o(1)$ uniformly by Cauchy's estimate. Rouché's theorem on $|u-u_*|=\delta$ gives the intersection. Multiplying the perturbed denominators gives the first lower bound for $Q$. On the chain $P=F$ throughout, and $|Q|=|F/\varphi|$ at the intersection. This proves \eqref{eq:typhit}.

\subsection{Propagation to order proportional to the Taylor degree}

Place above this finite tree a path of at most $\delta_1 j$ branching vertices, each of degree at most $d_0$, with at most $l_0$ unary steps on each intervening edge, and good side inputs represented by their polynomials. Allow also up to $l_0$ unary steps above the highest branching vertex. Each additional step acts on $(P,Q)$ by the matrix
\[
                \begin{pmatrix}1&s\\1&\lambda+s\end{pmatrix}
\]
where $s$ is the sum of the side inputs, zero on a unary step. Both the matrix and its inverse are bounded on $|w|\le20$ by fixed constants, since the determinant is $\lambda$. Let $(P_*,Q_*)$ be the resulting pair. Pull the constant negative target at the top back to the prescribed prefix as in \eqref{eq:pull}. For a short unary stretch above the top use the target specified after that formula, so that the pulled target is in $V$. For the chain case place the prescribed chain directly below a branching vertex with good other children, using \eqref{eq:pull} with $L=0$ at this step. In all cases the pullback construction and \eqref{eq:typhit} give a point $|w|\le8$ where $P_*/Q_*$ is the fixed negative target. At that point
\[
       |Q_*|\ \ge\ c\exp(-C\delta_1 j)\,|Q|.
\]
Indeed the product of inverse matrices bounds the norm of the bottom pair by $C\exp(C\delta_1 j)$ times the norm of the top pair, which here is a constant times $|Q_*|$.

The top ordinary tree cannot be good for sufficiently small fixed $\delta_1,\gamma$ and all large $j$. Otherwise let $V_j^*$ be its good Taylor polynomial. By the formal recursion $P_*-Q_*V_j^*$ vanishes to order at least $j+1$ at zero. On $|w|\le20$ its modulus is at most $C\exp(C\delta_1 j+Cq_n)$. On $|w|\le8$ it is thus at most
\[
             C(8/20)^{j+1}\exp(C\delta_1 j+Cq_n).
\]
At the intersection its modulus is at least $c |Q_*|$ because the real part of $V_j^*$ is positive. For $\lambda_0>1$ take $\gamma\log d<1/2$ so that $n^4 q_n=o(j)$. For $\lambda_0=1$ we have $q_n\le\gamma j+1$ and the constant lower bound in \eqref{eq:typhit}. In either case this is a contradiction by taking $\delta_1$ and then $\gamma$ sufficiently small. All matrix bounds and the constants multiplying $\delta_1 j,q_n$ are independent of these choices.

For $\lambda_0>1$ the initial event of \eqref{eq:typcost} already has a branching root. For $\lambda_0=1$ require a fixed supported branching degree at most $d_0$, the chain event in the first child and good other children. Conditional on a branching root let $b_0$ denote the probability of the resulting initial event. In the two cases respectively it is at least $\exp(-o(j))$ and $c p^n$. Define the event at the next stage by choosing a branching vertex of degree at most $d_0$, with one child leading through at most $l_0$ unary steps to the preceding event and every other child good. Up to stage $l=\lfloor\delta_1 j\rfloor-1$ the choices of this child are disjoint by the incompatibility just proved. Independence and \eqref{eq:growtyp} give $b_l\ge\beta^l b_0$ for the conditional probabilities. This exceeds one, in the chain case after imposing also $\gamma\log(1/p)<\delta_1\log\beta$. This proves Theorem~\ref{th:typical}.

\section{A sharp constant above the minimum offspring number}\label{sec:sharp}

This section treats a fixed center $\lambda_0$ satisfying $k<\lambda_0<m_0$, with $k$ the minimum offspring number. In particular $\lambda_0>1$. The growth rates for typical trees and moment norms have the same upper limit, independent of the offspring law once the center is fixed.
\begin{theorem}\label{th:sharp}
In the preceding range, for each $1\le p_0<\infty$,
\[
       \limsup_j\frac{|X_j|^{1/j}}{\log j}
       =\limsup_j\frac{\|X_j\|_{p_0}^{1/j}}{\log j}
       =\frac{1}{\pi\lambda_0\log\lambda_0}
                     \qquad\text{almost surely}.
\]
\end{theorem}

\subsection{Angular control under the escape recursion}

Fix a small $\delta>0$ with $2\delta<\log\lambda_0$ and $\delta<1/20$. Work on $|\log(\lambda/\lambda_0)|\le\eta$, for $\eta$ tending to zero. It suffices for angular estimates to use the upper half, so $0\le\arg\lambda\le\eta$. Write
\[
    a=\frac{\log\lambda_0-\delta}{\eta},\qquad
    b=\pi-4\delta,\qquad E=e^{a(b-\delta)},\qquad T=E e^{-a\delta}.
\]
To a complex number $z=r e^{-i\phi}$ assign the nonnegative function $\Phi(z)=r g(\phi)$, where
\[
 g(\phi)=\max\left\{0,\ -E\sin(\delta+\phi),
  \ \max_{\delta\le u\le b}
     e^{a(u-\delta)}\bigl(\cos(\phi-u)+a\sin(\phi-u)\bigr)\right\}.
\]
Set $\Phi(0)=0$. This is subadditive as a maximum of real linear forms. We record its elementary properties. On $[-\delta,b]$ the last maximum is attained at the nearest point to $\phi$ in $[\delta,b]$, by differentiation in $u$. In particular $g$ is zero on $[-\delta,\delta-2/a]$ and equals $e^{a(\phi-\delta)}$ for $\delta\le\phi\le b$. For $b\le\phi\le2\pi-\delta$ the last maximum, if positive, is bounded either by the value at $u=b$ or by the value at $u=\delta$, since the only possible interior stationary point is a minimum. The latter endpoint cannot be positive unless $\phi<\pi+\delta$, where $u=b$ dominates for large $a$. Thus on this arc
\[
       g(\phi)=E\max\{0,-\sin(\delta+\phi),
                        \cos(\phi-b)+a\sin(\phi-b)\}.
\]
It follows that outside $[-\delta-\nu,\delta+\nu]$ modulo $2\pi$ one has $g\ge c_\nu e^{a\nu}$ for every fixed $0<\nu<\delta$. Moreover $g$ is nondecreasing on $[0,\pi]$ and nonincreasing on $[-2\delta,0]$ for large $a$.

For $y=S/(\lambda+S)$ there exist fixed $M,C<\infty$ and $q<1$ such that if $|S|>M$ or $\Phi(S)\le T$, then
\begin{equation}\label{eq:gauge}
              |y|\le C,\qquad \Phi(y)\le q\Phi(S)+C.
\end{equation}
When $|S|>M$ the output is close enough to one that $\Phi(y)=0$. Choose $M$ once and for all. Suppose $|S|\le M$, $\Phi(S)\le T$. For $|S|\ge e^{-a\delta/2}$ the direction $\phi$ of $S$ must be in $[-2\delta,b]$, by the preceding formulas. This keeps $\lambda+S$ away from zero. Put $\psi=\phi+\arg\lambda$ and $v=|S/\lambda|$. If $0\le\psi\le b+\eta$, let $\chi=-\arg(1+v e^{-i\psi})\in[0,\psi]$. The output direction is $\psi-\chi$. When this is at least $\delta$,
\[
 \Phi(y)\le \frac{|S|}{|\lambda|}
       e^{a(\psi-\delta)}
          \frac{ e^{-a\chi}}{|1+v e^{-i\psi}|}.
\]
Here if $\psi-\chi>b$, use also $\cos v+a\sin v\le e^{av}$ for $0\le v\le\eta$ with $v=\psi-\chi-b$. The final quotient is at most one. For $\psi\le\pi/2$ this is immediate. Otherwise $\log|1+v e^{-i\psi}|\ge-C_\delta\chi$ by differentiating in $v$, since the ratio of the derivative of the logarithm to that of $\chi$ is $(v+\cos\psi)/\sin\psi$. If $\phi<\delta$ the displayed bound is bounded by a constant. Otherwise use $e^{a\eta}/|\lambda|\le e^{-\delta/2}$. When the output direction is between zero and $\delta$, $g\le1$. For $\psi<0$ the angle moves toward zero and the modulus decreases by at least the factor $1/|\lambda|$. This proves \eqref{eq:gauge} in this range.

For $|S|<e^{-a\delta/2}$, rotation by $\arg\lambda$ increases $g$ by at most the factor $e^{a\eta}$ plus a bounded additive error. Indeed on $[\delta,2\pi-\delta]$ one has $g'\le a g$ wherever differentiable. For the last trigonometric term this follows from $0\le\phi-b\le\pi$ wherever that term is active. The sine barrier can be active with positive derivative only at a fixed positive distance from its left zero, since the last term dominates near $\pi-\delta$. The remaining arc has $g\le1$. The additional angular change due to $1+S/\lambda$ is $O(e^{-a\delta/2})$ and is toward the positive real axis. By the monotonicity noted above it suffices to estimate the change away from the arc $[-2\delta,\pi]$. There $g\ge c_\delta E$ and $|g'|\le C a E$ up to a fixed enlargement within $(b,2\pi-\delta)$, so the relative increase is $o(1)$. Now $|y|\le(1+o(1))|S|/|\lambda|$ and $e^{a\eta}/|\lambda|\le e^{-\delta/2}$. This proves \eqref{eq:gauge} also for small $S$.

\subsection{A uniform exponential moment}

Work up a wired tree of arbitrary finite height with boundary value one. Given the child functions let $S$ be their sum. If anywhere in the upper half disk $|S|\le M$ and $\Phi(S)>T$, replace the parent function by the constant one, calling this a stop. Otherwise use the usual update on the whole disk, with reflection for the lower half. The decision is measurable by continuity and compactness, and \eqref{eq:gauge} gives holomorphic functions bounded by a fixed constant. Denote such a response by $Y$, and let
\[
          D=\sup\Phi(Y),\qquad m=\inf |Y|,
\]
with extrema over the closed upper half disk. The notation $D$ is local to this proof. We show
\begin{equation}\label{eq:mgfphi}
                 \E[e^D\mid Z=d]\le2
\end{equation}
uniformly in the height and degree, for sufficiently small $\eta$. At a terminal this holds with $D=0$.

Here is the lower-tail estimate needed in the induction. Assuming the moment bound at all previous heights, for every fixed $\varepsilon>0$ there is $c>0$ such that
\begin{equation}\label{eq:lowerphi}
                \Prob(m<c)\le\varepsilon
\end{equation}
at all those heights, for sufficiently small $\eta$. We include the details because one cannot assume that complex responses stay bounded away from zero.

For any $0<\nu<\delta$, the angular estimates imply
\[
        \Re S\ge \cos(\delta+\nu)\sum_i m_i-
                                  C_\nu e^{-a\nu}\sum_i D_i .
\]
In what follows constants may depend on the fixed $\nu$. Choose $\delta$ initially so small that
$\lambda_0/\cos(2\delta)<L_0<m_0$ for some $L_0$. Fix $r>0$ small and put $W=\min(1,m/r)$. For child variables $W_i$, at a nonstopped vertex use
$|Y|\ge |S|/(|\lambda|+|S|)$ and the last inequality to obtain
\begin{equation}\label{eq:Wlower}
    W\ge \min(1,\sum_i W_i/L_0)-C_r e^{-a\nu}\sum_i D_i .
\end{equation}
Indeed the first term follows from $r\cos(2\delta)\sum_i W_i$ in place of $|S|$, using $(1-r)L_0\cos(2\delta)>\lambda_0 e^\eta$, and the error follows by Lipschitz continuity. This is also true at a stop.

Choose a finite $d_1$ with $\E[Z\mathbf1_{\{Z\le d_1\}}]>L_0$. If $\E W_i\ge u$, independence and concavity in each argument give
\[
         \E W\ge \sum_{d\le d_1}\Prob(Z=d)
             \E\min(1,\operatorname{Bin}(d,u)/L_0)
                                 - C_r d_1 e^{-a\nu}.
\]
Indeed a variable in $[0,1]$ can be replaced by a Bernoulli variable of its mean for a lower bound. The sum has derivative greater than one at $u=0$. Thus $\E W\ge u$ persists at every available height for fixed small $u>0$. In particular $\Prob(W\ge u/2)\ge u/2$.

Choose a fixed depth $l$ so that, with probability at least $1-\varepsilon/4$, there are enough vertices at that depth to make the conditional probability of no descendant with $W\ge u/2$ at most $\varepsilon/4$. This is possible by independence and almost sure divergence of generation sizes, since the tree is leafless and branches with positive probability. Restrict also the first $l$ levels to a sufficiently large fixed bound on all degrees, losing probability at most $\varepsilon/4$. By \eqref{eq:mgfphi} the sums of the $D_i$ in these finitely many steps can be bounded by a fixed constant except with probability $\varepsilon/4$. For this last union bound one may condition on the existence of each vertex, which depends only on its ancestors. At heights less than $l$ use the wired terminals directly. Iterating \eqref{eq:Wlower} along a successful path now proves \eqref{eq:lowerphi}, since the accumulated error tends to zero.

To close the induction, choose an arbitrarily small fixed $\varepsilon_1>0$. Conditional on $Z=d$, except on an event of probability at most $\varepsilon_1^d$, at least half the children have $m_i\ge c$ and $\sum_i D_i\le A d$, by \eqref{eq:lowerphi}, the binomial bound, and \eqref{eq:mgfphi} at the preceding height. Choose $\varepsilon$ sufficiently small and $A$ sufficiently large. On this event throughout the disk $|S|\ge c d/4$ and $|\arg S|\le\delta+2\nu$ for any fixed sufficiently small $\nu>0$, once $\eta$ is small. Indeed all terms outside the sector of half-angle $\delta+\nu$ have total modulus at most $C_\nu e^{-a\nu} A d$. Choose $\nu$ after $c$, using the bound \eqref{eq:lowerphi} first with a fixed $\nu=\delta/2$. At real bias $\lambda_0$ and with $|S|\ge c/4$, the update strictly contracts every nonzero argument in $[-\delta,\delta]$ toward zero, uniformly at the endpoints. By compactness including $|S|=\infty$, the output for small enough $\nu,\eta$ has argument of modulus strictly less than $\delta$ by a fixed margin. Hence $D=0$. Moreover a stop is impossible on this event. Indeed $\Phi(S)\le Ad$ by subadditivity, and $|S|\le M$ implies $d\le4M/c$, so $Ad<T$.

In all cases \eqref{eq:gauge} gives $D\le q\sum_iD_i+C$. Thus by Hölder's inequality
\[
      \E[e^D\mid Z=d]\le
           1+e^C \varepsilon_1^{(1-q)d}2^{qd}\le2
\]
if $\varepsilon_1$ was sufficiently small. This closes the induction. The stop probability is at most $\varepsilon_1^d$ and also at most $2^d e^{-T}$ by subadditivity. Splitting the degrees at $T/2$ bounds it by $\exp(-c_1 T)$ uniformly in $d$.

\subsection{Coefficient upper bound}

Choose $0<c_2<(\pi-6\delta)(\log\lambda_0-\delta)$. For wired height $h$ take $\eta=c_2/\log h$. Then $T=h^\alpha$ for a fixed $\alpha>1$. The stopped approximation on the real diameter differs in mean from the actual escape by at most $Ce^{-c h}$. To check this, at a stop the error against the wired value is at most one. Otherwise, as in \cite[proof of the stopped approximation]{Sh}, the error against the wired value at real bias $x$ is at most
\[
       \sum_i \frac{|Y_i-X_{i,\mathrm{wired}}|}
                          {x+\sum_{l\ne i} X_{l,\mathrm{wired}}}.
\]
Conditional on degree $d$ the mean reciprocal in each term is at most $C/d$, by counting siblings with positive escape above a fixed threshold at the upper end of a compact interval containing these biases. It is independent of the numerator. Thus the stop error at height $h$ is at most $(1+C)^h e^{-c_1 T}$. The ordinary wired error is exponentially small by the path estimate of Section~\ref{sec:block}. This estimate applies on every compact subinterval of $(0,m_0)$ even for $p=0$. Use the chosen upper endpoint in place of $\lambda_+$ in that argument, where the limiting expectation is still $p<1$. Real errors are bounded, hence the same exponential conclusion holds in every fixed finite moment norm after changing constants.

The stopped approximations are uniformly bounded on the complex disks about $\lambda_0$ of radii $r_h=\lambda_0(1-e^{-\eta})$. For every fixed $0<\theta<1$, consecutive differences are exponentially small in $L^{p_0}$ on the disk of radius $\theta r_{h+1}$. Indeed evaluate by norm-one linear functionals and apply the two-constants theorem on each half disk, where the real diameter has harmonic measure bounded below on this smaller disk. Cauchy's estimate gives locally uniform convergence of the real derivatives of every fixed order on the shrinking central intervals. At the center these limits are the actual derivatives by \cite[the approximation lemma]{Sh}, or by comparing order-$j$ forward differences of step $h^{-2}$, using exponential real accuracy and a uniform bound on derivative $j+1$ on those intervals from the same summable differences. Consequently
\[
           \|X_j\|_{p_0}\le C^j+C\sum_{h\ge h_0}
                              e^{-c h}(\theta r_{h+1})^{-j}.
\]
For $h\le j^{1+\epsilon}$ use monotonicity of the radii. For the remaining tail, $j\log(C\log h)=o(h)$ uniformly. Taking roots, then letting $\epsilon,\delta$ tend to zero, $\theta$ tend to one and $c_2$ tend to $\pi\log\lambda_0$, gives the stated upper bound. Markov's inequality and Borel--Cantelli give the sample upper bound as well.

\subsection{Two separated intervals of nearly critical degrees}

Modify the prefix in the proof of Theorem~\ref{th:typical}. Suppose its deterministic sample upper limit is strictly below $1/(\pi\lambda_0\log\lambda_0)$. Choose $\gamma<1/\log\lambda_0$ close to that endpoint and choose $\epsilon>0$ so that
\[
             L\,\lambda_0(\pi+4\epsilon)<\gamma .
\]
For a height $n\sim\gamma\log j$, put $w=nt/\lambda_0$. The Taylor polynomials converge uniformly to their central values on $|w|\le\pi+4\epsilon$ almost surely, by geometric domination. We move the limiting obstruction from $2\pi i$ to $\pi i$.

Choose a supported $d>\lambda_0$ and write
$\theta=\log(\lambda_0/k)/\log(d/k)\in(0,1)$. Start with a root of degree $d$. Follow it by a nearly critical interval of length $l$ with degrees given by the floor rule of \eqref{eq:amp}, a middle interval of length $s$ with $\lfloor s\theta\rfloor$ levels of degree $d$ followed by the remaining levels of degree $k$, and a final copy of the first nearly critical interval. Choose $l\sim\sqrt{\gamma\log j}$, $s\sim\gamma\log j$ with $\{l\theta\},\{s\theta\}\to0$, so $n=1+2l+s\sim\gamma\log j$. Such choices follow by periodicity or equidistribution, taking successively smaller fixed tolerances. Let $c_i=\lambda_0^i/(d_1\cdots d_i)$ as before. The weights are bounded above, the last weight is bounded away from zero, and the middle interval has bounded total weight by geometric summation at the two ends. The number of vertices is therefore $q_n\le C(n+1)\lambda_0^n$, since generation sizes are nondecreasing.

With common terminal $F$ as before, the reciprocal root escape satisfies
\[
                Y_0(w)/l\longrightarrow C_*(1+e^w)
\]
locally uniformly near $\pi i$, with $C_*>0$. The two short intervals have the same asymptotic average weight, since the cumulative multiplier of the first and middle intervals tends to one. On those intervals $(1+w/n)^i$ tends uniformly to one and $e^w$ respectively. The terminal contribution stays bounded. The limit has a simple zero at $\pi i$.

Repeat the inverse-coordinate argument for \eqref{eq:typhit}. On the small $u$ disks there one now has $c'\le|Y_h|\le e^{Cn}$ uniformly. The upper bound uses $c_h\ge e^{-Cn}$. For the lower bound write $Y_0=u$, $z=1+w/n$. At $h\le n/3$ every term of $\sum_{i<h} c_i z^i$ has positive real part, whereas $\Re u\le-c'$. At $n/3\le h\le2n/3$ that sum has real part of order $l$ from the first nearly critical interval and the middle interval contributes only $O(1)$. For $h\ge2n/3$ use the suffix formula for $Y_h$. The powers $z^{i-h}$ there have arguments of modulus at most $\pi/3+o(1)$, and the terminal $F$ can be restricted to vary so little that the term involving $1/F$ also has positive real part bounded below after division by its positive weight. The first term of the suffix, or $1/F$ at the terminal, gives the lower bound.

Group terminals to accuracy $e^{-n^3}$ on $|w|\le\pi+3\epsilon$, starting from $|w|\le\pi+4\epsilon$. There are at most $\exp(C_\epsilon n^6)$ classes of terminal data. Thus the initial event has probability at least $\exp(-C_\epsilon n^6 q_n)=\exp(-o(j))$. During perturbation the one-step loss is at most $e^{Cn}$ and its product over $n$ steps is absorbed by the accuracy. Thus the intersection is retained with denominator at least $\exp(-C n q_n)=\exp(-o(j))$. In the final maximum-principle estimate use inner radius $\pi+\epsilon$ and outer radius $\pi+2\epsilon$. Their ratio is strictly less than one, so a sufficiently small positive path-length fraction still works. The same amplification over a number of branching steps proportional to $j$ contradicts the initial probability bound. This proves the sample lower bound. Any smaller upper limit in norm would give a smaller sample upper limit by Borel--Cantelli.

\section{The sharp constant at a branching minimum}\label{sec:sharpcritical}

At $\lambda_0=k>1$ the constant changes. Put
\[
       \Psi(z)=\frac{e^z-1}{z},\quad \Psi(0)=1,\qquad
       R_*=\min\{|z|:\Psi(z)\in(-\infty,0]\}.
\]
Then $\pi<R_*<2\pi$. Indeed $\int_0^1 e^{s z}\,ds$ has strictly positive imaginary part for $0<\Im z\le\pi$. At $z=\pi/2+3\pi i/2$ the imaginary part of $\Psi$ is negative, since $e^{\pi/2}>3$. Along the segment from zero to this point the continuous argument of $\Psi$ crosses $\pi$: the argument of $e^z-1$ at the endpoint along the segment is $\pi+\arctan(e^{\pi/2})$, greater than $\pi+\arg z$. There are no zeros of $\Psi$ for $|z|<2\pi$.

The minimizing point in the upper half-plane is unique. In fact it is $x+iy$ with
\begin{equation}\label{eq:minpoint}
    \tan y=y,\quad \pi<y<3\pi/2,\qquad
    (x-1)e^x=\sqrt{1+y^2},\quad x>1 .
\end{equation}
To see this, let $w=x+iy$ minimize the modulus and write $\Psi(w)=-A<0$. Along the circle through $w$ the derivative of the argument of $\Psi$ with respect to the angle is $\Re(w\Psi'(w)/\Psi(w))$. It must vanish, since a transverse intersection with the negative real axis would persist on a slightly smaller circle. Now $w\Psi'(w)=1+A-Aw$, so $x=1+1/A$ and $e^w=-A(1+iy)$. This proves \eqref{eq:minpoint} since $0<y<2\pi$. Each equation has a unique solution in its indicated interval. Numerically $R_*\simeq4.83236153$.

\begin{theorem}\label{th:sharpcritical}
For a nonconstant law with minimum $k>1$ and center $\lambda_0=k$, for every $1\le p_0<\infty$,
\[
       \limsup_j\frac{|X_j|^{1/j}}{\log j}
       =\limsup_j\frac{\|X_j\|_{p_0}^{1/j}}{\log j}
       =\frac{1}{R_* k\log k}
                     \qquad\text{almost surely}.
\]
\end{theorem}

\subsection{A family of half-planes along the regular recursion}

Fix $\pi<R<R_*$, $1<\mu<k$ and $0<\tau<1$. Use the parameter $z=\xi/n$, $\lambda=k e^z$, on the disk $|\xi|\le R$, with $n$ a large integer. We first work on the part $\mathcal K$ where $\Im\xi=b\ge0$ and $\Re\xi\ge-\nu$ for a small fixed $\nu>0$. Let $\phi(s)=\arg\Psi(s\xi)$, with the continuous argument vanishing at $s=0$.

For $\Re\xi\ge0$, $0\le s\le1$, we have
\begin{equation}\label{eq:argflow}
       0\le\phi(s)\le\pi-c_R,\qquad
                     b/2\le\phi'(s)\le b.
\end{equation}
In fact writing $\xi=u+ib$ and differentiating gives
\[
 \phi'(s)-b/2=
     \frac{b\sinh(su)-u\sin(sb)}{2(\cosh(su)-\cos(sb))}\ge0 ,
        \qquad
 \phi'(s)= b+\Im\frac{1}{s\Psi(s\xi)}.
\]
Values at removable points are understood by continuity. The first formula and the definition of $R_*$ imply the bound on $\phi$ by compactness, and the second gives the upper derivative bound. For $-\nu\le u<0$ we retain $0\le\phi'(s)\le b$ and $\phi'(s)\ge b/2-C_R\nu$ by continuity. To see nonnegativity uniformly even as $b\to0$, the smooth function $\phi'(s)$ vanishes at $b=0$, so $\phi'(s)/b$ extends continuously and is $1/2$ at $u=0$.

Let $h_0=\lceil\tau n\rceil$. For $h_0\le h\le n$ put
\[
   x_h=\frac{e^z-1}{e^{hz}-1},\qquad
   \alpha_h=\phi(h/n)-\phi(1/n),\qquad
   \gamma_h=2\alpha_h-\alpha_n+(n-h)b/n+\epsilon .
\]
Here $x_h=1/h$ at zero. The angle of $x_h$ is $-\alpha_h$ and $|x_h|\asymp1/n$. Choose $\epsilon>0$ sufficiently small and then $\nu$ small. Since $\gamma_h-\alpha_h\ge\epsilon$ by the upper derivative bound, while $\gamma_h\le\gamma_n+2C_R\nu$ by the lower one, we obtain uniformly
\begin{equation}\label{eq:sectors}
  \epsilon\le\gamma_h\le\pi-\epsilon,\qquad
  c/n\le \Im(e^{i\gamma_h}x_h)\le C/n .
\end{equation}
Also $|\gamma_h-\gamma_{h-1}|=O(1/n)$ for $h>h_0$.

For a function $Y$ on $\mathcal K$, define
\begin{equation}\label{eq:Phalf}
  P_h(v)=\Im\bigl(e^{i\gamma_h}(x_h-v)\bigr),\qquad
  \mathcal P(Y)=\sup_{\xi\in\mathcal K,\ h_0\le h\le n}
                             \mu^{h-h_0}[P_h(Y(\xi))]_+ .
\end{equation}
The real affine functions $P_h$ depend on $\xi$. At any vertex with $d\ge k$ children put $U=\sum_i Y_i/k$. By \eqref{eq:sectors},
\begin{equation}\label{eq:Paverage}
          \mathcal P(U)\le k^{-1}\sum_i\mathcal P(Y_i).
\end{equation}
Compare the update $Y=F(U)=U/(e^z+U)$ with the regular trajectory $x_h=F(x_{h-1})$. If
\[
      \Im U\le0,\qquad \Im(e^{i\gamma_n}U)\ge c/(2n)
\]
throughout $\mathcal K$, where $c$ is from \eqref{eq:sectors}, then $-\gamma_n\le\arg U\le0$. The update has nonpositive imaginary part, its denominator has modulus at least a fixed multiple of $1+|U|$, and $|Y|\le C$. We claim for a fixed $q<1$ and all sufficiently large $n$ that
\begin{equation}\label{eq:Pstep}
               \mathcal P(Y)\le q k\mathcal P(U)+C .
\end{equation}

Indeed the index $h_0$ costs at most a constant. For $h>h_0$ take $x=x_{h-1}$ and $c_x=1/(e^z+x)$. The defining choice of angles gives $\arg F'(x)=\gamma_{h-1}-\gamma_h$ modulo $2\pi$. The fractional linear difference formula therefore gives
\begin{equation}\label{eq:Phidentity}
 P_h(F(U))=
 \frac{|F'(x)|}{|1+c_x(U-x)|^2}
 \left(P_{h-1}(U)-|U-x|^2\Im(e^{i\gamma_{h-1}}\overline{c_x})\right).
\end{equation}
The coefficient of $|U-x|^2$ inside the subtraction is uniformly positive since $c_x=1+O(1/n)$. The prefactor is $|e^z|/|e^z+U|^2$. Choose $q$ with $\mu<qk<k$. For $|U|\le r$ with $r>0$ sufficiently small, the prefactor is at most $qk/\mu$, as required.

For $|U|\ge r$ positivity of the left side requires $P_{h-1}(U)\ge c'|U-x|^2$. This bounds $|U|$ above and $P_{h-1}(U)$ below by a positive constant, while the prefactor is bounded by some $C_1$. Choose an integer $J$ with $2C_1\mu^{1-J}\le qk$. If $h-1+J\le n$, then
$P_{h-1+J}(U)\ge P_{h-1}(U)/2$ for large $n$ by \eqref{eq:sectors} and the angle increments. Using this later index in $\mathcal P(U)$ proves \eqref{eq:Pstep}. If $h-1+J>n$, positivity is impossible since $P_n(U)\le C/n$ and the index change costs only $O(J/n)$. This proves the claim.

\subsection{The stopping estimate at the branching minimum}

On the wired tree stop at a vertex if the proposed output has
\[
            \mathcal P(Y)>\frac{c}{2n}\mu^{n-h_0},
\]
and replace that output on the full disk by one. A terminal and a stopped output have $\mathcal P=0$ for large $n$. Thus every retained child has $\Im(e^{i\gamma_n}Y_i)\ge c/(2n)$ and nonpositive imaginary part on $\mathcal K$. The hypotheses of \eqref{eq:Pstep} hold at every proposal by induction, since there are at least $k$ children. The estimates extend by reflection to the lower half disk. On $\Re\xi<-\nu$ the transform of Section~\ref{sec:disk} still applies to the stopped tree because a stop has value one. It bounds each output by
$|1-e^z|/(1-|e^z|)\le C_{R,\nu}$ there. Hence the stopped approximations are holomorphic and uniformly bounded on the whole disk.

We verify that both $\mathcal P(Y)$ and the earlier angular quantity $D$ have conditional exponential moments bounded by two. In the definition of $D$ now take the supremum only on $\mathcal K$, use radius $R/n$ for $\eta$, and take the angular tolerance $\delta$ of Section~\ref{sec:sharp} smaller than $\epsilon/10$, decreasing it further if necessary. The estimate \eqref{eq:gauge} holds for every proposal here without a condition on $\Phi(S)$. Indeed the input direction satisfies $0\le-\arg S\le\pi-\epsilon$, exactly the sector used in the proof of that estimate. Thus for both quantities separately, the proposed value is bounded by $q'$ times the sum of the child quantities plus a fixed constant, with a common $q'<1$, by \eqref{eq:Paverage} and \eqref{eq:Pstep}.

The induction proving \eqref{eq:lowerphi} applies on $\mathcal K$, using just the preceding-height bounds on $D$. As in the proof of \eqref{eq:mgfphi}, except with conditional probability at most $\varepsilon_1^d$ for arbitrarily small fixed $\varepsilon_1$, the sum $S$ has modulus at least $c'd$ and argument of modulus at most $\delta+2\nu'$ for a sufficiently small auxiliary tolerance $\nu'>0$. The same strict contraction of the argument makes the proposed angular quantity zero. The proposed modulus is bounded below by a positive constant on $\mathcal K$, and the output argument has modulus at most $\delta$. Hence all the $P_h$ are negative for large $n$, by \eqref{eq:sectors}. Both proposed quantities therefore vanish on this event. Hölder's inequality closes the simultaneous induction for the two exponential moments exactly as in \eqref{eq:mgfphi}, including the proposed values before a stop. In particular the stop probability is at most
\[
                   2\exp\left(-\frac c{2n}\mu^{n-h_0}\right).
\]
For a wired height $H$, take
$n=\lceil(1+\omega)\log H/((1-\tau)\log\mu)\rceil$
with any fixed $\omega>0$. The exponent dominates $H$. The real error estimate and coefficient argument of Section~\ref{sec:sharp}, now with logarithmic radius $R/n$, give the upper bound
\[
    \limsup_j\frac{\|X_j\|_{p_0}^{1/j}}{\log j}
                      \le\frac{1+\omega}{k R(1-\tau)\log\mu}.
\]
Let $\omega,\tau$ decrease to zero, $\mu$ increase to $k$ and $R$ increase to $R_*$. This proves the desired upper bound in norm and almost surely.

\subsection{A short initial interval and a long final interval}

Choose $\xi_*$ with $|\xi_*|=R_*$, $\Im\xi_*>0$ and $\Psi(\xi_*)=-A<0$. This equation has a simple root there. Indeed $\Psi'=0$ would give $e^{\xi_*}=\Psi(\xi_*)=-A$, and then $e^{\xi_*}-1=-A\xi_*$ would force $\xi_*$ real.

Use the lower-bound argument of Section~\ref{sec:sharp} with $\pi$ replaced by $R_*$ and $\lambda_0=k$. Take $n\sim\gamma\log j$, $\gamma<1/\log k$. Starting with a supported degree $d>k$ at the root, follow it by $l$ levels of degree $k$, then $r$ levels of degree $d$, then $n$ levels of degree $k$, with
\[
      r=\left\lfloor\frac{\log n}{2\log(d/k)}\right\rfloor,\qquad
      l=\left\lfloor A n(k/d)^r\right\rfloor.
\]
Here $l\asymp\sqrt n$ and the total height is $n+o(n)$. The number of vertices is $\exp(n\log k+o(n))$. In the coordinate $w=nt/k$ the homogeneous reciprocal root response divided by $l$ tends locally uniformly near $\xi_*$ to
\[
                      \frac{k}{d}\left(1+\frac{\Psi(w)}A\right).
\]
The middle levels have bounded total weight, the first short interval contributes $k/d$, and the final interval contributes the Riemann sum for $\Psi$. The terminal term vanishes after normalization.

On the inverse-coordinate disks at the simple zero $\xi_*$ all intermediate reciprocal responses are bounded above by $e^{Cn}$ and below by a positive constant. Indeed through the first $1+l+r=o(n)$ levels the prefix sum has nonnegative real part, while $\Re Y_0$ is strictly negative. In the final regular interval the remaining $h$ levels have reciprocal response
\[
             \sum_{i<h}(1+w/n)^i+(1+w/n)^h/F .
\]
If $h/n\to s>0$ then division by $h$ gives limit $\Psi(s\xi_*)\ne0$ as $R_*<2\pi$. If $h/n\to0$, use positive real parts as in \eqref{eq:typinter}. This verifies the estimates needed for the perturbation, intersection and path amplification in Section~\ref{sec:sharp}. They give the matching sample lower bound, and therefore the norm lower bound, proving Theorem~\ref{th:sharpcritical}.

\section{Individual orders on a fixed typical tree}\label{sec:everytree}

The two-sided bounds at each order also hold almost surely at a fixed center, with deterministic comparison constants. We use the many disjoint subtrees at a depth proportional to the order. A change in one subtree has a small effect on the root. To rule out cancellation, we keep enough of these changes independent and compare the effects of changing two subtrees at once with the product of their separate effects.

\begin{theorem}\label{th:everytree}
For the law and fixed center of Theorem~\ref{th:typical}, there are deterministic $0<c<C<\infty$ such that almost surely, for all sufficiently large $j$,
\[
                    c B_j\le |X_j|^{1/j}\le C B_j .
\]
The conclusion also holds on the reduced tree conditional on survival.
\end{theorem}

Write $t=\lambda-\lambda_0$ and $\mathcal J_j=\mathbb R[t]/(t^{j+1})$. Equip this algebra with the submultiplicative norm
\[
          |f|_s=\sum_{l=0}^j |[t^l]f|\,(s/B_j)^l .
\]
Let $U$ have the law of the ordinary escape polynomial through degree $j$. For any fixed finite $p$, the estimates of \cite[Theorem~1.1]{Sh} give, for sufficiently small $s>0$,
\begin{equation}\label{eq:jetmoment}
                 \big\||U-U(0)|_s\big\|_p=O(B_j^{-1}).
\end{equation}
Indeed the sum of the bounds on the individual terms is at most $C B_j^{-1}\sum_{l\ge1}B_l\,2^{1-l}$ after decreasing $s$. All constants in this section may depend on the fixed law and bias.

\subsection{Separation after a fractional linear map}

\begin{lemma}\label{lem:separated}
Fix $R_0>1$ and sufficiently small $\eta>0$. Choose $s>0$ sufficiently small, with the option of imposing \eqref{eq:jetmoment} for any one preassigned $p$. There are constants $0<s'<s$, $\varepsilon>0$ and $c,C>0$ with the following property. Take any $r,h\in\mathcal J_j$ satisfying
\[
       0\le r(0)\le R_0,\quad |r-r(0)|_s\le\eta,\qquad
       h(0)=0,\quad |h|_s\le\varepsilon j .
\]
For independent $U,U'$ with the ordinary law conditioned on
$E=\{|U-U(0)|_{s'}\le\eta\}$ put
\[
           f(u)=[t^j]\frac{e^h u}{1+ru}.
\]
Then, uniformly for all large $j$,
\begin{equation}\label{eq:twogroups}
           \Prob\bigl(|f(U)-f(U')|\ge(cB_j)^j\bigr)
                         \ge e^{-Cj}.
\end{equation}
\end{lemma}

\begin{proof}
For $u$ restricted by $E$, the inverse of $1+ru$ has bounded norm at $s'$ by geometric expansion about its constant term. Here $\eta$ is small in terms of $R_0$. In particular $|f(u)|\le (C B_j)^j$.

\paragraph{Bias greater than one.}
We use the proof of Lemma~\ref{lem:diagonal} with the scalar root functional $f$ in place of the Taylor coefficient. More explicitly, fix the interval $I$ and the lower tree of \eqref{eq:amp}. For any fixed linear bound on the path length and any $D>0$ there is a common admissible polynomial $x=V(t)$ such that, for every path under consideration, with bottom input either $x$ or $y=Y(t,x)$ and with response $Z$,
\begin{equation}\label{eq:projectionshift}
       |f(Z)-u_*|\le e^{C_D j}
              \|f(U)-u_*\|_{L^2(\cdot\mid E)}
                        +e^{-Dj}B_j^j
\end{equation}
for any fixed real $u_*$. Here $s$ can be fixed before the linear bound on the path length. To see this, in the proof of Lemma~\ref{lem:diagonal} set $\sigma=s$. The lower height bound is fixed by \eqref{eq:amp}, and the thin neighborhood for the upper path is independent of its length. The lower response and every path response can be kept in an arbitrarily thin neighborhood of $[0,1]$ on the two disks used there by choosing $s$ and the terminal tolerance small. Thus the added factor $1/(1+rZ)$ is bounded there and $|e^h|\le e^{\varepsilon j}$. The truncation in the auxiliary variable still gives weight at most $2j$, with the error multiplied by at most $C e^{\varepsilon j}$. Increase the auxiliary radius to absorb this cost. All constructed trees with the actual terminal restrictions give root polynomials in $E$, by Cauchy's estimate at the smaller radius $s'/B_j$ with $s'/s$ sufficiently small. The constant $u_*$ is reproduced exactly by the kernel. These facts give \eqref{eq:projectionshift} by the same Cauchy--Schwarz argument, since the actual restricted event is contained in $E$.

Here are details on the use of the interpolation in the presence of $r,h$. Use the ideal right inverse in \eqref{eq:spineideal} for the target $(y-y_0)^j$, where $x_0=V(0)$ and $y_0=Y(0,x_0)$. Take the words $Q$ of \eqref{eq:spineerror} with $L=Bj$. At the level of functions in $t,x,y$, for $\Phi(u)=u/(1+ru)$,
\[
 \frac{\Phi(Q(y))-\Phi(Q(x))}{(\tau_1\tau_2)^L}
   =\frac{\tau_1^l\tau_2^m}{(1+rp_1)^2}
             \bigl(K E_P+O(\rho^L)\bigr).
\]
This follows by the fractional linear difference formula, since both outer values equal $p_1+O(\rho^L)$. The estimate holds uniformly when $r$ is within $\eta$ of $[0,R_0]$. Write $T=\tau_1\tau_2$, $T_0=T(0,x_0)$. The polydisk of that proof can be made so small that $\rho\sup|T/T_0|<\rho'<1$. Decrease $s$ and the terminal tolerance to keep $t,V(t),y(t)$ inside this polydisk on $|t|\le s/B_j$. For $y$ this follows directly from \eqref{eq:amp} since $n+r_{\rm top}=O(B_j)$, with $r_{\rm top}$ denoting the number of upper levels there.

Apply the ideal weights, divide by $T_0^L$, multiply by $e^h$ and take $[t^j]$. The main term is exactly $y'(0)^j/(1+r(0)p_1(0,x_0))^2$ by the Taylor identity. The error is bounded by $C_0^j e^{\varepsilon j}(B_j/s)^j(\rho')^L$ by Cauchy's estimate. First take $B$ sufficiently large and then $D$ sufficiently large in \eqref{eq:projectionshift}. The errors are then smaller than half the lower bound from $|y'(0)|\ge c'B_j$. Since $|T_0|$ is uniformly bounded below, the full weight cost is at most exponential. Subtracting $u_*$ cancels in every difference. We obtain $\|f(U)-u_*\|_{L^2(\cdot\mid E)}\ge(c''B_j)^j$. Take $u_*$ to be the conditional mean and use the upper bound for $|f|$ to obtain \eqref{eq:twogroups}.

\paragraph{Bias one.}
Here $B_j=j$. A zero of the leading cosine in the presence of $h$ is avoided by moving a single branching level. Fix a supported $d\ge2$. Let $n=\lceil A j\rceil$ for a large constant $A$ and use $z=1+w/n=\lambda$. Prescribe $m$ unary levels, one level of degree $d$, and $n-m-1$ unary levels on each of the $d$ branches. At the $d$ terminals take independent series $F_i$ through order $j$, requiring $F_i(0)\ge c_0>0$ and $F_i(w/n)=F_i(0)+O(1/n)$ on $|w|\le10$. This costs bounded positive probability by the single-chain argument for \eqref{eq:indone}. The reciprocal of the prefix response is
\[
  Y_m=\frac{z^m-1}{z-1}+z^m\left(1+
             \frac{z}{\sum_i Y_i^{-1}}\right),\qquad
  Y_i=\frac{z^{n-m-1}-1}{z-1}+\frac{z^{n-m-1}}{F_i(w/n)} .
\]
Here $Y_i$ on the right denotes a child reciprocal. Regard $u=m/n$ as a continuous variable in these formulas by taking powers via the logarithm near one.

For $u$ near a fixed sufficiently small $u_0>0$, uniformly on $|w|\le 2\pi$,
\[
       \frac{Y_m(w)+r(w/n)}n
             =\Psi_u(w)+O(n^{-1}),\qquad
       \Psi_u(w)=\frac{(d-1)e^{uw}+e^w-d}{dw}.
\]
Indeed $Y_i/n=(e^{(1-u)w}-1)/w+O(n^{-1})$, with a nonvanishing limit on this disk. The approximations hold also on a slightly larger disk and a small complex neighborhood of $u_0$, so can be differentiated there on smaller neighborhoods. Take $A$ large enough to have $|w/n|<s/j$ throughout. At $u=0$ the first upper zero is $w_*=2\pi i$. Its simple continuation $w(u)$ satisfies
\[
       w'(0)=-(d-1)w_*,\qquad
       w''(0)=-d(d-1)w_*^2+2(d-1)^2 w_* .
\]
Thus $|w(u_0)|<2\pi$ and $\theta'(u_0)\ne0$ for $\theta(u)=\arg w(u)$, with $u_0>0$ sufficiently small. By continuity of the simple zeros these and their conjugates give exactly two zeros inside the circle for $u$ close to $u_0$. More precisely the perturbed upper zero $w_n(u)$ differs from $w(u)$ by $O(1/n)$ including its first derivative, by the argument principle on a fixed small circle about the simple zero. All estimates are uniform in the terminal data and $r$.

The transformed response is $e^{h(w/n)}/(Y_m+r(w/n))$. Up to the factor $n^j$ its coefficient of order $j$ is
\[
          -2\Re\frac{e^{h(w_n/n)}w_n^{-j-1}}
                     {\partial_w(Y_m+r(w/n))(w_n)}
                + O\bigl(e^{\varepsilon j}(2\pi)^{-j}/n\bigr).
\]
The denominator in the leading term has modulus comparable to $n$. Use the same $F_i$ for $m=\lfloor nu_0\rfloor$ and $m+1$. The arguments of the two complex terms differ by
\[
                  -\theta'(u_0)/A+o(1)+O(\varepsilon/A).
\]
Indeed the change from the derivative in the denominator is $O(1/n)$, and that from $h$ is $O(\varepsilon j/n)$ by Cauchy's estimate. Choose $A$ large and then $\varepsilon$ sufficiently small. At least one real part is bounded below in absolute value by a fixed positive multiple of the corresponding modulus. The contour error is exponentially smaller since $|w(u_0)|<2\pi$. Consequently for one of these two choices $|f(U)|\ge(Aj/8)^j$ for all large $j$, after reducing $\varepsilon$ if needed. Each prescribed prefix costs at least $e^{-Cj}$. Coupling the terminal choices as above and summing their two probabilities therefore gives this lower bound on $|f|$ with probability at least $e^{-C'j}$. These candidates belong to $E$ by Cauchy's estimate on $|w|\le1$ and by taking $s'$ sufficiently small in terms of $A$. In contrast, with probability tending to one $|U-U(0)|_s\le\eta$ and then $|f(U)|\le (2j/s)^j$ by the norm bound. Taking $A>32/s$ proves \eqref{eq:twogroups}.
\end{proof}

\subsection{Many independent inputs with separated paths}

Use the tree of successive branching vertices and the first two child directions at each such vertex in the usual labeled construction. A step along a direction consists of the branching vertex followed by the unary stretch in that direction. Other children are side inputs. The distinguished side input is the other of the first two.

A regular step will have branching degree at most $d_0$, stretch length at most $l_0$, and side inputs $V$ satisfying
\begin{equation}\label{eq:localside}
              |V-V(0)|_s\le\delta,\qquad
              V(0)\ge 2a\quad\hbox{for the distinguished side input}.
\end{equation}
The first inequality applies to every side input. Use stricter tests with $\delta/4,3a$ and relaxed tests with $2\delta,a$ in place of $\delta,2a$.

For either specified direction let $p_j$ be the probability of a step satisfying the strict tests, conditional on a branching vertex. Choose $0<\rho<1$, a positive integer $J$ and $a>0$ small with
\begin{equation}\label{eq:branchboost}
   \lambda_0/(\lambda_0+a)^2<\rho,\qquad
   2\rho^J< e^{-2},\qquad 2p_j^{1+J}>3/2
\end{equation}
for $d_0,l_0$ sufficiently large and then all large $j$. When $\lambda_0=1$ take $\rho=1-a/3$, $J=\lceil10/a\rceil$. Indeed $\Prob(X_T(1)<3a)=o(a)$ since $\E[1/X_T(1)]<\infty$ by the geometric initial length and the moment bound in Theorem~\ref{th:Borel}. For $\lambda_0>1$ take $\rho=(1+1/\lambda_0)/2$, then $J$ large and finally $a$ small by positivity of the escape. In either case \eqref{eq:jetmoment} makes the variation tests cost a factor tending to one for every fixed $\delta>0$.

\paragraph{Deterministic estimates.}
An ordinary step with side sum $S$ sends $u$ to $(S+u)/(\lambda+S+u)$. A composition from the top of a path to a free input $u$ has the form
\begin{equation}\label{eq:mxform}
                 F(u)=F(0)+g\,\frac{u}{1+ru}.
\end{equation}
Appending a step at the bottom updates $r,g$, starting at $0,1$, by
\begin{equation}\label{eq:mxupdate}
       r'=\frac{1+r}{\lambda+(1+r)S},\qquad
       g'=g\frac{\lambda}{(\lambda+(1+r)S)^2}.
\end{equation}
At the center, across a branch and its stretch, the derivative in the continuing input in the upward recursion, and that in $r$ in the downward recursion, are at most $\lambda_0/(\lambda_0+a)^2<\rho$ even under the relaxed tests. The upward real interval $[0,1]$ is invariant. The downward value of $r$ belongs to $[0,1/a+l_0]$ after a regular step even if its starting value was larger. On compact intervals these estimates persist with contraction factor $\rho$ in sufficiently small neighborhoods in the coefficient norm. Indeed differences equal the difference of the arguments times the determinant divided by the two denominators, whose inverses near positive constants are estimated by geometric series. There are finitely many possible degrees and lengths. Thus an upward input within a fixed sufficiently small radius of its central value stays within that radius if $\delta$ is small enough and $j$ large. Downward, $|r-r(0)|_s$ is updated to at most $\rho$ times its previous bound plus $C(\delta+s/B_j)$. The contribution to $|\log(g/g(0))|_s$ per step is bounded by $C(\delta+s/B_j+|r-r(0)|_s)$ using the logarithm about the positive constant.

Choose $R_0>2+1/a+l_0$ and take $\eta$ in Lemma~\ref{lem:separated} smaller than the preceding upward radius. We will take $s$ small enough for \eqref{eq:jetmoment} with a sufficiently large fixed $p$ specified below. Let $s',\varepsilon,c,C$ be supplied by that lemma. Take
\[
                   L=\lceil A j\rceil,\qquad T=JL ,
\]
where $A$ is a large constant to be fixed. Our paths have $L+T$ regular steps ending just after the last branch, with no length restriction on its selected ordinary child. At the very top we allow an additional $O(H)$ ordinary steps of bounded degree, where $H=\lceil C_1\log\log(e^e+j)\rceil$. At these top steps use only the weak test $|V-V(0)|_s\le H^{-8}$ on the side inputs. The constants bounding the number and degrees of these extra steps can depend on a fixed finite initial path.

For those extra steps $r(0)=O(H)$ and $|r-r(0)|_s=O(H^{-5})$. In \eqref{eq:mxupdate} the real derivative in $r$ is at most one. As long as the latter error is at most $H^{-4}$ the factor in the difference formula is at most $1+O(H^{-4})$, and changing $S,\lambda$ costs $O(H^2(H^{-8}+s/B_j))$ per step. Summation proves the estimate by induction. The first regular branch returns $r$ to the bounded range with variation $O(\delta)+o(1)$ even if the incoming real value is large, as is seen by writing $r'=1/(S+\lambda/(1+r))$. Consequently for $\delta$ sufficiently small after $A$ the final parameters satisfy
\begin{equation}\label{eq:ancestorcontrol}
 g(0)\ge e^{-C_2(L+T)-o(j)},\qquad
 |r-r(0)|_s\le\eta,\qquad |\log(g/g(0))|_s\le\varepsilon j .
\end{equation}
Here $C_2$ is deterministic. The extra steps cost $O(H\log H)=o(j)$ in the logarithm at the center. These conclusions allow twice the weak tolerance and the relaxed regular tests.

\paragraph{Counting paths.}
From any branching seed follow either of the first two directions for $L$ steps and only the first for $T$ more. Count paths passing the strict tests with the final ordinary child in $E$, and call the count $Z_j$. Since the tests on a specified edge use only its length, the branching degree and the other child subtrees, independence gives
\[
               \E Z_j\ge \Prob(E)2^L p_j^{L+T}.
\]
The last step omits its length restriction, thus changing the product by at most a bounded factor. Moreover $\E Z_j^2\le C_3(\E Z_j)^2$. Indeed for a pair agreeing for $i<L$ steps drop all tests at the splitting vertex and use independence below. Relative to $(\E Z_j)^2$ this gives at most $C(2p_j)^{-i}$ summed over pairs splitting there. The diagonal costs $1/\E Z_j$. The second moment inequality and \eqref{eq:branchboost} imply that with probability at least $c_3>0$ a seed has at least $e^{c_4 L}$ such paths for some fixed $c_4>0$.

We explain why almost surely such a seed can be reached for every large $j$ using the weak initial steps. In the branching tree retain two children if the degree is at most $d_0$ and both stretches are at most $l_0$, and none otherwise. Increase the cutoffs so this offspring law has mean larger than some $b>1$. With positive probability its generation sizes are at least $b^h$ for all $h$. Indeed, after a fixed initial run of full branching the probability of failing to grow by a factor $b$ from size $m$ is at most $e^{-c m}$ by the binomial bound. The sum of these conditional failure bounds can be made smaller than one. Almost surely some finite branching vertex $v$ has this growth property, by independence of the $2^h$ descendant trees in the unpruned binary tree at generation $h$.

Work separately with each fixed address $v$. Expose the retained tree up to generation $H$ below $v$. If there are at least $b^H$ seeds at that level, the probability of no successful seed is at most $(1-c_3)^{b^H}$ by independence. Choose $C_1$ so this is summable in $j$. The initial weak tests with tolerance $H^{-9}$ hold almost surely for all large $j$ on all these paths, including the continuing inputs. To see this, group $2^m\le j<2^{m+1}$, and bound every variation in the group by the absolute coefficient sum through $2^{m+1}$ at radius $s/B_{2^m}$. Its $L^p$ bound is $O(1/m)$ by \eqref{eq:jetmoment} with $s$ decreased by a fixed factor. At most $O(m^{C_1\log 2+1})$ vertices need inspection in these first binary generations and their bounded sets of side inputs. At a fixed branch address the subtree has ordinary law conditional on branching, which costs a fixed factor. Ordinary children have unconditioned laws. The intervening unary steps of bounded length preserve the estimate in probability by conditioning on the corresponding bounded unary prefix. Thus Markov's inequality with $p>C_1\log 2+5$ and Borel--Cantelli give the assertion. Every fixed finite initial path to $v$ is handled separately by the same estimate at countably many ordinary addresses. For these paths arbitrary fixed bounds on initial degrees and lengths can be imposed first and then exhausted.

\paragraph{Keeping inputs independent.}
The exploration uses only the degree and length restrictions. It does not condition on the growth event or the strict tests. For a fixed $v$ expose all the candidate paths from the retained seeds, stopping at the designated ordinary children after the last branching steps. Paths beyond a failed degree or length restriction need not be explored. The candidate subtrees are disjoint. Reveal everything outside them and the indicator of $E$ in each. Reveal also the values at failed sites. Each remaining site still carries an independent conditional law as in Lemma~\ref{lem:separated}. We use $1/2$ as a reference value at a site while it is unrevealed.

Proceed upwards. In each private stretch of $T$ steps keep the site only if every step passes \eqref{eq:localside}, otherwise revealing it. At each vertex above the private stretches, test the possible directions using the current reference values in the other subtrees. Keep the unrevealed sites in a direction only if its side inputs pass \eqref{eq:localside}. At the initial weak steps use instead the tolerance $H^{-8}$ on the side and continuing inputs. Perform these tests before revealing the sites in any rejected direction there. The decisions therefore leave the remaining sites conditionally independent with their original restricted law.

Here are the stability estimates that justify the procedure. Across the private stretch any two permitted values, including the reference, change the output by at most $C\rho^T$ in the norm at $s'$. Across a retained regular step this bound propagates by addition over the continuing directions, since the difference in each direction separately is contracted by $\rho$. Across a weak ordinary step a factor two per direction suffices by the fractional linear difference formula. Thus at any tested side subtree above the private stretches the change from all still hidden values is at most
\begin{equation}\label{eq:influence}
         \Delta_j= C\,2^{L+O(H)}\rho^T
                     \quad\hbox{in the norm at }s' .
\end{equation}
In the norm at $s$ this costs at most an additional factor $(s/s')^j$ by truncation. By \eqref{eq:branchboost}, taking $A$ sufficiently large makes even this larger bound at most $e^{-L}$. These estimates hold inductively. Before each test, the bounds for its child subtrees put their reference values within $e^{-L}$ of every allowed assignment, including values just revealed in a rejected direction. Hence the relaxed tests hold for retained directions under every assignment. The contraction estimates then apply one step higher, as asserted. A bounded unary stretch on a side edge may be included in \eqref{eq:influence} at a fixed constant cost. This argument also shows that no path satisfying the strict tests and the initial tolerance $H^{-9}$ for its actual values is lost. In particular on the growth event for $v$, eventually at least $e^{c_4 L}$ sites remain almost surely.

\subsection{A conditional concentration bound}

\begin{proof}[Proof of Theorem~\ref{th:everytree}]
Condition on the information from the preceding procedure, on its measurable event of at least $e^{c_4L}$ retained sites. For a site $i$ use \eqref{eq:mxform} with the other sites at their references. Write $g_i,r_i$ for the parameters, $g_{i,0}=g_i(0)$ and $h_i=\log(g_i/g_{i,0})$. By \eqref{eq:ancestorcontrol} these inputs meet Lemma~\ref{lem:separated}. Sample two independent conditional values at each retained site. With probability at least $e^{-Cj}$ the two options at $i$ change the root coefficient by at least $g_{i,0}(c B_j)^j$ with the other sites at their references. These tests are independent over the sites.

The direction and at least half the size of each such change persist for arbitrary choices at the other sites. Indeed let $\tilde g_i,\tilde r_i$ denote the parameters after these choices. Each affected side sum changes by at most $C\Delta_j$ in the norm at $s'$ by \eqref{eq:influence}. Iterating \eqref{eq:mxupdate} gives
\[
       |\tilde r_i-r_i|_{s'}+
        |\log(\tilde g_i/g_i)|_{s'}
                   \le C(L+T)e^{O(H\log H)}\Delta_j.
\]
For the weak initial steps one can bound each Lipschitz constant by a fixed polynomial in $H$ from $r(0)=O(H)$ and the positive central denominators. Thereafter the update for $r$ is a contraction at each regular step and each logarithmic increment has bounded Lipschitz constant. These estimates hold also for a final branch with no unary stretch. For the two site options $u,u'$ the difference of root responses is
\[
                   \frac{g_i(u-u')}{(1+r_i u)(1+r_i u')}.
\]
Its change upon replacing the parameters by their tilded versions is at most $g_{i,0}\exp(\varepsilon j+o(j))\Delta_j$ in the norm at $s'$, by the bounds on the inverses in the separation lemma. For the coefficient of order $j$ this costs the additional factor $(B_j/s')^j$. By increasing $A$ the asserted half-size estimate follows. The constants $s,s',c,C,\varepsilon,c_4$ were fixed before $A$, and $\delta$ in the regularity tests is chosen after $A$.

Choose $A$ large enough also that $c_4L> (C+2)j$. Except on an event of summably small conditional probability, at least $e^j$ of the pairs pass the separation test, by the binomial tail bound. Reveal the choices at the other sites and use an independent fair coin on each passing pair, ordering its two values by the sign of the change at the reference. This produces the required conditional law. The root coefficient is strictly increasing in these coins with step at least $(c_5B_j)^j$ for a deterministic $c_5>0$, by \eqref{eq:ancestorcontrol}. The preimage of an interval shorter than this step is an antichain of subsets of the passing sites. Among $m$ fair coins such an antichain has probability at most $2^{-m}\binom m{\lfloor m/2\rfloor}\le C/\sqrt m$, as is seen by counting its intersections with a uniformly random maximal chain. Taking the interval centered at zero of radius $(c_5 B_j/4)^j$ gives a summable probability bound.

For each fixed initial address $v$ and fixed bounds on its finite ancestral path, Borel--Cantelli now gives the lower estimate on the growth event at $v$. A countable union covers almost every tree, with the same comparison constant since the finite initial path affects only the $o(j)$ terms. The upper bound follows from \cite[Theorem~1.1]{Sh} by Markov's inequality and Borel--Cantelli. Erasing finite subtrees proves the conditional assertion.
\end{proof}

\section{The sharp limit at every order above bias one}\label{sec:fullsharp}

We now strengthen the upper limits in Theorems~\ref{th:sharp} and~\ref{th:sharpcritical} to limits. At the sharp scale there are two obstacles to using the preceding separation argument. The cost of the interpolation must have arbitrarily small exponential rate, and its leading terms at the two conjugate singularities can cancel. We use many fewer interpolation nodes and two different numerators. The two resulting phases at the saddle points are nearly orthogonal.

\begin{theorem}\label{th:fullsharp}
Fix $k\le\lambda_0<m_0$ with $\lambda_0>1$. Put
\[
   R=\begin{cases}
         \pi,&\lambda_0>k,\\ R_*,&\lambda_0=k,
      \end{cases}
               \qquad \Gamma=R\lambda_0\log\lambda_0 .
\]
Then almost surely
\[
         \lim_{j\to\infty}\frac{|X_j|^{1/j}}{\log j}
                      =\frac1{\Gamma}.
\]
For every fixed $1\le p_0<\infty$ the same limit holds with $|X_j|$ replaced by $\|X_j\|_{p_0}$.
\end{theorem}

\begin{proof}
We give a quantitative version of Lemma~\ref{lem:separated}. Throughout the proof $B_j=\log(e+j)$ and $t=\lambda-\lambda_0$. Constants in $O(\cdot)$ are independent of the small parameter $\delta$ introduced below unless a dependence is indicated. First fix $\delta$, then let $j$ tend to infinity.

\subsection{A short prefix at the sharp scale}

Use a supported degree $d>\lambda_0$ and $\theta=\log(\lambda_0/k)/\log(d/k)$ as in Section~\ref{sec:sharp}. Choose arbitrarily large integers $\ell$ with $\{\ell\theta\}\le1/\ell$, using multiples of the denominator in the rational case and convergents from below otherwise. Put
\[
 \delta=\ell^{-1/4},\quad q=\lfloor\delta j\rfloor,\quad
 s=\Gamma(1-\delta/16),\qquad s'=\Gamma(1-\delta/8).
\]
For $\lambda_0>k$ use the prefix of Section~\ref{sec:sharp}, with the two near-critical intervals both of length $\ell$ and the middle interval of length $m$, such that
\[
    \{m\theta\}\le1/\ell,\qquad n=1+2\ell+m
          =(1-\delta/8)B_j/\log\lambda_0+O_\delta(1).
\]
For irrational $\theta$ the waiting time for a return to $(0,1/\ell)$ is bounded for fixed $\ell$, since the translates of this open interval by the negative orbit cover the circle and a finite subcover suffices. This prefix has $O(n\lambda_0^n)=o(j)$ vertices.

For $\lambda_0=k$ take $n=(1-\delta/8)B_j/\log k+O(1)$ integral. Use the prefix from Section~\ref{sec:sharpcritical} with $n$ final levels of degree $k$, and with the two preceding intervals of respective lengths
\[
       m_{\rm top}=\lfloor A_* n(k/d)^{r_0}\rfloor,\qquad
       r_0=\lfloor\log(A_* n/\ell)/\log(d/k)\rfloor
\]
after the first vertex of degree $d$. Here $A_*=-\Psi(w_*)$ with $w_*$ the upper minimizing point in \eqref{eq:minpoint}. Thus $\ell\le m_{\rm top}\le (d/k)\ell$ and the total vertex count is $O_\delta(n^{C}k^n)=o(j)$ for some fixed $C$. Here $\theta=0$ and there is no restriction on the choice of $\ell$.

In the coordinate $w=nt/\lambda_0$ the disk $|t|\le s/B_j$ contains $|w|\le R(1-\delta/3)$ and is contained in $|w|\le R(1-\delta/7)$ for all large $j$. At each terminal require a positive central value in a fixed compact interval in $(0,1)$ and variation in the norm at $s$ at most $\delta^{20}$. The latter test has probability tending to one. Indeed Theorems~\ref{th:sharp} and~\ref{th:sharpcritical} give \eqref{eq:jetmoment} for every fixed $s<\Gamma$ and fixed finite $p$, with constants now allowed to depend on $s,p$. Use a geometric majorant for all sufficiently large orders and treat the finitely many initial terms directly.

For equal inputs $x=x(t)$ satisfying these tests, denote the response by $y$. Define
\[
     G(w)=\begin{cases}
              1+e^w,&\lambda_0>k,\\
              1+\Psi(w)/A_*,&\lambda_0=k.
          \end{cases}
\]
In the first case put $A_\ell$ equal to the sum of the weights $c_i$ over the first near-critical interval. In the second put $A_\ell=k m_{\rm top}/d$. In both cases $A_\ell\asymp\ell$ and
\begin{equation}\label{eq:shortprofile}
           F(w):=\frac1{A_\ell y}
                  =G(w)+O(\delta^4)
\end{equation}
uniformly on $|t|\le s/B_j$ for sufficiently large $j$ depending on $\delta$. In the first case the two sums of weights have ratio $(d/k)^{\{\ell\theta\}+\{m\theta\}}=1+O(1/\ell)$, and the middle interval and terminal contribute $O(1)$ to the reciprocal. For each fixed $\ell$ the errors in replacing the powers on the two short intervals by $1,e^w$ tend to zero. In the second case $\lambda_0=k$, the normalized weight of the final interval is $n(k/d)^{r_0}/m_{\rm top}=A_*^{-1}+O(1/\ell)$. Apply the same Riemann sum as in Section~\ref{sec:sharpcritical}, where the middle levels and terminal cost $O(1)$ in the unnormalized reciprocal.

In both cases $G$ has just one simple conjugate pair of zeros on its first circle $|w|=R$. Write $w_*$ for the upper one. Then
\begin{equation}\label{eq:pairtangent}
                     w_* G'(w_*)=-i\Im w_* .
\end{equation}
For the second case these assertions follow from \eqref{eq:minpoint} and its proof. In particular $|G(w)|\ge c\delta$ on the working disk, so $|y|\le C\delta^3$.

We will also need the last bound with independent terminal inputs. Consider first $\lambda_0>k$. All intermediate sums and denominators are nonzero. Indeed in the upper half disk the arguments at height $i$ above the terminals lie in
\[
           [-i\arg\lambda-C\delta^{20},\,C\delta^{20}] .
\]
The width remains below $\pi-c\delta$ by the choice of $n$, and the claim follows by summing in this sector and applying the fractional linear update. Use reflection on the lower half. At each vertex with children of responses $X_i$,
\[
          \frac1X=1+\lambda \sum_i
                 \left|\frac{X_i}{\sum_l X_l}\right|^2\frac1{X_i}.
\]
Iterate this identity. At each depth the products of the fractions $X_i/\sum_l X_l$ along paths sum to one. The sum of the squared moduli is thus at least the reciprocal of that generation size. All terms of the reciprocal expansion, including the terminals, lie in a sector of width at most $\pi-c\delta$. Projection on its middle direction bounds $|1/X|$ from below by $c'\delta$ times the sum of their moduli. The first short interval alone contributes at least $c''\ell$ to that sum, since $|\lambda/\lambda_0|^i$ is bounded below there. This proves $|X|\le C\delta^3$ uniformly.

For $\lambda_0=k$ we may restrict the terminal central values to a fixed sufficiently short interval about $x_*>0$ of positive probability, independently of $\delta$. Compare the reciprocal responses with those for identical constant input $x_*$. A disk containing the child reciprocals and avoiding zero contains their harmonic mean. Indeed inversion sends such a closed disk to another closed disk, which is convex. The update is one plus $\lambda$ times this harmonic mean divided by the degree. Thus the error radius is multiplied at each step by at most $|\lambda|$ divided by the degree, as long as the reference disks avoid zero.

To check this last condition, write $z=1+w/n$. Throughout the final regular interval the reference reciprocal after $h$ steps is $\sum_{i<h}z^i+z^h/x_*$, of modulus at least $c(h+1)$ on the working disk. This follows by the same subsequence argument as at the end of Section~\ref{sec:sharpcritical}, now using $|\Psi(sw)|\ge c$ for $0\le s\le1$, $|w|\le R_*$. During the middle $r_0$ steps the modulus remains at least $c' m_{\rm top}$, by the geometric formula since $n(k/d)^{r_0}\asymp m_{\rm top}$. During the following $m_{\rm top}$ steps at degree $k$, after $h$ such steps the reciprocal divided by $m_{\rm top}$ is
\[
                    h/m_{\rm top}+\Psi(w)/A_*+O(\delta^4).
\]
This has modulus at least $c''\delta$. Indeed on $|w|\le R_*(1-\delta/7)$ the distance of $\Psi(w)$ to the negative real half-line is at least $c'''\delta$. Off fixed neighborhoods of the minimizing pair this follows by compactness. Near each minimizing point the local inverse of $\Psi$ has bounded derivative, so any closer approach would give a negative real value at modulus less than $R_*$. The additional root step changes the bound only by a fixed factor for small $\delta$. The reference disks therefore avoid zero since their initial radius can be made arbitrarily small and total amplification is at most $(1+R_*/n)^{n+o(n)}=O(1)$. This proves the required $C\delta^3$ upper bound for independent inputs also at the minimum.

\subsection{The cost of reproducing identical inputs}

Use the constants $R_0,\eta$ and the notation $f,E$ of Lemma~\ref{lem:separated}, now with the radii $s,s'$ just chosen and with $|h|_s\le\delta^{20}j$. Put
\[
     \kappa=\delta\log(1/\delta),\qquad \omega=\sqrt\kappa .
\]
We claim that for the short prefix followed above by any of the paths of length at most $C_1\kappa j$ used below, and also for the same paths with an ordinary terminal in place of the prefix, \eqref{eq:projectionshift} holds with $e^{C_D j}$ replaced by $e^{C_D\omega j}$. Here $D$ is an arbitrarily large fixed constant, and the constant $C_1$ will be fixed independently of $\delta$. The common terminal $x$ satisfies the tests of \eqref{eq:shortprofile}.

To see this, restrict the terminal values further to a fixed sufficiently small interval of positive probability as in Lemma~\ref{lem:diagonal}. Its radius is independent of $\delta$. For actual inputs the prefix output is $O(\delta^3)$ on $|t|\le s/B_j$. The path above it has varying side inputs within $\delta^{20}$ of their real central values. These values need not be identical. The path maps at the center all contract $[0,1]$ with derivative at most $1/\lambda_0<1$. The same contraction estimate in a thin neighborhood, with a factor still below one, bounds the variation of the final response from its central value by $C(\delta^3+s/B_j)$. Its Taylor polynomial thus belongs to $E$ for all large $j$, by Cauchy's estimate and $1-s'/s\asymp\delta$. This holds also with an ordinary terminal instead of the prefix.

For the auxiliary truncation in the proof of \eqref{eq:projectionshift} use a smaller radius $s_0/B_j$, with $s_0>0$ fixed independently of $\delta$. The height of the lower prefix is at most $C B_j$ and the upper paths contract, so the same two-disk bound applies. The variation requirement at $s$ implies the required small variation at $s_0$. The auxiliary radius in the constant terms can therefore be made a sufficiently large fixed number, by taking the fixed interval sufficiently small. The actual terminal restrictions still have probability bounded below by a positive constant independent of $\delta$ for all sufficiently large $j$ depending on $\delta$. Since the total number of vertices is $O(\kappa j)$ the cost of the prescribed degrees and terminal restrictions is at most $\exp(C\kappa j)$.

We need the increased precision also for the kernel norm in Lemma~\ref{lem:diagonal}. For a single terminal the dimension of the space of exact weight $l\ge1$ there is at most $e^{C\sqrt{l}}$. To see this, bound the generating function for monomials by
\[
   (1-z)^{-1}\prod_{i\ge1}(1-z^i)^{-1},\qquad z=e^{-1/\sqrt{l}} .
\]
The logarithm of the product equals $\sum_{r\ge1}1/(r(e^{r/\sqrt{l}}-1))\le\sqrt{l}\sum_{r\ge1}r^{-2}$. Markov's inequality and summation over $1\le l\le2j$ now allow a common $x$ for which
$\sum_b f_{l,b}(x)^2\le e^{C'\sqrt{l}}$ at every such weight, with $C'$ fixed. For $M$ terminals, Cauchy--Schwarz gives $\sum_i\sqrt{l_i}\le\sqrt{2jM}$ in the product kernel. Thus
\[
       \|K_M\|_2^2\le\binom{2j+M}{2j}
                      \exp(C'\sqrt{2jM})\le e^{C\omega j}
\]
since $M=O(\kappa j)$ and $\kappa\log(1/\kappa)=O(\sqrt\kappa)$. The remaining details on polynomial identities and the auxiliary truncation are unchanged. In particular the auxiliary radius can be fixed independently of $\delta$, since the kernel estimate is independent of the chosen interval. We have proved
\begin{equation}\label{eq:sharptransfer}
 |f(Z)-u_*|\le e^{C_D\omega j}\|f(U)-u_*\|_{L^2(\cdot\mid E)}
                           +e^{-Dj}B_j^j .
\end{equation}

\subsection{Two numerators at a common pair of saddle points}

Use the notation of \eqref{eq:spineseparation} with $y_0=0$. Take $q$ distinct words $P$ of $\lceil\log_2 q\rceil$ blocks as there. Thus $E_P=(y-x)D_P/(1+y/v_P)$ with $v_P$ bounded and bounded away from zero. For $b=1,2$ partial fractions give the exact identities
\[
 G_b=\frac{(y-x)y^{q-b}}{\prod_P(1+y/v_P)}
       =\sum_P a_{P,b}(t,x)E_P,\qquad
 a_{P,b}=\frac{(-v_P)^{q-b}}
                {D_P\prod_{P'\ne P}(1-v_P/v_{P'})}.
\]
Indeed after cancelling $y-x$ and clearing the denominators the two polynomials of degree below $q$ agree at the $q$ points $-v_P$. By \eqref{eq:spineseparation} the functions $a_{P,b}$ are holomorphic and bounded by $C^q$ on a fixed neighborhood in the local coordinates $\tau_1,\tau_2$. Expand there at their central values at $(0,x(0))$ and truncate at total degree $q$. The sums of absolute coefficients in uncentered powers are bounded by $C^q$, by Cauchy's estimate and the binomial theorem. On $|t|\le s/B_j$ after substitution of $x=x(t)$ the error is at most $(C\delta^{20})^q$ because $|x-x(0)|\le\delta^{20}$ and $|t|=o(1)$.

For each monomial $\tau_1^l\tau_2^{m'}$ use the word
\[
 Q=M_1^{L_0+l}\circ M_2^{L_0+m'}\circ P,\qquad
 L_0=\lceil B q\log(1/\delta)\rceil ,
\]
where $B$ is a large fixed constant. The word lengths are at most $C_1\kappa j$ for a fixed $C_1$. Put $T=\tau_1\tau_2$, $T_0=T(0,x(0))$ and $\Phi(u)=u/(1+ru)$.
 As in the proof of Lemma~\ref{lem:separated}, for a fixed $\beta<1$ we have
\[
 \frac{\Phi(Q(y))-\Phi(Q(x))}{T^{L_0}}
    =\frac{\tau_1^l\tau_2^{m'}}{(1+r p_1)^2}
                          \bigl(K E_P+O(\beta^{L_0})\bigr).
\]
All estimates are on $|t|\le s/B_j$, where $K$ is bounded and bounded away from zero. The parameters of these words lie in the required fixed polydisk since $|y|\le C\delta^3$. Multiply by the polynomial weights just obtained and by $T_0^{-L_0}e^h$. For each $b$, a real linear combination of $e^h(\Phi(Q(y))-\Phi(Q(x)))$ with sum of absolute weights at most $e^{C\kappa j}$ gives
\begin{equation}\label{eq:weightedsharp}
 W(w)\bigl(G_b+O(\delta^{10q})\bigr),\qquad
 W(w)=\frac{K e^h}{(1+r p_1)^2}\left(\frac{T}{T_0}\right)^{L_0}.
\end{equation}
Indeed $C^q\beta^{L_0}\le\delta^{10q}$ after fixing $B$ large and then $\delta$ small. All polynomials such as $r,h$ are evaluated as functions, without truncating the resulting expressions until the coefficient is taken.

We next estimate the two coefficients on the right. Write $\mu=q/j$ and set
\[
  \mathcal B_b(w)=\frac{K(y-x)y^{-b}}{(1+r p_1)^2},\qquad
  W G_b=A_\ell^{-q}\mathcal B_b(w)
              \exp\bigl(-q\log(G(w))+jR_j(w)\bigr),
\]
where on $|w|\le R(1-\delta/3)$
\[
 R_j=\frac{h}{j}+\frac{L_0}{j}\log\frac{T}{T_0}
      -\frac1j\sum_P\log\frac{F(w)+1/(A_\ell v_P)}{G(w)}.
\]
All logarithms here have real values at zero. By \eqref{eq:shortprofile} every ratio inside the sum is $1+O(\delta^3)$. Since $\log(T/T_0)=O(\delta^{20})$, we have $|R_j|\le C\delta^4$. The functions $\mathcal B_b$ and their reciprocals are bounded by constants depending only on $\delta$ and the fixed model parameters.

Use the phase
\[
          S(w)=-\log w-\mu\log(G(w))+R_j(w)
\]
with local logarithms on the integration circle. Near the upper zero write $G(w)=(w-w_*)F_*(w)$ with $F_*(w_*)\ne0$. On a disk of fixed small radius times $\delta$ about $w_* /(1+\mu)$, Cauchy's estimates give $R_j^{(l)}=O(\delta^{4-l})$ for $1\le l\le3$. Thus
\[
      w S'(w)=-1-\mu w/(w-w_*)+O(\delta).
\]
By Rouch\'e's theorem on a circle of sufficiently large fixed radius times $\delta^2$ about $w_* /(1+\mu)$ there is a saddle
\[
              w_+=w_* /(1+\mu)+O(\delta^2).
\]
The conjugate point $w_-$ is a second saddle. Take the integration circle of radius $r_*=|w_+|=R(1-\delta+O(\delta^2))$.

With $\vartheta=\arg w$ on this circle, direct differentiation gives
\[
        S_{\vartheta\vartheta}(w_+)=-1/\mu+O(1),
   \qquad S_{\vartheta\vartheta\vartheta}=O(\delta^{-2})
\]
for the second derivative at the saddle and the third in an angular neighborhood of radius $c\delta$. Thus for small fixed $c>0$ the real part decreases from its value at the saddle by at least $c'|\vartheta-\arg w_+|^2/\delta$ in that neighborhood. The same holds at $w_-$. Outside these neighborhoods
\[
             |G(w)|\ge(1+c'')|G(w_+)|
\]
for some $c''>0$. Indeed $\arg w_+=\arg w_*+O(\delta^2)$ and
\[
 |w-w_*|^2=(R-r_*)^2+2R r_*(1-\cos(\vartheta-\arg w_*)).
\]
The asserted gap follows first on a sufficiently small fixed arc about the direction of $w_*$, by taking the variation of $|F_*|$ small relative to the gap in distance, and then on its conjugate. Off both fixed arcs the ratio tends to infinity. This proves a gap of order at least $\delta$ for the real part of the phase outside the two $c\delta$ neighborhoods, since $R_j=O(\delta^4)$.

Cauchy's integral now gives, for each fixed sufficiently small $\delta$,
\begin{align*}
 [w^j]WG_b
    &=\frac{2A_\ell^{-q}}{\sqrt{2\pi j}}\,
      \Re\left(\frac{\mathcal B_b(w_+)e^{jS(w_+)}}
                   {\sqrt{-S_{\vartheta\vartheta}(w_+)}}\right)\\
    &\quad+o_\delta\left(A_\ell^{-q}
                         e^{j\Re S(w_+)}/\sqrt j\right).
\end{align*}
Here the square root has positive real part. Indeed on arcs of radius $j^{-2/5}$ the third-order remainder multiplied by $j$ is $O_\delta(j^{-1/5})$ and each amplitude varies by $O_\delta(j^{-2/5})$ by Cauchy's estimate. Integrating the Gaussian and using the preceding decrease off those arcs proves the formula uniformly in the data. By \eqref{eq:pairtangent}, at the upper saddle
\[
     \frac{\mathcal B_2(w_+)}{\mathcal B_1(w_+)}
          =A_\ell F(w_+)=A_\ell\bigl(i\mu\Im w_*+O(\delta^2)\bigr).
\]
Consequently at least one of the two real parts has absolute value at least $c_\delta e^{j\Re S(w_+)}$ for a constant $c_\delta>0$. Since $A_\ell\asymp\delta^{-4}$ and $|G(w_+)|\asymp\delta$, the corresponding coefficient is bounded below in modulus by
\[
         \frac{c'_\delta}{\sqrt j}\,r_*^{-j}
                 (c\delta^3)^q e^{-C\delta^4 j}.
\]
The error in \eqref{eq:weightedsharp} contributes at most
$C r_*^{-j}\delta^{10q}\exp(C\delta^{20}j)$, by Cauchy's estimate on that same circle. It is negligible. Multiplication by $(n/\lambda_0)^j$ converts from $w$ to $t$. The resulting lower bound for at least one weighted sum of coefficient differences is
\[
               e^{-C\kappa j}(B_j/\Gamma)^j .
\]

Apply \eqref{eq:sharptransfer} to each term after subtracting a common scalar $u_*$, which cancels from every difference. Choose $D>|\log\Gamma|+5$, then take $\delta$ sufficiently small. The weights cost at most $e^{C\kappa j}$, so
\[
          \|f(U)-u_*\|_{L^2(\cdot\mid E)}
                      \ge e^{-C\omega j}(B_j/\Gamma)^j .
\]
Take the conditional mean as $u_*$. The uniform upper bound on $E$ is $|f(U)|\le C e^{\delta^{20}j}(B_j/s')^j$. By the second moment of the difference of two independent samples under this conditioning, we have proved
\begin{equation}\label{eq:sharpspread}
 \Prob\left(|f(U)-f(U')|\ge e^{-C\omega j}(B_j/\Gamma)^j\right)
                   \ge e^{-C\omega j}.
\end{equation}

\subsection{Applying the concentration bound at small depth}

Repeat the argument of Theorem~\ref{th:everytree} with
\[
        A=\delta^{1/4},\qquad L=\lceil Aj\rceil,\qquad T=J L .
\]
Here $\omega=o(A)$ as $\delta\to0$. The constants $J,\rho,d_0,l_0,a,R_0,\eta,c_4,C_2$ for the counting and contraction estimates can all be kept independent of $\delta$. For the variation tolerance in \eqref{eq:localside} use a separate sufficiently small number depending on $\delta$, chosen so \eqref{eq:ancestorcontrol} holds with $\varepsilon=\delta^{20}$. The strict tests have the same probability margin in \eqref{eq:branchboost} since \eqref{eq:jetmoment} holds at every fixed $s<\Gamma$. For the dyadic weak tests, choose $s_+\in(s,\Gamma)$. For large $m$ one has $s/B_{2^m}\le s_+/B_{2^{m+1}}$, so the required bound follows from \eqref{eq:jetmoment} at $s_+$.

In \eqref{eq:influence} we have $\Delta_j\le\exp(-2Aj+o(j))$, and $\log(s/s')=O(\delta)$. The larger norm therefore still gives a bound of $e^{-L}$. The change of a passing pair's effect at site $i$ upon arbitrary choices at the other sites is at most
\[
   g_{i,0}(B_j/\Gamma)^j
        \exp\big((-2A+O(\delta))j+o(j)\big),
\]
which is less than half the effect given by \eqref{eq:sharpspread} multiplied by $g_{i,0}$. Among $e^{c_4 L}$ sites, at least $e^{c_4 L/3}$ pairs pass except with summably small probability, since $C\omega<c_4 A/2$ for small $\delta$. The same antichain estimate, using $g_{i,0}\ge e^{-C_2(1+J)L-o(j)}$, now gives almost surely
\[
             |X_j|\ge e^{-C A j}(B_j/\Gamma)^j
                   \qquad\text{for all sufficiently large }j .
\]
Letting $\delta$ tend to zero along the chosen sequence proves the sample limit. For each finite moment norm the lower bound follows by restricting to the displayed events, whose probabilities tend to one. The upper estimates are those of Theorems~\ref{th:sharp} and~\ref{th:sharpcritical}.
\end{proof}

\section{Sharp moment growth at bias one}\label{sec:onesharp}

The distinction between a typical tree and a moment norm is significant at one. In this section $k=\lambda_0=1$, $p=\Prob(Z=1)\in(0,1)$, $\alpha=\log(1/p)$ and $X_j=[t^j]X_T(1+t)$. We admit arbitrary finite offspring without any moment assumption.
\begin{theorem}\label{th:onesharp}
For each $1/2<r<\infty$,
\[
        \lim_{j\to\infty}\frac{(\E|X_j|^r)^{1/(rj)}}{j}
                 =\frac{r}{2\pi e\alpha}.
\]
Moreover almost surely
\[
          \limsup_{j\to\infty}\frac{|X_j|^{1/j}}{j}
                  \le\frac{1}{4\pi e\alpha}.
\]
\end{theorem}

The exponent $1/2$ comes from a path derivative. In the reciprocal coordinate, the derivative along an edge at one is the square of the child's share of the total conductance. For a moment below one, taking absolute powers of all mixed differences separately can nevertheless cost unbounded powers of the number of children. At a vertex with many unperturbed children we will use only the largest incoming length. We keep a fractional moment at one child attaining this maximum and use first moments at all others.

\subsection{A compactification of the test domains}

Use the splitting $L=MB+I$ and the finite approximations in Section~\ref{sec:block}. Condition throughout the estimates on the entire tree of branching vertices, including the remainders $I$. The block variables $B$ remain independent. At a branching vertex use the state $S$ as before. At the ordinary root the escape is $T_{MB+I+1}(S)$. All tests in this section are bounded holomorphic functions with the supremum norm.

Fix a total bound $n\ge1$ and use the disk $|z|\le2\pi/(M(n+C_1))$, shrunk if necessary by a fixed radius depending only on $M,r$, with $\lambda=e^z$. As in Lemma~\ref{lem:branch}, attach to a monomial of effective degree $h\le n$ the length $L_h$ of \eqref{eq:budget}, with its exception for an inner length $q>.6n$ when present. We take $n$ sufficiently large, using a fixed larger bound for smaller degrees. The effective degrees and the list of retained lengths will be specified below.

Replace each test half-plane $\cD(L_h)$ by
\[
           \Omega_h=\cD(L_h)\ \cup\ \{u:|u|>K\}\ \cup\{\infty\}
\]
on the Riemann sphere, for a sufficiently large absolute constant $K$. For these enlarged input domains the conclusion \eqref{eq:Bmap} still holds with its original output half-plane. The uniform modulus bound and the second inequality of \eqref{eq:hpsafe} hold for every admissible shifted input $T_j(u)$, $j\ge1$. Indeed, in Lemma~\ref{lem:series}, for $u=\infty$ the value of $Q(T_j(u))$ is $A$ with real part at least $\cot t$, $t=j|z|/2$. For $|u|>K$ the change from $A$ is bounded by
\[
                 C |z|/(K\sin^2 t).
\]
This follows from the identity there since $|A|\le C/\sin t$, $|Q(u)|\ge c K/|z|$ and $|z|/\sin t\le C$ when $j\ge1,\ Mb-j\ge1$. The gap to $\cot(t+\pi L_h/b)$ is at least $c |z|/\sin^2 t$, by integrating $\csc^2$ over the first $|z|/4$ of that interval. This also gives the absolute bound, using $|z|/\sin t\le C$. At zero the same estimates follow directly from $T_j(u)=1/(j+1/u)$. In particular the added neighborhood does not depend on the degree.

\subsection{A deterministic path estimate}

Let $1/2<r\le1$. In a fixed tree of remainders use the degree-zero states of Section~\ref{sec:norm}. For each descending path $\pi$ of $l$ branching steps define $G_\pi$ as in Lemma~\ref{lem:linear}, transporting one variable from the last branching vertex up to the first, with all side inputs at degree zero. For a test $f$ of norm one on a fixed $\Omega_h$ the induced operator on the same domain is
\[
              f\longmapsto f(G_\pi(u))-f(G_\pi(1)).
\]
Here the label, including any distinguished length, stays unchanged along the path. Denote by $a_\pi$ the supremum of the operator norm over the allowed bias disk. We claim
\begin{equation}\label{eq:onepath}
                  \sum_{l\ge0}\sup\sum_{|\pi|=l}a_\pi^r\le P_M ,
\end{equation}
where the supremum is over all trees of remainders, admissible domains and starting vertices. The constants of polynomial growth $P_M$ may depend on $r$.

As in Lemma~\ref{lem:linear}, first treat $1\le l\le l_0(M,r)$. Let $y$ be the real degree-zero state at the last vertex, possibly arbitrarily large. For the lower matrix row $c,d$ at zero we have $1/(3M)\le d/c\le1$. The same denominator estimate as in \eqref{eq:pathdiff} holds on the added neighborhood of infinity, directly by the triangle inequality. Thus
\[
    |G_\pi(u)-G_\pi(1)|\le C M^3\,y^2 G_{\pi,0}'(y),
\]
where $G_{\pi,0}$ denotes the map at zero. In fact after division by the rightmost derivative times $y^2$ the ratio is bounded by
\[
     C\frac{|u-1|(1+d/(cy))^2}{(|u|+d/c)(1+d/c)}
                         \le C' M^3 ,
\]
since $y\ge1/M$. Use the limit at infinity.
 The segment between these two outputs lies at distance at least $c'D/M$ from the boundary of the original half-plane, and each point has modulus at least $c'D/M$, by the sibling estimate at the last update. Here $D$ is the starting degree. Cauchy's estimate first in the half-plane and, when the modulus exceeds $2K$, in the coordinate $1/u$ gives $|f'|\le P_M/D^2$ on this segment. Since $G_{\pi,0}(y)\le D$ we obtain
\[
     a_\pi\le P_M\frac{y^2 G_{\pi,0}'(y)}{G_{\pi,0}(y)^2}
                 =P_M H_\pi^2 ,
\]
where $H_\pi$ is the product along the path of the real child shares $T_{I_i+1}(S_i)/S_{\rm parent}$. The identity follows by differentiating in reciprocal coordinates at zero. All path derivatives use the same real tree. The shares sum to one at each vertex and each is at most $(1+1/(2M))^{-1}$ by the presence of a sibling. Consequently
\[
             \sum_{|\pi|=l} a_\pi^r
                    \le P_M (1+1/(2M))^{-(2r-1)l}.
\]
The polynomial factor is independent of $l_0$, since the bias disk may be reduced for any prescribed finite $l_0$. Choose $l_0=O_r(M\log(2M))$ sufficiently large that the last bound is less than $1/2$ there. Submultiplicativity, with the subtracted constants cancelling, now gives \eqref{eq:onepath} by grouping consecutive segments of length $l_0$.

\subsection{Random mixed differences}

At a labeled edge use, in place of the length sum in \eqref{eq:tel}, the exact random expansion
\[
  (T_{I+1})_*+
  \sum_{b'=1}^H {\bf1}_{\{B\ge b'\}}
       \bigl((T_{Mb'+I+1})_*-(T_{M(b'-1)+I+1})_*\bigr)
\]
for the pushforward at this edge. Use it also at the ordinary root.
 Expanding by multilinearity gives finitely many terms, each with a list of distinct marked edges bearing positive lengths $b'$. Its scalar indicator is their product of indicators. The other factor is a signed evaluation functional, annihilating constants for any nonempty list. For such a term let its cost be its indicator times the supremum over the allowed disk of the dual norm on the assigned domain. A degree-zero evaluation costs one. Equivalently one can use the explicit deterministic operator bounds below in place of the suprema. This avoids any measurability issue, since the conditioned trees and the indicator outcomes take countably many values.

First consider the additive rule, retaining every length. Each incoming slot at a branching vertex carries its subtree list with the current edge mark appended if present. A slot with a nonempty list is active. The output list is the union of the incoming lists, with degree their total weight. For $1/2<r<1$ we also use a modified rule. Fix a sufficiently large absolute constant $C_*$ and let $a$ denote the number of active slots. At a vertex with $D>C_* a$ and $a\ge2$, retain only a slot of greatest incoming degree, breaking ties in increasing index order. All other vertices use the additive rule on the retained lists. Only the list used to assign the domain and degree is shortened. All differences, their indicators and the information on which slots are active are unchanged. At the ordinary root append the last mark in the usual way.

For either rule, every term of degree at most $n$ has a valid functional on its domain. For the ordinary additive operations this follows from Lemma~\ref{lem:branch} with the compactification above, since a retained list has at most one distinguished length. At a vertex using the maximum, at least $D-a$ original slots carry degree-zero inputs. Their contributions have real part after multiplication by $\sigma$ at least $1/(3M)$ each. All other inputs after the shifts have the lower bound \eqref{eq:hpsafe} individually, by the one-slot estimate applied with the appropriate retained length list. Hence the output belongs even to $\cD(C_0)$. At the ordinary root the test $T_{Mb'+I+1}$ is uniformly bounded whenever the degree including $b'$ is at most $n$, by Lemma~\ref{lem:series}.

For the following two bounds take $a\ge1$. If $D\le C_*a$, a test of norm one after the indicated shifts and summation costs at most $2^a$ times the product of the active incoming functional norms. If $D>C_*a$, the cost for a given choice of slots is at most
\begin{equation}\label{eq:onehigh}
     \frac{a!\,P_M^{a}}{D^{a+1}}
\end{equation}
times that product. Indeed repeat the mixed subtraction of Lemma~\ref{lem:tensor} from zero to each of the $a$ active inputs. On all intervening segments the argument of the test has modulus at least $cD/M$ and lies at distance at least $cD/M$ from the half-plane boundary. For $D\le C K M$ use the ordinary Cauchy estimate, absorbing one factor $D$ into $P_M$. For larger $D$, subtract $f(\infty)$ before applying Cauchy's estimate in a disk of radius $c'D/M$. On this disk $|f-f(\infty)|\le C K M/D$ by the Schwarz lemma in the inverse variable. This gives the extra inverse degree in \eqref{eq:onehigh}. The mixed differences are bounded holomorphic functions on the product of the compactified input domains. The tensor estimate and the at most $2^a$ signs give the claimed bound.

\paragraph{Additive rule and absolute sums.}
With all indicators replaced by one, the sum of the costs over terms of additive degree $h$ is at most $P_M^{h+1}$ uniformly in the conditioned tree and height. Indeed use \eqref{eq:onepath} at $r=1$ for the unshifted path before the first mark or splitting. At an event with $a$ active slots the choice of positions costs at most $2^{C_*a}$ if $D\le C_*a$, and otherwise \eqref{eq:onehigh} pays for $\binom Da$ positions. Thus exactly the scalar majorant \eqref{eq:majorant} applies. The possible single extra edge at the ordinary root contributes just one additional geometric sum in the degree variable. This proves the assertion.

\paragraph{Modified rule and fractional moments.}
Write $A=M\alpha$ and take $1/2<r<1$. For an assigned degree $h$ denote the sum of the costs, with indicators, by $J_h$. We claim uniformly in the tree and height
\begin{equation}\label{eq:fracJ}
             \E J_h^r\le e^{-Ah} P_M^{h+1}
                     \qquad (0\le h\le n).
\end{equation}
These expectations refer to $B$ alone. We first note that the expected total cost of all positive assigned degrees through $n$ is at most $P_M e^{-A}$ for large $M$. Indeed count by the sum $l$ of \emph{all} marks, including the discarded ones. The preceding absolute-sum proof gives $P_M^{l+1}$ even for $l>n$ when restricted to terms of assigned degree at most $n$. Every subtree has assigned degree at most that of its parent, the domain estimates are available throughout, and the path bound is uniform in the labels. More explicitly, in \eqref{eq:onepath} we may take the supremum over domains separately at each path before summing, by the same proof with $H_\pi^2$. A term of total weight $l$ has expected indicator $e^{-Al}$. Sum the resulting geometric majorant. The same estimate holds for an incoming active slot with the current edge mark already included, counting its indicator but leaving the shift signs to the vertex.

To prove \eqref{eq:fracJ}, use the subadditivity of the $r$th power of nonnegative sums. An unshifted path costs at most $P_M$ by \eqref{eq:onepath}. Each incident positive mark $b'$ costs $e^{-Ab'}$ in the moment by independence. At $D\le C_*a$ sum the $r$th powers over the positions and the distributions of degrees. This gives the same product majorant as above for the rescaled moments $e^{Ah}\E J_h^r$. At $a=1$ with $D>C_*$, summing \eqref{eq:onehigh} to power $r$ over the positions costs at most $P_M D^{1-2r}\le P_M$.

At $a\ge2$, $D>C_*a$, fix the position of one slot attaining the maximal degree $h$ and bound all others by their total active costs through $n$. Group the terms over their choices and apply Jensen's inequality to the latter group only. These costs are independent of the maximal slot once its position is fixed and the restrictions on the others have been dropped. The factor multiplying its $r$th moment, after summation over the position, is bounded by
\[
    D\left(\frac{a!P_M^a}{D^{a+1}}
                 \binom{D-1}{a-1}(P_Me^{-A})^{a-1}\right)^r
          \le D^{1-2r} a^r P_M^{2a}e^{-Ar(a-1)} .
\]
Thus the sum over $a\ge2$, including the possible preceding unshifted path cost, is at most $P_M e^{-Ar}$ for large $M$. If the maximal slot is unshifted this term can involve degree $h$ itself, but its multiplier is then less than $1/2$. For precision, first take suprema over heights bounded by an arbitrary finite cutoff. They are finite, by the absolute-sum bounds with indicators averaged and Jensen's inequality. Absorb the unshifted contribution at the same weight into the left side, and handle a shifted maximal slot as a single shifted input. The resulting scalar inequality for the positive rescaled moments is majorized by \eqref{eq:majorant} after increasing its polynomial base. Its coefficients are exponentially bounded with that base. Appending the ordinary root edge proves \eqref{eq:fracJ} there as well.

\subsection{Passage to the sharp constants}

Let $X_{j,H}$ denote the coefficient of the finite approximation at its ordinary root. Group the terms by assigned degree $h$, applying the estimates with bound $n=h$ or a fixed larger bound for small $h$. This grouping itself is independent of $n$ since the degree and the retained list are determined before assigning the domains. There is $C_M$ independent of $h,H$ such that the estimates apply on the $t$ disk of radius $2\pi/(M(h+C_M))$, by $z=\log(1+t)$.

For $1/2<r<1$ subadditivity, Cauchy's estimate and \eqref{eq:fracJ} give
\[
    \E |X_{j,H}|^r
       \le \sum_{h\ge0} P_M^{h+1}e^{-Ah}
                      \left(\frac{M(h+C_M)}{2\pi}\right)^{rj}.
\]
For $r\ge1$ use the additive rule. Each indicator of weight $h$ has $L^r$ norm $e^{-Ah/r}$. By the absolute-sum bound and Minkowski's inequality,
\[
    \|X_{j,H}\|_r
       \le\sum_{h\ge0}P_M^{h+1}e^{-Ah/r}
                     \left(\frac{M(h+C_M)}{2\pi}\right)^j .
\]
For fixed $j$ the approximating coefficients converge in probability to $X_j$. Indeed the exponential error on a real interval in the proof of Lemma~\ref{lem:approx} applies to the escape itself in $L^1$. The finite escape functions are uniformly bounded on the same small complex disks of radius $c_M/(H+1)^2$ used there. Comparing order-$j$ forward differences with step $e^{-cH/(2j)}$ as there gives convergence in probability to the actual derivative, which exists almost surely. Thus the bounds pass to $X_j$ by Fatou's lemma.

For fixed $c>0,C>0$ the sum of $e^{-ch}(h+C)^l$ over $h\ge0$ is at most $e^{c(C+1)}\Gamma(l+1)c^{-l-1}$ by comparison with the integral over the successive unit intervals. Stirling's formula gives the desired upper limit in each case by using $A=M\alpha$, $\log P_M=O(\log M)$ and letting $M$ increase after $j$. Markov's inequality and Borel--Cantelli give the stated almost sure upper bound by taking $r$ down to $1/2$ along a sequence.

\paragraph{The lower bound in moment norms.}
Fix $\gamma>1/(2\alpha)$ with $1/\gamma\notin\frac12\mathbb Z$. Require $N=\lfloor\gamma j\rfloor$ successive unary vertices, an event of probability $p^N$, and write $V$ for the independent terminal polynomial through order $j$. Choose
\[
       2\pi<R<\min(4\pi,4\pi e\alpha\gamma).
\]
With probability bounded below independently of $j$, $V(0)\ge c>0$ and $V(t)=V(0)+O(1/j)$ uniformly for $|t|\le R/N$. In fact the almost sure upper bound just proved gives this estimate with a finite random constant by geometric domination, using a slightly larger radius and separating finitely many terms. Restrict that constant to a sufficiently large fixed bound and take $c$ small.

On the prescribed prefix the root response through order $j$ is given by
\[
          \frac{t}{D(t)},\qquad
           D(t)=(1+t)^N(1+t/V(t))-1.
\]
In the variable $w=Nt$ the denominator has expansion
\[
      D(w/N)=e^w-1+\frac{e^w}{N}
                   (w/V(0)-w^2/2)+O(N^{-2}).
\]
The central zero is removable in the ratio. By Rouch\'e's theorem the only other zeros inside $|w|=R$ are a conjugate simple pair. At the upper one we have
\[
     t_+=\frac{2\pi i}{N}
           \left(1+\frac{i\pi-1/V(0)}{N}+O(N^{-2})\right),
       \qquad D'(t_+)=N(1+O(N^{-1})).
\]
Hence
\[
          X_j=-2\Re\frac{t_+^{-j}}{D'(t_+)}
                        +O\left(N^{-1}(N/R)^j\right).
\]
The phase up to sign is $j\pi/2+\pi/\gamma+o(1)$, whose cosine is bounded away from zero in absolute value by the condition on $\gamma$.
 Thus the lower limit after taking the $1/(rj)$ power of the moment and dividing by $j$ is at least
\[
                         \frac{\gamma}{2\pi}e^{-\alpha\gamma/r}.
\]
Approximating $\gamma=r/\alpha$ by these choices proves Theorem~\ref{th:onesharp}.

\section{The sharp limit on a typical tree at bias one}\label{sec:onesample}

\begin{theorem}\label{th:onesample}
If $k=\lambda_0=1$ and $p=\Prob(Z=1)\in(0,1)$, then almost surely
\[
                \lim_{j\to\infty}\frac{|X_j|^{1/j}}{j}
                          =\frac1{4\pi e\alpha}.
\]
For $0<r\le1/2$ the limit with $(\E|X_j|^r)^{1/(rj)}$ in place of $|X_j|^{1/j}$ has the same value.
\end{theorem}

We give the lower bound by modifying the proof of Theorem~\ref{th:everytree}. A unary stretch of length about $j/(2\alpha)$ occurs with probability $\exp(-j/2+o(j))$. We seek slightly more than $\exp(j/2)$ independent trials, at a cost in the root derivative of about $\exp(-j)$. The appropriate paths are chosen by the square root of the derivative. A second consideration is that a single pole pair may give a very small real coefficient after transport to the root. A branch and several much shorter stretches will remove this cancellation.

Write $\gamma=1/(2\alpha)$, $R=2\pi/\gamma$, and use the jet norms of Section~\ref{sec:everytree}, with $B_j=j$. Fix $s=R(1+\delta)$, $s'=R(1-\delta)$ with $\delta>0$ as small as needed and $\delta<1/20$. For an ordinary input $U$ the random variables $j|U-U(0)|_s$ are tight, uniformly even up to $s=1.05R$. Indeed by Theorem~\ref{th:onesharp}, with $r_0=.55$ and $s_0=2.2R<2\pi e\alpha/r_0$,
\begin{equation}\label{eq:smallone}
          \E |U-U(0)|_{s_0}^{r_0}=O(j^{-r_0})
\end{equation}
by subadditivity and geometric domination as in \eqref{eq:jetmoment}.

\subsection{A pair of rare prefixes}

For any fixed $C_0>0$ consider root parameters $r,h$ in the jet algebra with
\[
 0\le r(0)\le C_0,\quad |r-r(0)|_s=o(1),\qquad
 h(0)=0,\qquad |h|_s\le C_0 .
\]
The little-oh bound may be any fixed sequence tending to zero. Use the conditional input event $E=\{|U-U(0)|_{s'}\le\eta\}$ with $\eta>0$ any fixed sufficiently small number. We claim that two independent conditional draws give, uniformly in these parameters,
\begin{equation}\label{eq:rarepair}
  \Prob\left(
    \left|[t^j]e^h\left(\frac{U}{1+rU}-\frac{U'}{1+rU'}\right)\right|
         \ge (j/R)^j e^{-o(j)}
                \right)\ge \exp(-j/2-o(j)).
\end{equation}

Choose any supported $d\ge2$ and let $N=\lfloor\gamma j\rfloor$. At a vertex of degree $d$ prescribe $N$ unary vertices along the first child direction and $m$ along each of the others. Put $m$ more unary vertices above this branch. Use two choices $m=0$ and $m=\lfloor c\sqrt j\rfloor$ with $c>0$ specified below. The $d$ terminal polynomials $V_i$ are required to have central values at least $a_0>0$ and $|V_i-V_i(0)|_s\le K_0/j$. By \eqref{eq:smallone} this has probability bounded below for suitable fixed $a_0,K_0$. Use the same terminal data to compare the two choices.

Write $G_l=\sum_{i<l}\lambda^i$ starting at $i=0$, $\lambda=1+t$, and set
\[
 Y=G_N+\lambda^N/V_1,\qquad
 B=\sum_{i=2}^d (G_m+\lambda^m/V_i)^{-1},\quad
 A=(G_{m+1}+r)/\lambda^{m+1},\quad P=\frac{A}{1+AB}.
\]
The transformed response is
\[
        \frac{U}{1+rU}
          =\lambda^{-m-1}\left(\frac{B}{1+AB}
                  +\frac{1}{(1+AB)^2}\frac{t}{D(t)}\right),
       \qquad D(t)=\lambda^N(1+t/V_1)-1+tP.
\]
For $\lvert t\rvert\le s/j$ all factors other than $t/D(t)$ are holomorphic and bounded. Indeed for $m\to\infty$, $A=m+O(1)$ and
$B=(d-1)/m+O(1/m^2)$ there. For $m=0$ they vary by $o(1)$ from bounded nonnegative central values. The same formulas with $r=0$ show that the actual inputs belong to $E$ for large $j$. On the disk of radius $R(1-\delta/2)/j$, $t/D(t)=O(1/j)$ by comparison of $D(w/N)/w$ with $\Psi(w)=(e^w-1)/w$. The remaining expression for $U$ varies by $o(1)$ from its central value on that disk. Use Cauchy's estimate at $s'/j$.

On the circle $|t|=s/j$ the denominator is bounded away from zero. Apart from the removable zero at zero, its only zeros inside are a simple conjugate pair, by comparison with $e^w-1$ for $w=Nt$. Near the upper zero $t_m$ the equation is
\[
  N\log(1+t)+\log(1+t/V_1)-\log(1-tP)=2\pi i.
\]
We record the expansion to the order which affects the phase. For the growing choice of $m$,
\[
 \begin{split}
 A&=A(0)-m^2t/2+o(1),\\
 G_m+\lambda^m/V_i&=m+1/V_i(0)+m^2t/2+o(1),\\
 P&=P(0)+\frac{d-2}{2d^2}m^2t+o(1),
                         \qquad P(0)=m/d+O(1).
 \end{split}
\]
Indeed the next geometric terms are $O(m^3/j^2)=o(1)$, and $P$ is the reciprocal of the sum of the $d$ reciprocals of these quantities. Each first partial derivative of this last operation at the central values equals $d^{-2}+O(1/m)$ and the second derivatives are $O(1/m)$. For $m=0$ we simply have $P=P(0)+o(1)$. In both cases setting $N_m=N+1/V_1(0)+P(0)$ gives
\[
 N_m t_m+\left(-N/2+\frac{d-1}{2d^2}m^2\right)t_m^2
                     =2\pi i+o(1/j).
\]
In particular
\[
 \arg t_m=\pi/2+\frac{\pi}{N}
          -\frac{\pi(d-1)m^2}{d^2 N^2}+o(1/j),\qquad
                 |t_m|=(2\pi/N)(1+O(j^{-1/2})).
\]
The complex contribution at this pole to the coefficient is
\[
   -\frac{e^{h(t_m)}(1+t_m)^{-m-1}t_m^{-j}}
                   {(1+A(t_m)B(t_m))^2 D'(t_m)} .
\]
We have $D'(t_m)=N(1+o(1))$ by uniform convergence after rescaling. The factors other than $e^h$ and $t_m^{-j}$ have argument $o(1)$ modulo $\pi$. By Cauchy's estimate, the values of $h$ at the two choices of upper pole differ by $O_\delta(j^{-1/2})$, since the poles differ by $O(j^{-3/2})$. Choose $c$ with
$\pi(d-1)c^2/(d^2\gamma^2)=\pi/2$. Thus for one of the choices, twice the real part has modulus at least a fixed positive fraction of the complex modulus. This gives the lower bound in \eqref{eq:rarepair}, since the contour remainder is $O_\delta((j/s)^j)$ and the modulus of the main term is at least $(j/R)^j e^{-O(\sqrt j+\log j)}$.

The two prefix costs are $\Prob(Z=d)p^{N+dm}=\exp(-j/2-o(j))$. Summing the two probabilities with the common terminal coupling gives this rate for the large coefficient event. If the prefixes overlap one can use half their sum. Independently, an ordinary input satisfies $|U'-U'(0)|_s=O(1/j)$ with probability bounded below by \eqref{eq:smallone}, and its transformed coefficient is $O((j/s)^j)$. This event also implies $E$ for large $j$. The difference therefore gives \eqref{eq:rarepair} under the required conditioning.

\subsection{A path family selected by derivative size}

Fix a small $\epsilon>0$. Work in the tree of successive branching vertices. A block starts at one such vertex and ends at all descendants exactly $b$ branching steps below it, including the unary stretches and stopping just before reading the degrees at those descendants. The integer $b$ will be fixed large. Put wired escape one at all endpoints. For each endpoint $i$ let $w_i$ be the product along its path of
\[
                      (1+\textstyle\sum X_{\rm child})^{-1}
\]
at each ordinary vertex before that endpoint, computed with the wired values at bias one. This is the square root of the derivative in the endpoint. Summing against the endpoint values gives the root value by the recursion at one. In particular $\sum_i w_i\le1$ and, conditionally on starting at a branch, $\E\sum_i w_i\ge c>0$ independently of $b$, by comparison with the true escape.

For some $\beta>0$, $\Prob(\max_i w_i>e^{-\beta b})\to0$. In fact the products are at most the products from the path estimate of Lemma~\ref{lem:approx} over the first $b$ ordinary levels, since along such a path all the wired siblings dominate the actual ones. The expected sum of a fixed sufficiently high power of those upper bounds decays exponentially, also conditionally on starting at a branch. Thus for large fixed $b$ we have
\[
          \E\left[\mathbf1_{\{\max_i w_i\le e^{-\beta b}\}}
                      \sum_i w_i^{1-\epsilon}\right]>4 .
\]

Also require all degrees and unary stretches in the block bounded by fixed $d_0,l_0$. Increase these cutoffs until the expectation with this additional requirement exceeds three. Call these block conditions structural. In a structural block all $w_i$ have a fixed positive lower bound $w_*$ and the number of endpoints is bounded. For a selected endpoint impose the strict side tests of \eqref{eq:localside} along its path with variation tolerance $K/j$ in place of the fixed tolerance there. Namely the strict test asks for $K/(4j)$ and one designated sibling of central value at least $3a$ at each branching step. Use the first available sibling. Let $I_i$ indicate the structural and strict conditions for the endpoint. By positivity and \eqref{eq:smallone}, taking $a$ small and then $K$ large gives
\[
          m_j=\E\sum_i w_i^{1-\epsilon} I_i>2
\]
for all large $j$, uniformly in the allowed $s$. Indeed the finitely many possible bounded paths can be tested by a union bound, without conditioning on the structural event. The product $w_i^{1-\epsilon}I_i$ uses no information below endpoint $i$, including its branching degree. Conditional on the block structure, the endpoint subtrees are independent copies of the tree conditional on branching.

Put $B_0=1/2+2\epsilon$. Continue through structural blocks until the product of their selected weights first satisfies
\[
                       W_\pi\le e^{-B_0 j}.
\]
Paths in nonstructural blocks are discarded. Each stopping path has $w_*e^{-B_0j}\le W_\pi\le e^{-B_0j}$ and uses $O_\epsilon(j)$ ordinary steps. Below each endpoint prescribe a private part of $T=\lceil\tau j\rceil$ successive branching vertices of degree $d$ with zero intervening stretches, following the first child. At the last branch leave that ordinary child free, requiring its value to belong to $E$. Use the strict side tests again on this private part. The probability $q_j$ of these private conditions is at least $e^{-C T}$ for a fixed $C$, by independence and \eqref{eq:smallone}. The constants can be chosen before $\delta,\tau$.

Give each successful path the weight $q_j^{-1}$ times the product of $w_i^{1-\epsilon}I_i/m_j$ along its blocks. The total weight $Z_j$ has mean one. This follows by descending induction on the remaining maximal number of blocks, since the stopping test uses only the successive structural data and the selected endpoint's subtree is independent of the test at that block. Its second moment is bounded uniformly for sufficiently small $\tau>0$. The diagonal in the second moment costs at most
$q_j^{-1} e^{-(1-\epsilon)B_0j}\E Z_j$.
For a pair splitting after $l$ common blocks, the expected sum of the squared normalized products on their common parts is at most $2^{-l}$, using
\[
         \E\sum_i(w_i^{1-\epsilon} I_i/m_j)^2\le1/m_j .
\]
At the splitting block drop all side tests, retaining only the structural conditions. The number of choices and weights there are bounded. The two remaining totals have conditional mean one independently given the splitting structure, even if one or both paths have just reached the stopping line. This gives a summable bound $C2^{-l}$. Thus $Z_j\ge1/2$ with probability bounded below independently of $j$. For $\epsilon$ small we have $(1-\epsilon)B_0>1/2+\epsilon$, so by decreasing $\tau$ we obtain at least
\[
                 \exp((1/2+\epsilon/2)j)
\]
successful sites on this event.

\subsection{Stability of the retained paths}

Use the retained seeds of Section~\ref{sec:everytree} at generation $H=\lceil C_1\log\log(e^e+j)\rceil$ below a fixed finite branching address. Exactly as there, on the growth event at that address there is almost surely a successful seed for every large $j$. The weak initial variation tests with tolerance $H^{-9}$ hold eventually on all the specified initial paths. Indeed in the dyadic argument use \eqref{eq:smallone} and $2s<s_0$, so the fractional moment bound on the entire group $2^l\le j<2^{l+1}$ is $O(2^{-lr_0})$. This absorbs all polynomial counts in $l$ and powers of $H$.

Use the same bottom-up procedure to retain independent sites, with reference $1/2$. The structural conditions and stopping line are determined before reading each private subtree, since a block is wired when computing its weights. Private degree and length conditions use no information about the free child. All candidate free children are disjoint. Test each possible retained direction using all the other current reference subtrees before revealing any rejected choices at the vertex. Use $K/j$ in the regular variation tests and $H^{-8}$ in the weak ones.

Here the private parts can be arbitrarily short positive fractions of $j$. We detail the improvement over \eqref{eq:influence} needed for this. Across a private part the change under all allowed values is $O(\rho^T)$ in the norm at $s'$, for a fixed $\rho<1$, by the private side tests and the one-step contraction. Its top central value is bounded below by a fixed positive number, and the variation of the reference output from that central value is $O(1/j)$. The latter follows by iterating the contraction with additive error $O(1/j)$, starting from the constant reference. The same statements about central value and variation hold above the private parts along retained regular steps, by induction.

At each such step the changes from all the retained directions can be estimated together. Write $u_i$ for the current child inputs, after any incoming unary stretches, $x_i=u_i(0)$, $S=\sum_i x_i$, and $x=S/(1+S)$ for the parent value at the center. The changes in the retained inputs are measured relative to their positive $x_i$. The fractional linear difference formula gives, provided the changes are $o(1)$,
\[
   \frac{|\Delta X|_{s'}}{x}\le
         \frac{1+o(1)}{1+S}\max_{i\ {\rm retained}}
                              \frac{|\Delta u_i|_{s'}}{x_i}.
\]
Indeed both denominators have inverse norm at most $(1+o(1))/(1+S)$ and the input changes sum in norm to at most $S$ times the displayed maximum. The error is uniform since degrees are bounded, variations are small, and $S\ge a$ at a retained branch.
 For a unary step the same estimate holds with one child and $S\ge0$, so across the bounded stretches we lose at most a factor $1+o(1)$. Each full regular step thus contracts in this relative norm. Across the weak initial steps use the previous absolute estimates, losing at most $e^{O(H)}$. Consequently the simultaneous changes on all tested side subtrees above the private parts are bounded by
\[
                     \Delta_j=\rho^T e^{o(j)}
\]
in the norm at $s'$. As in the proof of \eqref{eq:influence}, this is an inductive estimate. Before each next test the changes are at most $\Delta_j(s/s')^j$ in the norm at $s$. Choose $\delta$ so small after $\tau$ that
\[
       \log(s/s')<\tfrac14\tau\log(1/\rho).
\]
This bound is exponentially small, so the relaxed tests hold for all assignments, including newly revealed ones. The next step contraction therefore applies. Every path passing the strict tests at its actual values survives.

For any retained site, in the notation of \eqref{eq:mxform}, at the references we have
\[
  r(0)\le C,\qquad |r-r(0)|_s=o(1),\qquad
                |h|_s=|\log(g/g(0))|_s\le C .
\]
Indeed the initial weak errors for $r$ are $O(H^{-5})$ as before. At the weak steps the sum of variations of the logarithmic increments is $o(1)$ by \eqref{eq:mxupdate}, using $r(0)=O(H)$ and side variations $O(H^{-8})$. Along the $O_\epsilon(j)$ regular steps the variations for $r$ are bounded by a geometric transient and $O(1/j)$, and their sum is bounded. The same estimate applies to the logarithmic increments. All initial bounds may be imposed separately for each fixed finite starting path. The final central bound on $r$ follows from the last regular step.

A more precise central lower bound than \eqref{eq:ancestorcontrol} follows from the choice of the block weights. Each actual endpoint value at zero lies in $[0,1]$, even with the references. By monotonicity every child sum inside a block is bounded above by its wired value. Hence the derivative in the chosen direction across that block is at least $w_i^2$. The private part costs at most a factor $e^{C T}$ in the inverse derivative, and the weak initial steps cost $e^{o(j)}$. Since $g(0)$ is the derivative in the input at input value zero, this proves
\[
        g(0)\ge e^{-CT-o(j)}W_\pi^2
              \ge \exp\bigl(-(2B_0+C\tau)j-o(j)\bigr).
\]
Decrease $\tau$ as needed so $C\tau<\epsilon$, retaining the subsequent choice of $\delta$.

\subsection{The lower limit}

Apply \eqref{eq:rarepair} independently at the retained sites with the other sites at their references. The conditional probability of success per pair is at least $\exp(-j/2-o(j))$, so among $\exp((1/2+\epsilon/2)j)$ sites at least $\exp(\epsilon j/4)$ pairs pass except on an event of summably small conditional probability. By the parameter comparison in the proof of Theorem~\ref{th:everytree}, the change in a passing pair's effect at site $i$ under all choices elsewhere is at most
\[
                     g_i(0)e^{o(j)}\Delta_j (j/s')^j .
\]
Here $\eta$ is taken small enough for the uniform inverse bounds. This error is negligible relative to $g_i(0)(j/R)^je^{-o(j)}$ by the choice of $\delta$. The orientations therefore persist and the step size in the conditional antichain argument is at least
\[
                 \left(\frac jR\right)^j
                      \exp\bigl(-(1+5\epsilon)j-o(j)\bigr).
\]
The probability that the root coefficient lies in the centered interval of radius $(j/R)^j\exp(-(1+6\epsilon)j)$ is now summably small on the measurable event of enough retained sites, by the same fair-coin antichain bound. As in Section~\ref{sec:everytree}, exhaust the finite initial paths and use Borel--Cantelli on each case. Then let $\epsilon$ decrease to zero along a sequence. This proves the almost sure lower limit $1/(eR)$.

The upper bound follows from Theorem~\ref{th:onesharp}. For $r\le1/2$ use monotonicity in $r$ and that theorem for the upper bound. The sample lower bound holds on events of probability tending to one, giving the lower bound in every fixed positive moment. This proves Theorem~\ref{th:onesample}.

\section{Moment orders increasing with the coefficient index}\label{sec:growing}

The constants above also determine the moment norms when the moment order tends to infinity with the coefficient index.

\begin{theorem}\label{th:growing}
Suppose $r_j\to\infty$. At each fixed $k\le\lambda_0<m_0$ with $\lambda_0>1$,
\[
          \lim_{j\to\infty}
            \frac{\|X_j\|_{r_j}^{1/j}}{\log(jr_j)}=\frac1\Gamma
\]
with $\Gamma$ as in Theorem~\ref{th:fullsharp}. At $\lambda_0=k=1$,
\[
          \lim_{j\to\infty}
                 \frac{\|X_j\|_{r_j}^{1/j}}{(jr_j)^{1-1/j}}
                       =\frac1{2\pi e\alpha}.
\]
\end{theorem}

\subsection{The logarithmic scale}

For the upper bound when $\lambda_0>1$, use the stopped approximations of Sections~\ref{sec:sharp} and~\ref{sec:sharpcritical}. Their errors on the real diameter have first moment at most $C e^{-cH}$ at height $H$, and are bounded. Thus in moment order $r_j\ge1$ the bound is $C'e^{-cH/r_j}$. For arbitrary $\varepsilon>0$ start at height $H_0=\lceil(jr_j)^{1+\varepsilon}\rceil$ and telescope only over $H_l=2^lH_0$, $l\ge0$. The same two-constants proof on the common smaller disk, with constants independent of the moment order, gives for any $0<\Gamma'<\Gamma$
\[
    \|X_j\|_{r_j}\le C(\log H_0/\Gamma')^j+
                   C\sum_{l\ge0}e^{-c'H_l/r_j}
                             (\log(2H_l)/\Gamma')^j.
\]
Here the first term is Cauchy's estimate on the initial stopped approximation itself. In the tail $j\log(C\log(2H_l))=o(H_l/r_j)$ uniformly, and the remaining dyadic sum is negligible. Send $\varepsilon$ to zero and $\Gamma'$ to $\Gamma$.

For the lower bound we describe directly how the argument of Section~\ref{sec:fullsharp} scales when the number of terminals exceeds $j$. Write $B=\log(jr_j)$ and replace $B_j$ there by $B$ in the choice of prefix and the jet norms. At any fixed $s<\Gamma$ the terminal variation estimates remain valid since $B\ge\log(e+j)$ eventually. For fixed small $\delta$, the prescribed lower prefix now has
\[
                  O_\delta(B^C\lambda_0^n)
                        \le (jr_j)^{1-\delta/8+o(1)}
\]
vertices. Restrict its terminal central values to a fixed sufficiently small interval about $x_*>0$ of positive probability and its terminal variations at $s=\Gamma(1-\delta/16)$ to at most $\delta^{20}$. We claim \eqref{eq:shortprofile} holds for every such assignment, with independent terminal inputs.

Indeed the reciprocal-disk argument of Section~\ref{sec:fullsharp} already proves this at $\lambda_0=k$. At $\lambda_0>k$ shrink the central interval depending on $\delta$, so each terminal reciprocal is within $c\delta$ of $1/x_*$. At any intermediate vertex the reference reciprocal for common constant terminal $x_*$ is a sum of positive real coefficients times powers of $\lambda/\lambda_0$, including its terminal term. All arguments lie in a sector of width at most $\pi-c'\delta$, so its modulus is at least $c''\delta$ times the sum of the moduli. Taking $c$ sufficiently small keeps the reciprocal disk away from zero at every step, since its propagated radius is just the terminal term's modulus times $c\delta x_*$. At the root this radius is bounded by a constant as the last weight $c_n$ is bounded. Normalization by $A_\ell\asymp\delta^{-4}$ gives the claim.

Now fix any such lower response $y$. Only the terminals of the added words $Q$ in \eqref{eq:weightedsharp} have to be reproduced by the kernel in \eqref{eq:sharptransfer}. Use the same conditional law for these terminals as in Section~\ref{sec:fullsharp}. Use an ordinary terminal at the distinguished position also for the comparison word with no prefix. There are $O(\kappa j)$ terminals in each case. The estimate for the auxiliary truncation is unchanged since $y$ is fixed, holomorphic and uniformly small on the entire disk. The two-saddle estimate requires only \eqref{eq:shortprofile} for $y$, so with $h=r=0$ in that argument it gives the lower bound $e^{-C\kappa j}(B/\Gamma)^j$ on one weighted sum. Hence for at least one word and one of the two choices of distinguished input, the conditional $L^2$ norm of the resulting coefficient is at least
\[
                          e^{-C\omega j}(B/\Gamma)^j .
\]
This conditional norm averages just the independent terminals of the word under their restrictions. It follows by the proof of \eqref{eq:sharptransfer} without charging the probability of the already fixed prefix.

For a fixed $\delta$ the number of words considered is at most $e^{Cj}$. The unrestricted $r_j$th moment, for all large $j$ with $r_j\ge2$, dominates for each such choice the integral of the $r_j$th power of the conditional second-moment norm times the probability of the prescribed degrees and restrictions. In the comparison with no prefix one can integrate against an unused independent prefix. Sum the integrals over the finite list and divide by its size. The probability cost, including this division, is at worst
\[
          \exp\bigl(-C_\delta(j+(jr_j)^{1-\delta/8+o(1)})\bigr).
\]
Its $1/(jr_j)$ power tends to one. Letting $\delta$ decrease proves the first assertion.

\subsection{A uniform disk for the path estimate at one}

We need a uniform disk in the additive rule of Section~\ref{sec:onesharp}. We show that for the pointwise version of \eqref{eq:onepath} with $r=1$ the disk restriction can be taken as $|z|\le c/M$ with $c>0$ independent of $M$. This makes $C_M$ in the coefficient estimate bounded independently of $M$. In this argument use $l$ for an edge length, $1\le l\le M$, and $a_l=\sum_{m=0}^{l-1} e^{mz}$.

Use the sector $|\arg u|\le\theta$ with fixed $\theta=1/10$. On this bias disk the maps
\[
       u\longmapsto\frac{u}{e^{lz}+a_lu},
        \qquad u\longmapsto\frac{e^{lz}u}{1+a_lu}
\]
preserve the sector whenever $|u|\ge1/(10M)$. Indeed the maps have the form $e^{\pm lz}u/(1+A_lu)$ with $A_l/l=1+O(l|z|)$. When $|\arg u|\le\theta/2$ the assertion follows from the argument of a sum. Otherwise subtraction of $\arg(1+A_lu)$ from $\arg u$ moves toward zero by at least $c'\theta\min(1,l|u|)$, with any overshoot bounded by $C l|z|$. This follows by projecting $1+A_lu$ onto the imaginary axis and dividing by its modulus. Take $c$ sufficiently small. The first map for $|u|\ge1/(2M)$ has modulus between $e^{-c}/(3M)$ and $2/l$, by division by $u$ and the sector bounds. Summing at least two such inputs preserves the central bound $|S|\ge1/(2M)$ for all degree-zero states.

For the lower row of the path matrix use the ratio $a=d/c'$ of its second and first entries, here denoting the first entry by $c'$. Appending an edge at the bottom updates it by the second displayed map with $u=s+a$, where $s$ is the sum of the sibling terms. Initially $a=\infty$. Thus at every nonempty path $|\arg a|\le\theta$ and $1/(10M)\le |a|\le 2$, since $|s+a|\ge e^{-c}\cos\theta/(3M)$ and the lower bound on the second map at such values follows by division by its input. The denominator estimate used for \eqref{eq:onepath} consequently applies directly to the complex path at any length, by \eqref{eq:hpsafe} on the input half-plane and the triangle inequality on the added neighborhood.

Here we work at each fixed $z$ and sum over paths before taking any supremum over $z$. For the actual complex terminal state $y$ of degree zero, the same fractional linear estimate and the derivative estimate for $f$ yield, at this $z$,
\[
   a_\pi(z)\le P_M
          \left|\frac{y^2 G_\pi'(y)}{G_\pi(y)^2}\right|.
\]
Indeed the denominator ratio is in the indicated sector, $|y|\ge1/(2M)$ and $|G_\pi(y)|\le2D$, so the estimates hold with $G_\pi$ in place of the real map. The segment used for Cauchy's estimate has real part after multiplication by $\sigma$ at least $c'D/M$, by the sibling sector estimate. In the inverse coordinate the sum of the moduli of the derivatives in one step is
\[
        \frac{\sum_i e^{l_i\Re z}|u_i|^2}{|\sum_i u_i|^2},
                     \qquad u_i=T_{l_i}(S_i).
\]
This is at most $1-c''/M$. Indeed $l_i |u_i|\le2$, so the excess in the numerator over $\sum_i|u_i|^2$ is at most $(C c/M)\sum_i|u_i|$. The denominator exceeds $\sum_i |u_i|^2$ by at least $\cos(2\theta)\sum_i |u_i|\sum_{h\ne i}|u_h|$, and every sibling sum of moduli is at least $e^{-c}/(3M)$. The latter cross terms are also at least a fixed multiple of $M^{-1}(\sum_i |u_i|)^2$, since the largest share is at most $2/(2+e^{-c}/(3M))$. This proves the claimed contraction for small enough $c$ and the additive path bound summed over all lengths at fixed $z$.

\subsection{Arbitrary increasing moments at bias one}

For very large moment orders the factor $N^{-1}$ from the residue of a chain of length $N$ matters even after taking a $j$th root. We keep it by estimating the change when a new interval of chain lengths is included. This gives the normalization in the second assertion of Theorem~\ref{th:growing},
\begin{equation}\label{eq:allr}
     \lim_{j\to\infty}
            \frac{\|X_j\|_{r_j}^{1/j}}{(jr_j)^{1-1/j}}
                        =\frac1{2\pi e\alpha}.
\end{equation}
We use the pointwise additive bound on $|z|\le c/M$ just proved. When every length is at most $2M$ it also gives the following elementary estimate. In any deterministic tree, allow each unary length two prescribed choices, both between $0$ and $2M$. If $F$ denotes its root escape for a fixed $z$ on this smaller disk, then
\begin{equation}\label{eq:anymixed}
         \sum_{|A|=a}|\Delta_A F|\le P_M^a,\qquad a\ge1 .
\end{equation}
Here $\Delta_A$ is the mixed difference on the indicated set of distinct edges including the initial edge as an option. The starting assignment of all other edges is arbitrary and fixed. Indeed the path estimate applies with $3M$ in place of $M$, reducing $c$ by an absolute factor. In the additive majorant count each change as one mark. To justify the domains take the single half-plane $\cD(C_0)$ of Section~\ref{sec:branch} with this larger block length, adding the same neighborhood of infinity as before. Each shift now has index at most $3M$, so \eqref{eq:Bmap} with branching degree zero applies to both choices and \eqref{eq:onehigh} still holds. Thus the absolute-sum proof applies verbatim with one mark type.

On this disk a change of one edge between two lengths at least $M$ changes $F$ by at most $C/M$. Both changed values before transport are bounded by $C/M$. The composition above the change has derivative factors of modulus at most one in the difference formula. Indeed on the two degree-zero assignments the input sums $S$ lie in the narrow sector and have modulus at least $1/(6M)$, so
\[
      |e^{lz}+a_l S|\ge e^{l\Re z}+c' l/M
                           \ge e^{l\Re z/2}
\]
for small $c$, by projection along $e^{lz}$. This suffices by the difference formula for $T_l$.

\paragraph{A rough moment bound from successive caps.}
Work on a finite tree of branching height $H$ with the true geometric lengths. The estimates are uniform in height and degrees. Write $X^{[M]}$ for its root response when each length is capped at $M$, and put $f=X^{[2M]}-X^{[M]}$. Sample independently at each edge a length below $M$ and a length at least $M$ from the two conditional laws. Given all these choices the longer alternative is selected independently with probability $p^M$. If the long alternatives occur on exactly $U$, write $f(U)$ for the value of the difference. By the preceding estimates
\[
         |f(U)|\le C |U|/M,\qquad
 \sum_{A\subset U^c,\ |A|=a}|\Delta_A f(U)|\le P_M^a
                       \quad(a\ge1).
\]
In the second estimate $\Delta_A$ changes the assignment from short to long. Use \eqref{eq:anymixed} separately for the two caps.

Take a positive even integer $r$. Expand the conditional expectation of $|f|^r$ at fixed $z$ into $r$ factors, half conjugated. In each factor use
$f(U)=\sum_{S\subset U}\Delta_S f(\varnothing)$.
A tuple of sets has probability factor $p^{Mh}$ where $h$ is the cardinality of their union. We group terms by the successive sets of newly seen edges. At a given factor let $V$ be the union seen so far and $A$ the set of new edges in that factor. Summing over all the old edges used in the factor gives exactly
\[
          \sum_{S\subset V}\Delta_{A\cup S} f(\varnothing)
                              =\Delta_A f(V).
\]
The future unions do not depend on these old choices, so the grouping applies successively through the whole product, with conjugation as needed.

For a fixed list of new cardinalities with sum $h\ge1$, a factor with none costs at most $C h/M$ and each other factor, summed over positions, costs at most $P_M^{|A|}$. We may insert $C h/M$ at each of these latter factors too, at the price of an additional $M^h$. There are at most $r^h$ cardinality lists. We obtain
\[
               \E|f|^r\le
                 \sum_{h\ge1}(r P_M e^{-\alpha M})^h (C h/M)^r.
\]
For $M\ge C_\alpha\log(e+r)$, increasing $C_\alpha$ if necessary, the geometric base is at most $e^{-\alpha M/2}$. By maximizing $h e^{-\alpha M h/(4r)}$ for $h\ge1$ and summing the remaining geometric series, we obtain
\[
                  \|f\|_r\le \frac{C}{M}
                           (1+r/M)e^{-c' M/r}.
\]
This bound at fixed $z$ yields by integration on a circle $|t|=c''/M$
\[
        \|[t^j](X^{[2M]}-X^{[M]})\|_r
              \le C^j M^{j-1}(1+r/M)e^{-c' M/r}.
\]
For $M<C_\alpha\log(e+r)$ use the deterministic bound $(C M)^j$ from the same disk.

Summing over dyadic $M$, for $j\ge3$ this gives
\begin{equation}\label{eq:allrough}
        \|[t^j]X\|_r\le C^j(jr)^{j-1}.
\end{equation}
Indeed the small caps and the initial term cost at most $(C\log(e+r))^j$, which suffices. The remaining sums of powers $M^a e^{-c'M/r}$ for $a=j-1,j-2$ are bounded by $(C r)^a a!$ by integration with respect to $dM/M$ over the preceding dyadic intervals. At finite height the caps are eventually immaterial for each realization, so one may use Fatou's lemma.

\paragraph{A fixed number of marks at the sharp radius.}
Take $r=r_j$ even, let $\delta>0$ be small and fixed, and put
\[
      M=\lceil\delta jr\rceil,\quad m=\lceil\delta M\rceil,
             \quad b=M-m,\qquad A=\alpha b.
\]
Condition on whether each length is at least $m$. Leave the shorter ones unchanged. On the other edges write $L=m+I+bB$ with $0\le I<b$ as in \eqref{eq:block}, and condition also on $I$. Thus the baseline lengths are all below $M$. The remaining block variables on the eligible edges are independent, with $\Prob(B\ge l)=e^{-Al}$. The unconditional baseline response $X^{(0)}$ satisfies
\begin{equation}\label{eq:baseall}
            \|[t^j]X^{(0)}\|_r\le C_\delta C^j M^{j-1}
\end{equation}
with $C$ independent of $\delta$ for all sufficiently large $j$ depending on $\delta$. Indeed sum the capped differences only up to a dyadic cap $M'\in[M,2M)$ and then compare directly with the baseline. The partial dyadic sum is bounded by
\[
      (C\log(e+r))^j+C^j M^{j-1}(1+r/M)
\]
by geometric summation. The first term is negligible relative to $M^{j-1}$ since $\log(e+r)\le C\sqrt r$ and $M\ge\delta jr$. The last comparison is a difference supported on lengths at least $m$. Use the preceding first-appearance expansion with short and long choices split at $m$. For a changed length both alternatives are between $m$ and $2M$, so the estimate is $C/m$ per change and the rare probability is $e^{-\alpha m}$. Thus the additional term is bounded by $(CM)^j C(1+r/m)/m$, as required. These arguments hold also at $2r$ with the same $M$.

Expand the true response by marks of additive weight $n$ in these remaining block variables, as in Section~\ref{sec:onesharp}. The analytic domains from that proof still use $M$, since every shifted index has the required upper bound $M(l+1)$ for an incident mark $l$ by $b\le M$. Lemma~\ref{lem:branch} uses only this upper bound and the lower bound one on the shift index. Denote the sum at weight $n$ by $F_n$. The additive estimates at fixed $z$ hold on
\[
       |t|\le R_n=\frac{2\pi}{M(n+C_*)}
\]
with a sufficiently large fixed $C_*$, independent of $\delta$. In particular the sum of absolute values of the deterministic factors at each $t$ is at most $P_M^{n+1}$. At fixed finite height one may first truncate all block variables and then let that cap increase. Equivalently the marked series is pointwise finite for each realization and absolutely summable in $L^1$ for each fixed coefficient by the same bounds.

Fix an integer $D_0$ and consider $1\le n\le D_0$. On the indicated disk each individual mixed difference is bounded by
\begin{equation}\label{eq:allamp}
                         C_{\delta,D_0}/M.
\end{equation}
Here is the needed uniformity over the distances between the marks. Compare each assignment in the mixed difference with the baseline. At a marked edge both shifts, including the smaller one, have index at least $m$, and Lemma~\ref{lem:series} bounds both shifted values by $C_\delta/M$ since the residual gap is at least a fixed multiple of $M$. At a vertex where two or more affected paths meet, add their bounds. For a consecutive run with a single affected input and unmarked edges, compress the run into a fractional linear map $G$. Let $u$ be its altered bottom value and $v$ its baseline counterpart. With $a$ the denominator ratio of the preceding sector estimate,
\[
       |G(u)-G(v)|=|G'(v)|\,\frac{|v+a|}{|u+a|}\,|u-v| .
\]
On the baseline trajectory $|G'(v)|\le1$ by the same sector estimate on each step. Also $|u+a|\ge c'/M$ by \eqref{eq:hpsafe} and the sector and lower bound on $a$. Thus an incoming difference at most $K/M$ gives an outgoing difference at most $K(1+K/c')/M$ for the entire run. The argument applies also to one final unary stretch, using the ratio $e^{lz}/a_l$ there. There are only $O(D_0)$ such runs after splitting at the marks and at vertices with two or more affected inputs. Applying these estimates and summing the at most $2^{D_0}$ signs proves \eqref{eq:allamp}.

Take the $r$th moment of $F_n$ at fixed $t$ on this disk, using $r/2$ conjugated copies. The union of the $r$ marked lists carries at each edge the largest mark occurring there. Denote its total weight by $h\ge n$. The probability factor is $e^{-Ah}$. Choose at most $h$ of the lists realizing this union, by selecting one for each edge attaining its maximum. There are at most $(2r)^h$ choices for their positions. The sums of the absolute deterministic factors from these chosen lists cost at most $P_M^{(n+1)h}$. Once they are fixed all remaining lists use at most $n$ of the at most $h$ edges and marks bounded by $n$. Each such list costs \eqref{eq:allamp}, and the number of possibilities per list is at most $(C_{D_0}(h+1))^{D_0}$. Extending the resulting bound for unchosen lists to all $r$ factors costs at most an additional $M^h$. Consequently
\[
    \E|F_n|^r
      \le \left(\frac{C_{\delta,D_0}}{M}\right)^r
          \sum_{h\ge n}
          e^{-Ah}(2rM P_M^{D_0+1})^h(h+1)^{D_0 r}.
\]

Since $A\asymp_\delta jr$, for any fixed $\delta,D_0$ the factors after $e^{-Ah}$ cost $e^{o(A)h}$ uniformly in $h$. Cauchy's estimate, integrating the moment norm around the circle, gives
\begin{equation}\label{eq:fixednall}
         \|[t^j]F_n\|_r
          \le \frac{C_{\delta,D_0}}M
                  \left(\frac{M(n+C_*)}{2\pi}\right)^j
                    e^{-(1-o(1))An/r}.
\end{equation}
The corresponding bound holds with $2r$ in the norm and exponent, keeping the same $M$. Thus after taking $j$th roots and dividing by $(jr)^{1-1/j}$, the upper limit for each of these terms in the $r$th norm is at most
\[
      \frac{\delta(n+C_*)}{2\pi}e^{-\alpha\delta(1-\delta)n}
          \le \frac{e^{\alpha\delta C_*}}{2\pi e\alpha(1-\delta)}.
\]
For the $2r$th norm the same calculation gives a fixed upper bound uniform in $\delta<1/2$ and $D_0$.

\paragraph{The discarded weights.}
For $Y=[t^j](X-X^{(0)}-\sum_{n=1}^{D_0}F_n)$ the additive first-moment estimate yields
\[
       \|Y\|_1\le \sum_{n>D_0} e^{-An}P_M^{n+1}
                             \left(\frac{M(n+C_*)}{2\pi}\right)^j
                 \le M^{j-1}e^{-A D_0/2}
\]
for large $j$, since $A/j\to\infty$ and $\log M=o(A)$. On the other hand, \eqref{eq:allrough}, \eqref{eq:baseall} and the estimates at $2r$ in \eqref{eq:fixednall} give $\|Y\|_{2r}\le C^j(jr)^{j-1}$ with fixed $C$ for all sufficiently large $j$ depending on $\delta,D_0$.
Interpolate with weight $1/(2r-1)$ on the first norm. The normalized upper limit for $Y$ is at most $C\exp(-\delta(1-\delta)\alpha D_0/4)$. Let $D_0$ increase at fixed $\delta$, and then let $\delta$ decrease to zero. The baseline in \eqref{eq:baseall} has normalized upper limit at most $C\delta$. Minkowski's inequality therefore gives the desired upper bound in \eqref{eq:allr}.

To pass to the infinite tree, for each fixed $j,r$ the preceding estimates hold also with the residual block variables capped at branching height $H$. For the dyadic argument keep the original independent raw lengths and use the capped value before the extra dyadic truncation. A difference between dyadic caps requires the raw length to reach the smaller cap, and whenever the two values differ both are at least that cap. The comparison with the baseline still requires raw length at least $m$. All mixed difference estimates and probability bounds thus persist uniformly. The approximation with the residual cap agrees with the actual tree through at least $H$ ordinary generations, decreases lengths only and has height $O_M((H+1)^2)$. The forward difference argument of Section~\ref{sec:onesharp} applies, and Fatou's lemma proves the bound for the actual tree. Rounding $r_j$ up to the next even integer proves the general upper bound by monotonicity, since the rounding has relative error tending to zero.

\subsection{A uniform lower bound for the linear scale}

The phase change used in \eqref{eq:rarepair} works even when the number of unary vertices grows faster than every exponential in $j$. We state the corresponding probability bound separately. For any integer sequence $N=N_j$ with $\liminf N/j>1/(2\alpha)$,
\begin{equation}\label{eq:hugepole}
         \Prob\left(|X_j|\ge e^{-o(j)}\frac1N
                                 \left(\frac N{2\pi}\right)^j\right)
                            \ge e^{-\alpha N-o(N)} .
\end{equation}
In fact use the same two choices of a branching level as in Section~\ref{sec:onesample}, with $r=h=0$ in the ancestor map, and now take
\[
             m=0\quad\hbox{or}\quad
             m=\left\lfloor\frac{d N}{\sqrt{2(d-1)j}}\right\rfloor .
\]
On $|t|\le3\pi/N$ we may again require $V_i(0)\ge a_0$ and $V_i(t)=V_i(0)+O(1/N)$ with probability bounded below. Indeed $3\pi j/N<s_0$ for $s_0$ in \eqref{eq:smallone}, and on $|V_i-V_i(0)|_{s_0}\le K_0/j$ the variation on this disk is at most $3\pi K_0/(s_0 N)$.

We check uniformity in $N$. For the growing choice, $m/N=O(j^{-1/2})$ and $m\to\infty$. The expansions of $A$ and $G_m+\lambda^m/V_i$ there now have remainders $O((1+m)/N+m^3/N^2)$. The reciprocal operation giving $P$ has second derivatives $O(1/m)$ throughout the corresponding relative neighborhoods. Thus
\[
             P=P(0)+\frac{d-2}{2d^2}m^2t+
                          O((1+m)/N+m^3/N^2).
\]
For $m=0$ use $P=P(0)+O(1/N)$. All error terms in the logarithmic pole equation after the quadratic term are $O(j^{-3/2})$, since $N\gtrsim j$. In both cases the argument therefore satisfies
\[
             \arg t_m=\frac\pi2+\frac\pi N
                       -\frac{\pi(d-1)m^2}{d^2N^2}
                              +O(j^{-3/2}).
\]
The two arguments after multiplication by $j$ differ by $\pi/2+o(1)$. The contribution of the conjugate pair for at least one prefix is at least $cN^{-1}(N/(2\pi))^j e^{-C\sqrt j}$ in absolute value by the residue formula in Section~\ref{sec:onesample}. On the outer circle $|t|=3\pi/N$ the term containing $t/D(t)$ has size $O(1/N)$. The analytic term involving $B/(1+AB)$ is bounded there by $C/m$ when $m>0$ and its coefficient costs at most $C\sqrt j\,N^{-1}(N/(3\pi))^j$. When $m=0$, subtract the central value of that analytic term before estimating it, so the same bound holds by the variation control on the $V_i$. These errors are negligible uniformly in $N$, proving \eqref{eq:hugepole} by the same common terminal coupling. The prefix probability cost is $p^{N+dm}$ times a fixed positive factor.

In particular $N=\lfloor jr_j/\alpha\rfloor$ gives
\[
     \liminf_j \frac{\|X_j\|_{r_j}^{1/j}}{(jr_j)^{1-1/j}}
                       \ge\frac{1}{2\pi e\alpha}.
\]
Together with the upper bound this proves Theorem~\ref{th:growing}.

\section{Upper tails of the individual coefficients}\label{sec:tails}

The growth constants reflect two different costs of an unusually large coefficient. At one a long stretch can start at the root or deeper in the tree. This choice produces a linear interval in the rate as a function of the logarithm of the threshold. Above one, even a small fixed increase over the typical constant has a superexponential cost.

\begin{theorem}\label{th:tails}
Use the assumptions and scale $B_j$ of Theorem~\ref{th:typical} and put $Y_j=|X_j|^{1/j}/B_j$.
At $\lambda_0=k=1$ put $a=1/(4\pi e\alpha)$. For $y>0$,
\begin{equation}\label{eq:onetail}
  \lim_{j\to\infty}-\frac1j\log\Prob(Y_j\ge y)=
   \begin{cases}
     0,&0<y\le a,\\
     \tfrac12\log(y/a),&a\le y\le ea,\\
     2\pi\alpha y,&y\ge ea.
   \end{cases}
\end{equation}
At the same center, for any $z_j$ with $\liminf z_j\ge ea$,
\begin{equation}\label{eq:movingone}
   \lim_{j\to\infty}
     \frac{-\log\Prob(|X_j|^{1/(j-1)}\ge j z_j)}{j z_j}
                        =2\pi\alpha.
\end{equation}
If $\lambda_0>1$, with $\Gamma$ as in Theorem~\ref{th:fullsharp}, take any $y_j$ with $\liminf y_j/\log j>1/\Gamma$. Then
\begin{equation}\label{eq:logtail}
     \lim_{j\to\infty}\frac{\log(-\log\Prob(|X_j|^{1/j}\ge y_j))}{y_j}
                  =\Gamma .
\end{equation}
In particular $\Prob(Y_j\ge y)=\exp(-j^{\Gamma y+o(1)})$ for fixed $y>1/\Gamma$.
\end{theorem}

\subsection{The interval between the two thresholds at one}

In \eqref{eq:onetail}, the almost sure limit covers $0<y<a$. Markov's inequality with exponent $rj$ on $Y_j$, using Theorems~\ref{th:onesharp} and~\ref{th:onesample}, gives the lower bound on the rate by taking $r=1/2$ in the middle interval and $r=2\pi\alpha y$ in the last. For $y\ge ea$, use the unary prefix in the proof of Theorem~\ref{th:onesharp} with any admissible $\gamma>2\pi y$. Its cost is $\exp(-\alpha\gamma j+o(j))$ and it gives $Y_j\ge y$ for large $j$. Let $\gamma$ decrease to $2\pi y$.

Fix $a\le y<ea$ and
\[
             0<\theta<\tfrac12\log(ea/y).
\]
Use the weighted paths of Section~\ref{sec:onesample} with stopping parameter $B_0=\theta$ in place of $1/2+2\epsilon$. For small $\epsilon>0$ and $\tau>0$ small enough in terms of $\epsilon,\theta$, the second moment is still bounded, since $C\tau<(1-\epsilon)\theta$. On the event that $Z_j\ge1/2$ there are at least
\[
                 \exp\bigl(((1-\epsilon)\theta-C\tau)j-O(1)\bigr)
\]
successful sites by the maximum weight bound. One may start with the root conditioned to be branching. The probability of retaining at least this many sites is bounded below by a fixed positive number. As before, condition only on the information deciding the retained sites.

By \eqref{eq:rarepair} and independence, the probability of at least one passing pair is at least
\[
          \exp\bigl(((1-\epsilon)\theta-C\tau-1/2)j-o(j)\bigr),
\]
using $1-(1-x)^m\ge(1-e^{-1})\min(1,mx)$. Its effect persists under every choice at the other sites and has magnitude at least
\[
                (jea)^j\exp\bigl(-(2\theta+C\tau)j-o(j)\bigr)>2(jy)^j
\]
for $\tau$ small, since the $R$ in Section~\ref{sec:onesample} has $1/R=ea$. Reveal all other coins and flip just the first passing coin. Either value has probability $1/2$, and at least one gives $Y_j\ge y$. First let $\tau$ decrease to zero, then let $\epsilon$ decrease to zero and $\theta$ increase to its upper endpoint. This gives the required upper bound on the rate, including the point $y=a$.

For \eqref{eq:movingone}, along any subsequence with $z_j\to z<\infty$ the threshold for $Y_j$ converges to $z\ge ea$. By continuity in \eqref{eq:onetail} the limit in \eqref{eq:movingone} follows. Along a subsequence with $z_j\to\infty$ apply Markov's inequality with $r_j=2\pi\alpha z_j$ to $|X_j|$. By Theorem~\ref{th:growing} we have
\[
               \|X_j\|_{r_j}/(jz_j)^{j-1}=e^{-j+o(j)} ,
\]
so the lower limit of the rate is at least $2\pi\alpha$. For the reverse inequality take $N=\lceil (1+\varepsilon)2\pi j z_j\rceil$ in \eqref{eq:hugepole}. The coefficient lower bound there is greater than $(jz_j)^{j-1}$ for large $j$, and the probability bound gives the required limit as $\varepsilon$ decreases to zero.

\subsection{The logarithmic scale above one}

Apply Theorem~\ref{th:growing} with $r_j=e^{(\Gamma-\varepsilon)y_j}/j$, which tends to infinity for sufficiently small fixed $\varepsilon>0$. The moment bound and Markov's inequality give
\[
      \Prob(|X_j|^{1/j}\ge y_j)
                 \le (1-\varepsilon/(2\Gamma))^{jr_j}.
\]
For the reverse inequality take $r_j=e^{(\Gamma+\varepsilon)y_j}/j$. Then $\|X_j\|_{r_j}^{1/j}> (1+\varepsilon/(2\Gamma))y_j$ for all large $j$. On the lower side of the threshold the contribution to $\E|X_j|^{r_j}$ is at most half this moment. Cauchy--Schwarz on the remaining event gives
\[
  \Prob(|X_j|^{1/j}\ge y_j)\ge
        \tfrac14(\|X_j\|_{r_j}/\|X_j\|_{2r_j})^{2r_j}
                                   \ge \tfrac14 e^{-jr_j}
\]
for large $j$, by Theorem~\ref{th:growing} for both sequences. Taking the two logarithms and then decreasing $\varepsilon$ proves \eqref{eq:logtail} and Theorem~\ref{th:tails}.

\needspace{9\baselineskip}
\section*{Acknowledgment}
I asked Astra, an AI assistant from OpenAI, to seek problems with a documented history of partial progress and to compare new arguments with the strongest available results. I also asked for separate work on the proof and its verification. Astra selected the regularity problem, derived the half-plane and coefficient estimates, the trace identity, the derivative asymptotics and the estimates for the escape on a fixed tree using interpolation, angular bounds, fractional moments and concentration, checked the proofs in independent passes, and drafted the manuscript.

\needspace{35\baselineskip}

\end{document}